\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,enumitem,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[hyphens]{url}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,pdfauthor={Santiago Pineda Montoya},bookmarksnumbered=true]{hyperref}
\newcommand{\namedref}[2]{\hyperref[#2]{#1~\ref*{#2}}}
\newtheorem{central}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\W}{\mathrm W}
\newcommand{\ord}{\operatorname{ord}}

\allowdisplaybreaks[3]
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{December 16, 2026}
\title[Periodic packets and channel counts]{Periodic packets and channel counts in the Witt transfer for effective \(abc\)}
\hypersetup{pdftitle={Periodic packets and channel counts in the Witt transfer for effective abc},pdflang={en},bookmarksdepth=2}

\newcommand{\D}{D_{\rm tr}}
\newcommand{\pc}{P_{\rm st}}

\newcommand{\bp}{b'}

\newcommand{\LL}{\mathcal L}
\newcommand{\NN}{N_*}

\newcommand{\bb}{b_*}
\numberwithin{equation}{section}
\begin{document}

\begin{abstract}
We study the tensor transfer from local Witt orders to bounds on
coprime sums. A polynomial identity truncates common and individual
errors independently. A degree-dependent Hermitian metric and integral
specialization allow input weight $0.24999nq p^{s-1}$ in $n$
channels for $q\ge10^6$, with individual output weights below
$(q+s)p^{s-1}$ at length $s$ when the input uses at most
$10^{-18}n$ Witt vectors. We give a periodic
coordinate construction and an integral correction with distinct
ordinary and Witt radii. For coprime positive integers with
$a+b=c$ and $\operatorname{rad}(abc)\le c^{41/42}$ we obtain $c<T_4(1561)$,
where $T_0(x)=x$ and $T_{i+1}(x)=2^{T_i(x)}$. We use the generic span and price theorems in OpenAI's
\emph{The abc conjecture} project. We use two periodic colours and
lift the masks through a congruence subgroup at the prime two. A determinant formula controls
prescribed evaluations. Summing the interpolation loss over whole orbits
allows short blocks. Copying the two mask labels gives a sharp
factor of one half in the stack loss.

\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage
\section{Introduction}\label{sec:rev-trans}
Let $a,b$ be coprime positive integers with $a+b=c$, and put
\[
 H=\log c,\qquad W=\log\operatorname{rad}(abc),\qquad
 \operatorname{rad}(u)=\prod_{\ell\mid u,\ \ell\ {\rm prime}}\ell
 \quad (u\in\mathbb Z_{>0}).
\]
We use natural logarithms except for explicit bases.
Let $T_0(x)=x$ and $T_{i+1}(x)=2^{T_i(x)}$.
The $abc$ method of OpenAI \cite[Sections~2--7]{OA} and the
quantitative version of Yao \cite[Propositions~2.1 and 3.1]{Yao}
involve a local order problem and the cost of transporting many
simultaneous conditions. We adapt the three-colour transport of
\cite[Sections~50 and 55]{PM}. The present construction uses two colours. Its channels share a path and then
separate. The rank loss on the common path can be charged without
paying for a list of labels. The price of the list is charged once
when any individual leg occurs. Two cutoffs let us prescribe how
many losses must accompany each charge.

For a prime $p$, length $s$ and a commutative $\mathbb F_p$-algebra,
a Witt vector is a tuple of $s$ slots, with the integral addition
and multiplication laws defined before reduction by the ghost
polynomials $\sum_{j=0}^i p^jX_j^{p^{i-j}}$, $0\le i<s$.
Give slot $j$ weight $p^j$ and energy $jp^j$. Both quantities add
on monomials and upper bounds on polynomials apply to every monomial.
A jet through weight $r$ consists of all coefficients of increment
weight at most $r$ after Witt translation to the indicated point.
Set $\Pi=p^{s-1}$.

The moving variable $U$ in a chart is the first vector, and the
other vector is a complementary coordinate. The directional order is
the minimum $U$-weight. Power order $h$ is the order of divisibility by
$G_0$ after setting $U=G^h$ for an independent Witt vector $G$.
An order fraction $\theta$ means order at least $\theta$ times the
reference weight. Both orders are infinite on the zero polynomial.

\subsection{External results and quantifiers}
We take two results from the OpenAI project as external theorems
\cite{Code}. The first produces a nonzero polynomial in the base
coordinates in a span of products of translated coefficients. Its
exact statement and use are in Section~\ref{sec:span}. The second
supplies a single logarithmic cost on rational tensors, together
with a placewise estimate and a comparison after reduction modulo
sufficiently large primes. We spell out the rules and quantifiers
in Section~\ref{sec:prices-derived}. An upper cost on a residue
field may depend on the integral tensor being recovered. The
rational cost stays fixed. We have not independently compiled the
external proofs or formalized the argument here.

The integer transports, the marked comparison and the numerical
parameters are justified below. No transport assertion for the
new parameters is assumed. The conclusion uses the specified
external results independently of any assessment of the complete
$abc$ theorem in the external project.

\begin{central}[Effective height]\label{thm:rev-trans}
Use the external span and price results stated in
Sections~\ref{sec:span} and~\ref{sec:prices-derived}.

Let $0<\delta<1$ and
$W\le(1-\delta)H$. Use any nonempty sublist of
\[
\begin{array}{c|cccccc}
 i&\mathrm A&\mathrm B&\mathrm E&\mathrm F&\mathrm G_{16}&\mathrm H_{16}\\\hline
 \beta_i&2.70&2.754&2.70&2.754&2.70&2.754\\
 r_i&1.26789&1.26821&1.26783&1.26815&1.267824&1.2681443
\end{array}
\]
and put $s_i=\lceil\max(10^5,\exp(2r_i/\delta+1.53-\beta_i))\rceil$,
$L_i=\log s_i+\beta_i$. Define
\[
 K(s)=\begin{cases}
  12\,144\,040 & (10^5\le s<10^{40}),\\
  2\,617\,250 & (s\ge10^{40}).
 \end{cases}
\]
Then
\[
 c<T_3(\mathcal U),\qquad
 \mathcal U=\min_i K(s_i)s_i^{10}L_i^2\log s_i .
\]
Each of the pairs $(\mathrm A,\mathrm B)$, $(\mathrm E,\mathrm F)$
and $(\mathrm G_{16},\mathrm H_{16})$ gives $c<T_4(1561)$ at
$\delta=1/42$. With $r_{\min}=\min_i r_i$,
\[
 \log_2\mathcal U=\frac{20r_{\min}}{\delta\log2}
              +3\log_2(1/\delta)+O(1)
 \quad(\delta\downarrow0).
\]
\end{central}
The estimates use integer length without rounding $\delta^{-1}$.
The local tables are proved in Appendices~\ref{sec:fourpairs}
and~\ref{sec:alt-square}. There the parameter $\rho$ of a local
row is $r_i$ here. In the transport $\rho$ denotes a jet radius
fraction. These are separate quantities.

\begin{central}[Two truncations]\label{thm:b}
Over any field take vectors \(F_j=G_j+C_j+I_j\) in spaces \(V_j\),
\(1\le j\le n\). For integers \(d,e\ge0\), let \(Q\) be the sum of
the coefficients of \(u^i v^j\), \(i\le d,\ j\le e\), in
\(\bigotimes_{\ell=1}^n(G_\ell+u C_\ell+v I_\ell)\).
For disjoint sets \(S,T\subseteq\{1,\ldots,n\}\) let \(P_{S,T}\)
be the ordered tensor with \(C\) on \(S\), \(I\) on \(T\), \(F\)
elsewhere. Put \(b_d(0)=1\), \(b_d(h)=0\) for \(1\le h\le d\)
and \(b_d(h)=(-1)^{h+d}\binom{h-1}{d}\) for \(h>d\). Then
\[
 \bigotimes_j F_j-Q=
 -\sum_{\substack{S\cap T=\varnothing\\ |S|+|T|>0}}
 b_d(|S|)b_e(|T|)P_{S,T}.
\]
\end{central}
See Section~\ref{sec:cut}. Proposition~\ref{prop:many-errors} gives the corresponding
formula for any finite number of error classes over a commutative ring.
No commutativity of matrices in individual
channels is needed. The conclusion allows arbitrary dimensions and
arbitrary characteristic.

\subsection{Structural results}
Theorem~\ref{thm:span-affine} treats any finite collection of affine
Witt substitutions in two vectors. Given a test with base matrix
$M_0$ of nonzero determinant and an irreducible divisor $\xi$,
write $e$ for its multiplicity in $\det M_0$. For a homogeneous input at fixed length and
input weight at most a fixed multiple of $\Pi$, for any
$\varepsilon>0$ and all sufficiently large primes, the loss in
divisibility order at this test is at most
$(1+\varepsilon)e\Pi$. This uses weight and energy allowances of
$\varepsilon\Pi$ each. The same polynomial can avoid zero at
every point of a prescribed finite admissible set, subject over
finite fields to the size condition there. For the standard three
charts over an algebraic closure this includes all finite sets
where the three moving base values are nonzero.

\begin{central}[Channels and periodic variables]\label{main:polar}
For integers $k\ge10^{30}$, $1\le m\le k^2$,
$10^{18}m\le n\le k^6$, $s\ge2$ and $q\ge1$ there is an
integral $n\times m$ matrix $A$ of row $\ell^1$ norms at most $k^5$
with the following property. For every sufficiently large prime
there is a graded linear map on polynomials from $m$ to $n$ Witt
vectors through weight $31nq\Pi/250$. It fixes one, uses weight
strictly below $(q+s)\Pi$ in each output vector and carries agreement
of jets at $z$ to agreement at $Az$ to the same order.
For $q\ge10^6$ one can also use an integral matrix of row
$\ell^1$ norms at most $m^2(1+s(q+1)^{sn})$ and take the input
weight through $0.24999nq\Pi$ with the same individual output
bound and jet conclusion.
For $s\ge10^5$ the periodic realization in
Section~\ref{sec:periodic-packet} uses $s^2$ variables.
\end{central}
The first assertion is Proposition~\ref{prop:gaussian-polar}.
The larger range follows from Theorem~\ref{thm:adaptive-polar},
which also permits unequal channel budgets. The periodic count follows from Lemma~\ref{lem:periodic-factor}.
For the application we will rebuild the sections at a smaller
cutoff in Lemma~\ref{lem:revised-volume}. The arithmetic correction
in Theorem~\ref{thm:bezout} uses a polynomial identity holding at
all labels at once.

\begin{central}[Optional local refinement]\label{thm:c}
Use three invertible Witt-linear charts on a pair of vectors whose
inverse first rows reduce to distinct lines. Express a polynomial
in each chart as $F(X,Y)$, and write $\ord_X$ for its least first-vector
weight and $v_{G_0}$ for divisibility order in the base of an
independent Witt vector $G$, both infinite on zero. Then
over an algebraically closed field of odd characteristic \(p\), take
\(s\ge10^5\), \(D\ge s^6p^{s-1}\) be integers and \(L=\log s+2.70\).
There is a nonzero homogeneous form of weight \(D\) and energy at most
\(1.019sD/L\) with orders in all three charts satisfying
\[
 \operatorname{ord}_X F\ge D\left(\frac12-\frac{1.0635}{2L}\right),
 \quad v_{G_0}F(G^h,Y)\ge(h-1)D
       \left(\frac12-\frac{1.26788}{2L}\right)\quad(h\ge2).
\]
Consequently one may also use \(r_A=1.26788\) in
Theorem~\ref{thm:rev-trans} under its global inputs, recomputing
$s_A,L_A$ and the minimum with this value. The displayed numerical
comparisons for the original pair keep the printed value of $r_A$.
\end{central}

The proof is in Appendix~\ref{sec:local}. We call this the
single-form row $\mathrm A'$ to distinguish it from the
cyclic-product row $\mathrm F$. It has a different weight floor.

Proposition~\ref{prop:stack-half} proves a sharp mask loss.
For a balanced stack with an invertible transport block and a
full-column-rank probe, take the four sites $(-a,0),(0,t),(1,t),(1+g,0)$,
where $a,g,t>0$ are local geometric parameters. If $x_-,x_+$
are the logarithms of the endpoint alphabet sizes, the loss
in the two mask terms is at most
\[
 \tfrac12\big((\sqrt{a^2+t^2}-a)x_-+(\sqrt{g^2+t^2}-g)x_+\big).
\]
The separate probe loss is the last term of \eqref{eq:stack-half}.
The factor $1/2$ is attained. Theorem~\ref{thm:scalar-floor}
quantifies the limitation of the resulting scalar design.
Corollary~\ref{cor:fixed-round} shows why the particular
relaxation studied there cannot give $1560$ at index $42$.
The proof uses a two-mark estimate in
Proposition~\ref{prop:activation-split}. A power argument gives
a further refinement in Corollary~\ref{cor:activation-powers}.

\par\medskip
\noindent\textbf{Comparison of the transport methods.}
Table~\ref{tab:methods} distinguishes the original arithmetic inputs,
the counting improvements in earlier work and the changes made here.
The previous envelopes in Table~\ref{tab:fourth} are compared under
their respective assumptions.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.22}
\refstepcounter{table}\label{tab:methods}
\textbf{Table~\thetable.} Changes in the mathematical construction.\\[3pt]
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{30mm}
>{\raggedright\arraybackslash}p{34mm}
>{\raggedright\arraybackslash}p{31mm}
>{\raggedright\arraybackslash}p{49mm}@{}}
\toprule
Step & OpenAI \cite{OA,Code} & Yao \cite{Yao} & This article\\
\midrule
Local auxiliary forms & Witt weights and power divisibility &
Moment and joint counting (rows M and J) &
Reflected orders, simultaneous evaluation and refined local rows
(Theorem~\ref{thm:c} and Appendix~\ref{sec:fourpairs})\\
Prescribed values & Generic span &
Inherited arithmetic comparison &
Determinant-dependent loss (Theorem~\ref{thm:span-affine})\\
Channel and packet construction & Transport and price estimates &
Modified arithmetic implication &
Two periodic colours, $s^2$ variables, unequal channel budgets
(Theorem~\ref{main:polar})\\
Integral transport & Integral replacements &
Modified Lean development &
Orbit blocks, including short blocks, and synchronized congruences
(Section~\ref{sec:path})\\
Cost and activation & Price and recovery &
Arithmetic comparison of Section~4 in \cite{Yao} &
Sharp half-loss for the masks and split marked bounds
(Propositions~\ref{prop:stack-half}, \ref{prop:activation-split})\\
Proof status & External project &
Row M formalized according to \cite[Section~20]{Yao}. Row J also
uses a paper argument &
Uses the two external theorems identified above. The modified
transfer awaits independent formal verification\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}

\par\medskip
\noindent\textbf{Related approaches.}
The cited works also address different local compatibility, height
and decoding problems. The scopes in Table~\ref{tab:related} describe
the cited statements and distinguish them from the arithmetic
inputs of Theorem~\ref{thm:rev-trans}. These entries do not claim an
independent certification of the external manuscripts.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.2}
\refstepcounter{table}\label{tab:related}
\textbf{Table~\thetable.} Related methods and the scope of comparison.\\[3pt]
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{35mm}
>{\raggedright\arraybackslash}p{53mm}
>{\raggedright\arraybackslash}p{55mm}@{}}
\toprule
Source & Scope of the result & Relation to the present argument\\
\midrule
R. Barritz \cite[Theorems~1.1--1.2]{BarritzGlue},
\cite[Theorem~1.1]{BarritzCubic} &
Constant gluing for iterated Eisenstein polynomials, including a cubic fluctuation estimate &
Comparison of pairwise compatibility and simultaneous lifting. The restriction to constant residues does not supply a rank bound for general Witt jets.\\
R. Barritz \cite[Theorems~1.1--1.2]{BarritzCauchy},
\cite[Theorem~1.1]{BarritzHessian}, \cite{BarritzBernoulli} &
Smoothability, Boolean Hessian lifting and Bernoulli tail estimates &
Distinct algebraic or probabilistic settings. The present rank estimates use the hypotheses in Sections~\ref{sec:joint-polar} and~\ref{sec:ranks}.\\
T. Eto \cite[Example~4.1]{Eto} &
Explicit Witt example of length two, $p=3$, weight seven and directional order three &
Local comparison. The present application also needs power orders, evaluation and transport.\\
F. Alderliefste (contributor, \cite{Alder}) &
Two-label decoding by weighted support and separation &
Lemma~\ref{lem:revised-volume} uses the fixed-multiplier criterion. The sharper two-label estimate has different hypotheses.\\
H. Pasten \cite[Theorem~1.1]{Pasten} &
$\log\log c\ll W/\log W$ for large $W$ &
Asymptotic radical estimate. It provides a different comparison from an explicit cutoff at fixed positive deficit.\\
T. Tanaka \cite[Theorems~1.2--1.3]{Tanaka} &
Reported subexponential estimate over each fixed number field &
Weighted determinant and height approach. A general rational Witt transport cutoff is outside the numerical comparison here.\\
Y. Zhang and Y. Yang \cite{ZhangYang} &
Higher $abc$ for nondegenerate integer tuples under truncated Vojta &
Conditional multi-term estimate with exponent $\binom{\ell-1}{2}+\varepsilon$ for $\ell$ summands and $\varepsilon>0$.\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}

\section{Proof strategy and dependencies}
Fix the integers and all labels before passing to large residue
characteristic. The matrix certificate is polarized, decoded, and
tested against a prefix and a spike. The common error is expanded
by levels before taking ranks. Inactive factors are restored only
after both rank bounds have been applied to the same tensor.
The marked comparison then excludes large $H$.
\begin{center}
\begin{tikzpicture}[>=Stealth,
 b/.style={draw,rounded corners=2pt,align=center,font=\small,
 text width=39mm,minimum height=12mm},
 h/.style={b,draw=linkred,dashed},k/.style={b,fill=black!5,thick}]
\node[h] (l) at (-5,0) {Span and reflections\\Appendices~\ref{sec:fourpairs}--\ref{sec:alt-square}};
\node[b] (pol) at (0,0) {Polarization\\Theorem~\ref{main:polar}};
\node[b] (p) at (5,0) {Orbit blocks\\Section~\ref{sec:path}};
\node[b] (j) at (-5,-2) {Primitive labels\\Theorem~\ref{thm:bezout}};
\node[b] (d) at (0,-2) {Periodic decoder\\Lemma~\ref{lem:revised-volume}};
\node[b] (c) at (5,-2) {Common path\\Theorem~\ref{thm:b}};
\node[h] (a) at (-5,-4) {Price theorem\\Section~\ref{sec:price-laws}};
\node[b] (r) at (5,-4) {Two ranks\\Lemma~\ref{lem:cuts}};
\node[b] (s) at (0,-4) {Restoration\\Section~\ref{sec:route}};
\node[k] (t) at (0,-6) {Activation and height\\Theorem~\ref{thm:rev-trans}};
\foreach \i/\j in {l/j,j/d,pol/d,p/c,c/r,d/s,r/s,a/s,s/t}
 \draw[->] (\i)--(\j);
\draw[->] (a.south) |- (t.west);
\end{tikzpicture}
\end{center}
Dashed boxes mark uses of the two external theorems.
The arrows depict uses, including the use of Theorem~\ref{thm:b}
on the common path. The polynomial identity itself is unconditional.
The additive correction in Appendix~\ref{sec:defect} is
independent of this chain. All decimal parameters are rationals.
In Sections~\ref{sec:joint-polar}--\ref{sec:bezout} the
parameters of each local lemma are scoped to its construction.
The common arithmetic choice starts in Section~\ref{sec:design}.

\subsection*{Notation for the transport argument}
\begin{center}\small
\begin{tabular}{@{}p{0.26\linewidth}p{0.66\linewidth}@{}}
\toprule
Symbols & Meaning and first detailed construction\\
\midrule
$s,\Pi,D,T$ & Witt length, last slot weight, total weight $D=T\Pi$
and its multiplier (Section~\ref{sec:bezout}).\\
$k,m_{\rm var},n$ & Digit scale, number of input vectors and number of
polarized channels (Section~\ref{sec:design}).\\
$q,\eta,b_0,v_0$ & Channel budget, small aperture, small and ambient
dimensions per channel (Lemma~\ref{lem:revised-volume}).\\
$\bb,B,\kappa,g$ & Inverse allowed fraction, input log budget, rank
multiplier and right gap in \eqref{eq:revised-design}.\\
$\D,N_r,N_c$ & Per-channel list length and the row and column counts
of an integral probe (Sections~\ref{sec:path} and~\ref{sec:bezout}).\\
$U,U^+,C$ & Old stack, extended stack and first spike in
Section~\ref{sec:price-laws}. The digit polynomials in Section~6 are local.\\
$\Phi,\pc,\bp,v$ & Rational price, stack benchmark and log sizes of
the full small and ambient packets in Section~\ref{sec:price-laws}.\\
\bottomrule
\end{tabular}
\end{center}

\section{Two truncations and a common path}\label{sec:cut}
\begin{proof}[Proof of Theorem~\ref{thm:b}]
Replace each factor by \(F_j+(u-1)C_j+(v-1)I_j\).
The coefficient polynomial of \(P_{S,T}\) is
\((u-1)^{|S|}(v-1)^{|T|}\). For \(h>0\) its first factor contributes
\[
 \sum_{j=0}^{\min(d,h)}(-1)^{h-j}\binom hj=b_d(h).
\]
If \(h\le d\) this is the full binomial sum. Otherwise Pascal's identity
cancels consecutive terms leaving \((-1)^{h+d}\binom{h-1}d\).
The empty factor contributes one. Multiplying the two independent
sums and subtracting cancels the empty pattern. The computation is
integral, so reduction modulo a prime preserves the statement.
\end{proof}
\begin{proposition}[Several kinds of error]\label{prop:many-errors}
Work over any commutative ring with identity. At each of $n$ positions let
$F_i=G_i+\sum_{j=1}^r E_{ij}$ in a module. In the ordered tensor
product of $G_i+\sum_j z_j E_{ij}$ retain the coefficients whose
count vectors lie in a finite lower set $\mathcal D\subseteq
\mathbb N^r$ containing $0$, then add them to form $Q_{\mathcal D}$.
Here lower means closed under coordinatewise decrease.
A pattern chooses either $F_i$ or one $E_{ij}$ at each position.
If its counts of the errors are $h=(h_1,\ldots,h_r)\ne0$, its
coefficient in the corresponding expansion of
$\bigotimes_i F_i-Q_{\mathcal D}$ is
\[
 -a_{\mathcal D}(h),\qquad
 a_{\mathcal D}(h)=
 \sum_{\substack{k\le h\\ k\in\mathcal D}}
       (-1)^{|h|-|k|}\prod_j\binom{h_j}{k_j},
 \qquad |h|=\sum_j h_j .
\]
The coefficient at $h=0$ is zero. Every nonempty pattern with
$h\in\mathcal D$ vanishes in this expansion. For a box with
cutoffs $d_j$, a surviving pattern has $h_j>d_j$ for each
$j$ for which $h_j>0$. In particular, let $c_j>0$ be savings
per error and let $P(S)$ be a charge for the set $S$ of kinds
present. If
\[
 \sum_{j\in S} c_j(d_j+1)\ \ge P(S)+D_0
\]
for every nonempty $S$, then every surviving pattern saves at
least $D_0$ after the charge.
\end{proposition}
\begin{proof}
Replace the $i$th factor by $F_i+\sum_j(z_j-1)E_{ij}$.
For a fixed choice of error positions the scalar polynomial is
$\prod_j(z_j-1)^{h_j}$. The binomial theorem gives the formula
after retaining the specified coefficients and subtracting.
If $h\in\mathcal D$, all the monomials of that polynomial are
retained and their sum is its value at $(1,\ldots,1)$. The
constant pattern cancels against $\bigotimes_i F_i$. For a box
the sum factors as $\prod_j b_{d_j}(h_j)$ by the one-variable
calculation above. Thus every kind present has multiplicity at
least $d_j+1$, proving the savings assertion by addition.
The expansion is an identity of labelled terms and needs no
linear independence of the tensors.
\end{proof}

For example at \(n=3,d=e=1\) the six terms with exactly one error
of each type have coefficient zero in the difference expressed in the
\(F,C,I\) variables. A truncation by total degree two alone retains
mixed terms of type \(C,C,I\) in its error. That single individual
factor could cost the whole list.

Let \(F(x)\) be a section from a space of dimension \(b_0\) into one of
dimension \(v_0\), with common left inverse \(\pi\). For a list \(x\)
of \(\D\) masks let \(F_x\) be its block diagonal matrix. Use
\(R^{[d]}=R\otimes 1_d\) with \(1_d\) the identity. Define
\[
 E(x,y;R)=R^{[v_0]}F_x-F_y R^{[b_0]}.
\]
All its blocks are killed by \(\pi\), since the block at \(z,w\) is
\(R_{zw}(F(x_w)-F(y_z))\). Direct insertion of the intermediate section gives
\begin{equation}\label{eq:tel}
 E(x,z;LU)=L^{[v_0]}E(x,y;U)+E(y,z;L)U^{[b_0]} .
\end{equation}
This is the transport identity of \cite[Lemma 50.3]{PM}. In a common
path \(U=U_m\cdots U_1\), with lists \(x^0,\ldots,x^m\), write \(E_\ell\)
for the discrepancy of step \(\ell\), and \(u=x^m\). Let \(L_{ij}\)
be the subsequent transport at position \(i\), channel \(j\), from \(u\)
to \(z_{ij}\). Put \(R_{ij}=L_{ij}U\). For fixed \(i,j\) use
\[
 \begin{aligned}
 F_j&=R_{ij}^{[v_0]}F_{x^0}, & G_j&=F_{z_{ij}}R_{ij}^{[b_0]},\\
 C_j&=\sum_{\ell=1}^m C_{j,\ell},&
 I_j&=E(u,z_{ij};L_{ij})U^{[b_0]},\\
 C_{j,\ell}&=(L_{ij}U_m\cdots U_{\ell+1})^{[v_0]}
 E_\ell(U_{\ell-1}\cdots U_1)^{[b_0]} .
 \end{aligned}
\]
The last formula has empty products interpreted as identities.
Equation~\eqref{eq:tel} gives \(F_j=G_j+C_j+I_j\).
One may apply Theorem~\ref{thm:b} at each fixed position and each
tuple of matrix block indices. These indices remain in the final tensor.

\section{A common degree budget for Witt polarization}\label{sec:joint-polar}

We use the polarization strategy of OpenAI \cite[Section~5]{OA},
including the use of a Koszul complex, reduction modulo large primes and
duality for Witt addition. The change is to put \emph{one} degree bound
on a full block of generators of weight \(p^{s-1}\) in each channel.
The generators within that block interact in the adjoint calculation.
We give the linear algebra and the passage to Witt vectors explicitly.

Throughout this section fix integers \(1\le m\le n\), \(s\ge2\),
\(q\ge1\) and an integral \(n\times m\) matrix \(A\) satisfying
\begin{equation}\label{eq:polarmom}
 \sum_{j=1}^n(Au)_j^2=n\|u\|^2,\qquad
 \sum_{j=1}^n(Au)_j^4\le3n\|u\|^4
 \quad (u\in\mathbb R^m).
\end{equation}
For a prime \(p\), put \(\Pi=p^{s-1}\). Let \(C_b\) be the
polynomial ring over \(\mathbb F_p\) in the slots of \(b\) Witt vectors
of length \(s\), with weight \(p^\ell\) on slot \(\ell\).
Write \(C_{b,\le d}\) for the span of monomials of weight at most \(d\).
We use Witt addition and the map \(z\mapsto Az\) given by integer
linear combinations in the additive group. A jet through weight \(r\)
at \(z\) records the coefficients of increment weight at most \(r\)
after translating by \(z\).

\begin{theorem}[Polarization with a common budget]\label{thm:joint-polar}
For every sufficiently large \(p\), and every integer
\(0\le d\le nq\Pi/11\), there is a linear map
\[
 \mathcal{P}:C_{m,\le d}\longrightarrow C_{n,\le d},
 \qquad \mathcal{P}1=1 ,
\]
of weight strictly less than \((q+s)\Pi\) in each individual output
vector. If two inputs agree on jets through weight \(r\ge0\) at \(z\),
their images agree through the same weight at \(Az\).
The threshold for \(p\) depends only on \(A,m,n,q,s\).
\end{theorem}

\subsection{A block of ordinary variables}
For a field \(K\) set
\[
 R_K=\bigotimes_{j=1}^n
 K[Z_{j0},\ldots,Z_{j,s-1}]/(Z_{j0},\ldots,Z_{j,s-1})^{q+1},
 \qquad S_K=K[Y_{ih}:1\le i\le m,\ 0\le h<s].
\]
Use ordinary degree one for all these generators. Regard \(R_K\)
as an \(S_K\)-module by \(Y_{ih}\mapsto L_{ih}=\sum_j A_{ji}Z_{jh}\).
By a free basis through degree \(d_0\) we mean homogeneous elements
\(b_\lambda\) for which the products \(Y^\nu b_\lambda\) with
\(|\nu|+\deg b_\lambda=e\) are a basis in each degree \(0\le e\le d_0\).
We will use \(d_0=\lfloor nq/11\rfloor\).

\begin{lemma}\label{lem:polar-block}
Over \(\mathbb R\), and over \(\mathbb F_p\) for all sufficiently large
\(p\), \(R_K\) has a free basis through degree \(d_0\) containing \(1\).
The elements may be taken to be monomials.
\end{lemma}
\begin{proof}
First use \(K=\mathbb R\). Give the monomials within a single block
an orthogonal inner product with
\[
       \|Z^\nu\|^2=\nu!\,\frac{q!}{(q-|\nu|)!}\qquad(|\nu|\le q),
\]
and take the tensor product inner product over blocks. Write \(X_h\)
for multiplication by \(Z_h\) in one block, \(N=\sum_h Z_h\partial_h\)
for its degree operator, and \(\partial_h\) for differentiation of the
unique representative of degree at most \(q\).
The ratio of the squared norms of \(Z^{\nu+e_h}\) and \(Z^\nu\)
is \((\nu_h+1)(q-|\nu|)\) when \(|\nu|<q\). Thus
\(X_h^*=(q-N)\partial_h\). In block degree \(b\) we get
\[
 [X_h^*,X_\ell]=(q-b)\,\delta_{h\ell}-Z_\ell\partial_h .
\]
For \(b=q\) the first product in the commutator vanishes by
truncation, and the second equals \(Z_\ell\partial_h\).
The matrix \(M=(Z_\ell\partial_h)_{h\ell}\) on \(s\) copies of
degree \(b\) is self-adjoint, since on that degree the monomial norm
squared is a fixed multiple of \(\nu!\).
Its square has entries
\[
 \sum_\ell Z_\ell\partial_h Z_t\partial_\ell
 =\delta_{ht}N+Z_t\sum_\ell Z_\ell\partial_\ell\partial_h
 =b\delta_{ht}+(b-1)Z_t\partial_h .
\]
Hence \((M-bI)(M+I)=0\), so \(M\le bI\). The commutator matrix is
bounded below by \((q-2b)I\), uniformly in the block size \(s\).

Let \(V\) have orthonormal basis indexed by \(\alpha=(i,h)\);
write \(\iota_\alpha\) for contraction and \(\epsilon_\alpha\)
for exterior multiplication by that basis vector.
The Koszul differential on \(R_{\mathbb R}\otimes\bigwedge V\) is
\(\partial=\sum_\alpha L_\alpha\iota_\alpha\).
It squares to zero since the \(L_\alpha\) commute.
Using
\(\iota_\eta\epsilon_\alpha+\epsilon_\alpha\iota_\eta
=\delta_{\alpha\eta}I\), its Laplacian is
\[
 \partial\partial^*+\partial^*\partial
 =\sum_\eta L_\eta L_\eta^*
  +\sum_{\alpha,\eta}[L_\alpha^*,L_\eta]\epsilon_\alpha\iota_\eta .
\]
The first sum is positive semidefinite. The second preserves each
multidegree \((b_1,\ldots,b_n)\) in the \(n\) blocks, since operators
in distinct blocks commute. In exterior degree one, for
\(v=(v_{ih})\) in this multidegree, put \(w_{jh}=\sum_iA_{ji}v_{ih}\)
and \(\|w_j\|^2=\sum_h\|w_{jh}\|^2\). The block estimate bounds
the quadratic form of the second sum from below by
\[
       \sum_j(q-2b_j)\|w_j\|^2 .
\]
Indeed \(\epsilon_\alpha\iota_\eta\) acts as the matrix unit
with row \(\alpha\) and column \(\eta\), and the contribution from
block \(j\) involves \(A_{ji}A_{ji'}\) for rows and columns
\((i,h),(i',\ell)\).

The moment bounds give
\(\sum_j\|w_j\|^2=n\|v\|^2\) and
\(\sum_j\|w_j\|^4\le3n\|v\|^4\).
For the latter, expand the \(v_{ih}\) in an orthonormal basis and
list their coordinate columns over \(i\), for all \(h\) and all
basis elements, as \(u_a\in\mathbb R^m\). Then
\[
 \sum_j\|w_j\|^4
 =\sum_{a,c}\sum_j(Au_a)_j^2(Au_c)_j^2
 \le 3n\sum_{a,c}\|u_a\|^2\|u_c\|^2
 =3n\|v\|^4
\]
by Cauchy--Schwarz and \eqref{eq:polarmom}. For \(v\ne0\), put
\(z_j=\|w_j\|^2/\|v\|^2\), \(x_j=b_j/q\), \(\mu=n^{-1}\sum_j x_j\).
The second moment of \(z_j-1\) is at most \(2\), and that of
\(x_j-\mu\) is at most \(\mu(1-\mu)\) since \(0\le x_j\le1\).
For \(\sum_j b_j\le d_0\) we conclude
\[
 \frac1n\sum_j x_j z_j
 \le\mu+\sqrt{2\mu(1-\mu)}
 \le\frac{1+\sqrt{20}}{11}<\frac12.
\]
Both terms increase for \(0\le\mu\le1/11\).
Thus the Laplacian is positive definite in exterior degree one
through coefficient degree \(d_0-1\).
Every cycle in that range is a boundary. Otherwise its orthogonal
projection to the complement of the boundaries would be a nonzero
cycle killed also by \(\partial^*\), contradicting positivity.

These exactness assertions persist modulo all sufficiently large
primes. In each of the finitely many degrees the two consecutive
differentials have integral matrices in the monomial bases.
For each positive rank retain one nonzero minor of that rank.
Avoiding their prime divisors preserves the ranks, since every
larger minor is zero over \(\mathbb Z\).

For either field choose monomial lifts \(b_\lambda\) of homogeneous
bases of \(R_K/\sum_\alpha L_\alpha R_K\), including \(1\) in degree
zero. The products in the statement span by induction on degree,
after reduction modulo the \(L_\alpha\). To prove independence let
\(F=\bigoplus_\lambda S_K e_\lambda\), with \(\deg e_\lambda=\deg b_\lambda\),
and \(\varphi(e_\lambda)=b_\lambda\). Suppose a nonzero homogeneous
element \(f\) of smallest degree \(e\le d_0\) belongs to its kernel.
Reduction modulo the \(Y_\alpha\) shows that \(e>0\) and
\(f=\sum_\alpha Y_\alpha f_\alpha\). Then
\((\varphi(f_\alpha))_\alpha\) is a cycle in coefficient degree
\(e-1\), hence has the form
\(\varphi(f_\alpha)=\sum_\eta L_\eta g_{\alpha\eta}\)
with \(g_{\alpha\eta}=-g_{\eta\alpha}\), \(g_{\alpha\alpha}=0\).
Lift these coefficients homogeneously to \(F\), retaining
antisymmetry and zero diagonal, with the zero lifts in negative degree.
Subtracting the corresponding sums
\(\sum_\eta Y_\eta\widetilde g_{\alpha\eta}\) from \(f_\alpha\)
does not change \(f\), and puts all new coefficients in the kernel
in degree \(e-1\). They vanish by minimality, a contradiction.
\end{proof}

\subsection{Distributions for the additive Witt group}

Let \(\mathcal{D}_b\) denote the direct sum of the duals of the homogeneous
parts of \(C_b\). Its multiplication is convolution for Witt addition,
\[
       (uv)(f)=(u_X\otimes v_Y)\big(f(X+Y)\big).
\]
It is commutative and associative, with identity evaluation at zero.
Homogeneity of the addition polynomials makes the grading additive,
also separately in each vector. The pushforward \(A_*:\mathcal{D}_m
\to\mathcal{D}_n\) given by \(A_*u(f)=u(f(A X))\) is a graded algebra
map since \(A\) is additive. Products and substitutions here refer
to polynomial identities over \(\mathbb F_p\), not just identities
of functions on the prime field.

\begin{lemma}\label{lem:polar-witt}
For each vector \(j\) and \(0\le h<s\) let \(\xi_{jh}\) extract
the coefficient of \(X_{j,0}^{p^h}\), with every other exponent zero.
In weights below \(p^s\), the monomials in these generators,
of weights \(p^h\), form a basis of \(\mathcal{D}_b\).
Writing \(\eta_{ih}\) for the corresponding source generators
of \(\mathcal{D}_m\) and \(\xi_{jh}\) for those of \(\mathcal{D}_n\), we have
\[
 A_*\eta_{ih}=\sum_{j=1}^n A_{ji}\xi_{jh}
              +F_{ih}(\xi_{j\ell}:\ell<h).
\]
Each nonzero remainder is homogeneous of weight \(p^h\).
\end{lemma}

\begin{proof}
For a single vector let \(e_{\ell,a}\) extract the coefficient
of \(X_\ell^a\), \(a\ge1\). We first show
\(e_{\ell,a}^p=e_{\ell+1,a}\) for \(\ell+1<s\).
In the polynomial \(f(X^{(1)}+\dots+X^{(p)})\), identify all \(p\)
input vectors with \(X\). Terms whose exponent arrays are not
constant under cyclic permutation come in orbits of size \(p\)
with equal coefficients and vanish after identification. The
coefficient of \(X_\ell^{pa}\) that remains is \(e_{\ell,a}^p(f)\).
The same polynomial after identification is \(f(pX)\), and in
characteristic \(p\) one has \(pX=(0,X_0^p,\ldots,X_{s-2}^p)\)
by the Witt identity \cite[Section~2]{OA}. This proves the
claim. Iteration gives \(\xi_h^{p^\ell}=e_{\ell,p^h}\).

For a slot monomial \(X^\alpha\) of weight below \(p^s\), write
\(\alpha_\ell=\sum_{h=0}^{s-1}a_{\ell h}p^h\),
\(0\le a_{\ell h}<p\). Match it with
\[
       \prod_{\ell,h} e_{\ell,p^h}^{a_{\ell h}}
         =\prod_h \xi_h^{\sum_\ell a_{\ell h}p^\ell}.
\]
This is a bijection to the formal monomials of the same weight
in the \(\xi_h\) by transposing the digit array. The pairing is
triangular for lexicographic comparison from the highest slot
downwards. Indeed, in a sum of input vectors, slot \(\ell\)
is the sum of the input slots \(\ell\) plus a polynomial in strictly
lower slots. Using a lower term decreases the exponent at the
highest slot where this happens. For the diagonal only the sums
of slots contribute. Their multinomial coefficient for slot \(\ell\)
is \(\prod_h a_{\ell h}!\) modulo \(p\). To see this, raise the
sum to \(\alpha_\ell\) by factoring it as a product of sums of
\(p^h\)-th powers raised to \(a_{\ell h}\). Since \(a_{\ell h}<p\),
assigning the prescribed single power to each factor is forced
up to permutation within each digit. The diagonal is therefore
nonzero. Tensoring over vectors proves the assertion, including
the separate grading in each vector.

For the pushforward pair against \(X_{j,0}^{p^h}\). This is primitive
for addition, meaning that its value on a sum is the sum of its
values. Every product of two positive-weight distributions vanishes
on it. Thus the coefficient of \(\xi_{jh}\) is
\(A_{ji}^{p^h}=A_{ji}\) in \(\mathbb F_p\). All other terms of the
same weight are products of generators of smaller weight.
\end{proof}

\subsection{Lifting the common budget and transposing}

\begin{proof}[Proof of Theorem~\ref{thm:joint-polar}]
Choose \(p>nq\) large enough for Lemma~\ref{lem:polar-block}.
In particular \(d<p^s\). Work in the polynomial presentations of
Lemma~\ref{lem:polar-witt} through weight \(d\), using only products
of total weight in this range. Write
\[
 c_h=p^{s-1-h},\qquad Z_{jh}=\xi_{jh}^{c_h},\qquad
 Y_{ih}=\eta_{ih}^{c_h}.
\]
All the displayed powers have weight \(\Pi\). In the output algebra
of distributions impose the homogeneous ideal
\[
 I=\sum_{j=1}^n (Z_{j0},\ldots,Z_{j,s-1})^{q+1},\qquad
 R'=\mathbb F_p[\xi_{jh}]/I .
\]
This is a sum of ideals extended to the full polynomial algebra.
The quotient is free over \(R_{\mathbb F_p}\) on monomials in
the \(\xi_{jh}\) with each exponent less than \(c_h\).
Indeed, before quotienting this follows from division of each
exponent by \(c_h\) with remainder. The ideal imposes the same
relations on the coefficient of every such remainder independently.

First let the source act via the linear forms
\(U_{ih}=\sum_j A_{ji}\xi_{jh}\).
Since \(A^{\mathsf T}A=nI_m\) by \eqref{eq:polarmom} and \(p>n\),
we can complete them, separately for each \(h\), to an invertible
linear change \(U_{1h},\dots,U_{nh}\) over \(\mathbb F_p\).
The \(c_h\)-th powers of these coordinates are obtained by the
same change in the \(Z_{jh}\) by Frobenius. Their polynomial
subalgebra before quotienting is therefore exactly
\(\mathbb F_p[Z_{jh}]\). The same freeness argument now applies
to the remainders in the \(U_{jh}\), without changing the original
ideal \(I\). In particular \(U_{ih}^{c_h}=L_{ih}\) for \(i\le m\).

Take the monomial basis \(b_\lambda(Z)\) from
Lemma~\ref{lem:polar-block}. In \(R'\) define
\[
        B_{\lambda,\nu}=b_\lambda(Z)
            \prod_{m<j\le n,\ 0\le h<s} U_{jh}^{\nu_{jh}},
          \qquad 0\le\nu_{jh}<c_h .
\]
The products \(\prod_{i\le m,h}U_{ih}^{a_{ih}} B_{\lambda,\nu}\)
are a basis through weight \(d\).
For each \(a_{ih}\) divide by \(c_h\) with remainder. The remainders
together with \(\nu\) give precisely the free remainder basis just
described. The quotient exponents give a product of the \(L_{ih}\)
on \(b_\lambda\), in ordinary degree at most
\(\lfloor d/\Pi\rfloor\le d_0\), exactly the basis in the block lemma.
Conversely each pair of these basis choices yields a unique such
product, subject to the total weight bound.

We now replace the factors \(U_{ih}\) for \(i\le m\) in these products
by \(A_*\eta_{ih}\), keeping \(B_{\lambda,\nu}\) fixed.
Give \(\xi_{jh}\) auxiliary degree \(h p^h\).
The ideal \(I\) is homogeneous in this grading, as are the original
basis products. Every monomial in \(F_{ih}\) has auxiliary degree
at most \((h-1)p^h\) if \(h\ge1\), and \(F_{i0}=0\).
The new products equal their old counterparts plus terms of strictly
smaller auxiliary degree. In each weight the change is triangular
with diagonal one. Thus the new products are again a basis.

In this last basis project to the summand indexed by
\(B_{\lambda,\nu}=1\), sending \((A_*\eta)^a\) there to \(\eta^a\).
Composing with the quotient gives a graded linear map
\(\mathcal{R}:\mathcal{D}_{n,\le d}\to\mathcal{D}_{m,\le d}\) with
\(\mathcal{R}(1)=1\) and
\[
        \mathcal{R}((A_*v)u)=v\mathcal{R}(u)
        \qquad(\deg v+\deg u\le d).
\]
Indeed multiplication by a source monomial only increases the
corresponding powers in the new products. Moreover every surviving
monomial of \(R'\) has weight in channel \(j\) bounded by
\[
 q\Pi+\sum_{h=0}^{s-1}(c_h-1)p^h
       =(q+s)\Pi-\sum_{h=0}^{s-1}p^h <(q+s)\Pi .
\]
Consequently every distribution of greater channel weight is killed
by the quotient, using the separate grading of
Lemma~\ref{lem:polar-witt}.

Transpose \(\mathcal{R}\) to obtain \(\mathcal{P}\) in the theorem.
It fixes \(1\) by gradedness and the value of \(\mathcal{R}\) at \(1\).
The channel bound follows by pairing with coefficient extractions.
For a homogeneous distribution \(u\) of weight at most \(d\) in
the output increments, there is a polynomial identity in \(X\)
\[
   u_U\big((\mathcal{P}f)(AX+U)\big)
          =\mathcal{R}(u)_V\big(f(X+V)\big).
\]
In fact pairing both sides in \(X\) against any homogeneous \(v\)
of weight at most \(d-\deg u\) gives, respectively,
\(((A_*v)u)(\mathcal{P}f)\) and \((v\mathcal{R}(u))(f)\).
These agree by the module identity. Larger weights give zero by
homogeneity of the additions and the degree bound on \(f\).
Specializing \(X=z\) and taking \(u\) to be each coefficient
extraction of weight at most \(r\) proves the assertion on jets,
since \(\mathcal{R}\) preserves weight. Weights above \(d\) vanish
automatically. This proves the theorem.
\end{proof}

\subsection{An integral matrix for common-budget polarization}
\label{sec:gaussian-polar}
The commutator in Lemma~\ref{lem:polar-block} tests
how much squared Euclidean norm can be concentrated on a small
fraction of the rows. For Gaussian matrices and arbitrary row
erasures see Han and Xu \cite[Section~1]{HanXu}. We give the
estimate needed here, including rounding to an integral matrix.
The proof uses a scalar truncation of the squared normal variable.

\begin{lemma}\label{lem:gaussian-rows}
Let $k,n,m$ be integers with $k\ge10^{30}$,
$10^{18}m\le n\le k^6$, $1\le m\le k^2$, and put $\alpha=0.124$.
There is an integral $n\times m$ matrix $A$
of row $\ell^1$ norms at most $k^5$ such that
\begin{equation}\label{eq:gaussian-rows}
 \sum_{j=1}^n (1-2x_j)(Au)_j^2>0
 \quad\left(0\ne u\in\mathbb R^m,\quad
 0\le x_j\le1,\quad \sum_jx_j\le\alpha n\right).
\end{equation}
\end{lemma}
\begin{proof}
Take an $n\times m$ matrix $G$ with independent standard normal
entries. For a fixed unit vector $u$, the variables $Y_j=(Gu)_j^2$
are independent copies of $Y=Z^2$ with $Z$ standard normal.
Put $a=1.54$, $\lambda=a^2=2.3716$, and $V=(Y-\lambda)_+$,
where $r_+=\max(r,0)$. Writing $c=(2\pi)^{-1/2}$, integration by
parts gives
\[
 \mathbb EV=1-\lambda+2c\left(
 ae^{-\lambda/2}+(\lambda-1)\int_0^a e^{-z^2/2}\,dz\right)<0.205908.
\]
Indeed $c<0.39894229$. One can check $\pi>3.1415926$ from
$\pi=16\arctan(1/5)-4\arctan(1/239)$ by taking six terms of the
first alternating series and three of the second. The identity
follows by the tangent addition formula, with
$4\arctan(1/5)-\arctan(1/239)\in(0,\pi/2)$.
Taylor's formula through degree twelve in $z^2/2$ gives the
rational upper bound
\[
 1-\lambda+2(0.39894229)a
   \sum_{j=0}^{12}\frac{(-\lambda/2)^j}{j!}
      \left(1+\frac{\lambda-1}{2j+1}\right)<0.205908.
\]

For $U=Y,-Y,V$ and $\tau=10^{-7}$, Taylor's formula gives
\[
 \mathbb E e^{\tau U}
 \le 1+\tau\mathbb EU+\tfrac12\tau^2\mathbb E(Y^2 e^{Y/10})
 \le\exp(\tau\mathbb EU+3\tau^2).
\]
Here differentiating $\mathbb E e^{vY}=(1-2v)^{-1/2}$ twice at
$v=1/10$ gives $3(4/5)^{-5/2}<6$. By independence and Markov's
inequality the probability that a sample mean exceeds its mean by
$10^{-6}$ is at most
$\exp(n(3\tau^2-10^{-6}\tau))=\exp(-7\cdot10^{-14}n)$.
Choose an $\varepsilon$-net on the unit sphere for
$\varepsilon=10^{-7}$, of size at most $(1+2/\varepsilon)^m$.
A maximal $\varepsilon$-separated set works by comparing disjoint
balls of radius $\varepsilon/2$ with the ball of radius
$1+\varepsilon/2$. The probability of any failure on the net
or of an entry of $G$ exceeding $k/2$ in absolute value is at most
\[
 3\exp(17m-7\cdot10^{-14}n)+2nm\exp(-k^2/8)<1.
\]
For the second term use $\mathbb E e^{vZ}=e^{v^2/2}$ with
$v=\pm k/2$. For the last inequality $n\ge10^{18}m$ and
$nm\le k^8$ suffice. Fix one successful matrix.

For $u\in\mathbb R^m$ let $f(u)=\|Gu\|_2/\sqrt n$ and
$h(u)=\sup_x\|(\sqrt{x_j}(Gu)_j)_j\|_2/\sqrt n$, where $x$
ranges over the weights in \eqref{eq:gaussian-rows}. Both functions
satisfy the triangle inequality, and $h\le f$. On the net we have
\[
  1-10^{-6}\le f(u)^2\le 1+10^{-6},\qquad
  h(u)^2\le0.205909+\alpha\lambda=0.4999874,
\]
since $x_jY_j\le(Y_j-\lambda)_++x_j\lambda$.
For $M=\sup_{\|u\|_2=1}f(u)$, approximation by a net point gives
$M\le\sqrt{1+10^{-6}}+\varepsilon M$, hence $M<1.000002$.
On every unit vector we thus have
\[
  f(u)\ge\sqrt{1-10^{-6}}-\varepsilon M,\qquad
  h(u)\le\sqrt{0.4999874}+\varepsilon M .
\]
Round $k^2G$ entrywise to nearest integers to form $A$. Each
entry is bounded in absolute value by $k^3$, so each row has
$\ell^1$ norm at most $k^5$. Replacing $G$ by $A/k^2$ changes
each of $f(u),h(u)$ on unit vectors by at most
$\sqrt m/(2k^2)\le1/(2k)$ by Cauchy--Schwarz in each row.
The new values satisfy $f(u)>0.999998$ and $h(u)<0.70710$.
As $0.999998^2>2(0.70710)^2$, homogeneity proves the lemma.
\end{proof}

\begin{proposition}\label{prop:gaussian-polar}
Fix the matrix in Lemma~\ref{lem:gaussian-rows}, an integer
$s\ge2$ and an integer $q\ge1$. For all sufficiently large primes
$p$ put $\Pi=p^{s-1}$. With slot $i$ of weight $p^i$,
the common-budget polarization conclusion of Theorem~\ref{thm:joint-polar} holds
for every integer $0\le d\le0.124nq\Pi$. In particular the graded
linear map from polynomials on $m$ length-$s$ Witt vectors of
weight at most $d$ to those on $n$ vectors fixes $1$, has
individual channel weight strictly below $(q+s)\Pi$, and sends
agreement of jets through any weight at $z$ to agreement through
that weight at $Az$.
\end{proposition}
\begin{proof}
We verify the two changes in the proof of Theorem~\ref{thm:joint-polar}.
In Lemma~\ref{lem:polar-block} take the ordinary degree cutoff
$d_0=\lfloor0.124nq\rfloor$. In exterior degree one the
commutator on any fixed block multidegree $(b_j)$, $0\le b_j\le q$,
is bounded below in quadratic form by
\[
 \sum_j(q-2b_j)\sum_h\left\|\sum_i A_{ji}v_{ih}\right\|^2 .
\]
For $\sum_j b_j\le d_0$, expand each $v_{ih}$ in an orthonormal
basis of its coefficient space. For each $h$ and each basis
coordinate apply \eqref{eq:gaussian-rows} to the column indexed
by $i$ with $x_j=b_j/q$. This gives a positive contribution for
every nonzero column and zero for a zero column. Thus the
Laplacian is positive on nonzero vectors through coefficient
degree $d_0-1$. Exactness and the monomial free basis through
ordinary degree $d_0$ follow by the same cycle and minimal
relation arguments. The two consecutive Koszul matrices in
each such degree have integral entries independent of $p$,
so retaining one nonzero maximal minor for each positive rank
excludes only finitely many primes.

Taking $x=0$ also proves full column rank over $\mathbb R$.
Exclude the prime divisors of a nonzero $m$-row minor of $A$,
and require $p>nq$. The column forms then extend to a linear
coordinate system over $\mathbb F_p$ in every slot, replacing the
use of $A^{\mathsf T}A=nI$. The triangular distribution argument
of Section~\ref{sec:joint-polar} applies because $A$ is integral,
$d<p^s$ and $\lfloor d/\Pi\rfloor\le d_0$. In particular Frobenius
fixes each reduced entry of $A$. The transpose identity is
polynomial, so it persists over every extension of $\mathbb F_p$.
All exclusions on $p$ are made after fixing $A,n,m,q,s$, uniformly
in $d$ and in the evaluation points.
\end{proof}

\subsection{A varying adjoint and complex specialization}
\label{sec:adaptive-polar}

The metric in the ordinary block argument may depend on the degree.
We choose it over $\mathbb C$ and preserve exactness on passing to
integral entries by keeping specified minors nonzero. We first
determine the best scalar test of the form needed for this metric.

\begin{lemma}[A finite scalar test]\label{lem:optimal-test}
Let $Y$ have exponential density $e^{-y}$ on $[0,\infty)$ and let
$a\ge1$ be an integer. For $1\le i\le a$ let $\tau_{a,i}>0$ be
the unique solution of
\[
 1-(1+\tau_{a,i})e^{-\tau_{a,i}}=\frac{i}{a+1}.
\]
Define $M_a=\sum_{i=1}^a e^{-\tau_{a,i}}$. Then
\[
 \max_{\substack{(c_0,\ldots,c_a)\in\mathbb R^{a+1}\\
                  \sum_b c_b=0}}
 \mathbb E\min_{0\le b\le a}(b+c_bY)
 = M_a>\max\{0.186a,(a+1)/4-1/2\}.
\]
The maximum is attained by a strictly decreasing sequence $c_{a,b}$
with $|c_{a,b}|\le a+1$.
\end{lemma}
\begin{proof}
Put $x(t)=1-(1+t)e^{-t}$ for $t\ge0$. This function starts at zero,
has derivative $te^{-t}$ and tends to one, so its inverse $t(x)$
is defined for $0\le x<1$. Abbreviate $\tau_{a,i}$ to $\tau_i$
and set $\tau_0=0$, $\tau_{a+1}=\infty$. For $y\ge0$ let
$b(y)$ count the $i$ in $\{1,\ldots,a\}$ with $\tau_i\le y$.
Then
\[
 \mathbb E\big[Y\mathbf1_{b(Y)=r}\big]
 =\int_{\tau_r}^{\tau_{r+1}} y e^{-y}\,dy=\frac1{a+1}
 \qquad (0\le r\le a).
\]
Thus for any sequence of sum zero,
\[
 \mathbb E\min_r(r+c_rY)
 \le\mathbb E[b(Y)+c_{b(Y)}Y]
 =\mathbb E b(Y)=\sum_{i=1}^a \Pr(Y\ge\tau_i)=M_a.
\]
Choose $c_{a,0}$ so that $c_{a,b}=c_{a,0}-\sum_{i=1}^b1/\tau_i$
sum to zero. These numbers decrease strictly. Successive differences
of $b+c_{a,b}y$ are $1-y/\tau_b$, nonpositive up to $b(y)$
and positive thereafter. The previous upper bound is therefore
attained. Since their mean is zero, the absolute values of the
$c_{a,b}$ are bounded by their range. The right endpoint sum for
the decreasing function $1/t(x)$ gives
\[
 \sum_{i=1}^a\frac1{\tau_i}
 \le(a+1)\int_0^1\frac{dx}{t(x)}
 =(a+1)\int_0^\infty e^{-t}\,dt=a+1 .
\]

Write $h(x)=e^{-t(x)}$ for $x<1$ and $h(1)=0$.
This continuous function is strictly convex since
$h'(x)=-1/t(x)$ increases strictly on $(0,1)$.
The mean of the $a$ grid points $i/(a+1)$ is $1/2$.
Consequently $M_a/a\ge h(1/2)>0.186$. Indeed, for $v=1.68$
and $P=\sum_{j=0}^{10}v^j/j!$,
\[
 2(1+v)<P<e^v\le P+\frac{v^{11}}{11!(1-v/12)}<1/0.186 .
\]
The outer inequalities follow by rational arithmetic and the
upper bound sums a geometric majorant of the tail. Thus
$x(v)>1/2$ and $e^{-v}>0.186$. Finally strict convexity puts
each chord above the graph in the interior of its interval. Hence
\[
 \frac{M_a+1/2}{a+1}>\int_0^1h(x)\,dx
 =\int_0^\infty te^{-2t}\,dt=1/4 .
\]
\end{proof}

\begin{theorem}[Polarization with unequal budgets]\label{thm:adaptive-polar}
Let $1\le m\le n$, $s\ge2$ and $q_1,\ldots,q_n\ge1$ be integers.
Set
\[
 Q=\sum_{j=1}^n(q_j+1),\qquad
 D_{\rm grid}=m+ms\prod_{j=1}^n(q_j+1)^s,\qquad
 d_0=\left\lfloor\sum_j M_{q_j}-2\cdot10^{-6}Q\right\rfloor .
\]
Suppose $Q\ge10^{18}m\max_j(q_j+1)$.
There is an integral $n\times m$ matrix $A$ with entries in
$[0,D_{\rm grid}]$ such that, for all sufficiently large primes $p$
and $0\le d\le d_0\Pi$, there is a graded linear map
$\mathcal P:C_{m,\le d}\to C_{n,\le d}$ fixing $1$.
It carries agreement of jets at $z$ to agreement of the same order
at $Az$, and each output channel $j$ has weight below $(q_j+s)\Pi$.
One always has $d_0\ge0.18599\sum_j q_j$.
In the equal-budget case $q_j=q\ge10^6$ one has
$d_0\ge0.24999nq$.
\end{theorem}
\begin{proof}
\emph{Step 1. One complex matrix for all directions.}
Write $w_j=q_j+1$ and $w_{\max}=\max_j w_j$. For each $a\ge1$
use the maximizing coefficients of Lemma~\ref{lem:optimal-test} and put
\[
 F_a(y)=\frac{1}{a+1}\min_{0\le b\le a}(b+c_{a,b}y).
\]
This function vanishes at zero and has Lipschitz constant at most
one, since each affine function after division does. In particular
$|F_a(y)|\le y$ for $y\ge0$ and $\mathbb E F_a(Y)=M_a/(a+1)$.

Take a matrix $G$ with independent entries $(U+\mathrm iV)/\sqrt2$,
where $U,V$ are independent standard real normal variables.
For any fixed unit $u\in\mathbb C^m$ the rows give independent
$Y_j=|(Gu)_j|^2$ of exponential density $e^{-y}$ on $y\ge0$.
Indeed the real and imaginary parts of each linear combination
are jointly normal with variances $1/2$ and covariance zero, and
polar integration gives the density.
For $U'=Y$ or $-F_a(Y)$ we have $|U'|\le Y$.
For $0\le v\le1/10$, Taylor's formula and $1+r\le e^r$ give
\[
 \mathbb E e^{vU'}\le 1+v\mathbb E U'
   +\tfrac12v^2\mathbb E(Y^2 e^{Y/10})
 \le\exp(v\mathbb E U'+2v^2),
\]
using $\int_0^\infty y^2e^{-0.9y}\,dy=2/(0.9)^3<4$.
Apply this with $v=10^{-7} w_j/w_{\max}$ independently in each
row, first to $U'_j=Y_j$ and then to $U'_j=-F_{q_j}(Y_j)$.
Markov's inequality and $\sum_j w_j^2\le w_{\max}Q$ give
\[
 \Pr\left(\sum_jw_j(U'_j-\mathbb E U'_j)>10^{-6}Q\right)
 \le \exp\!\left((2\cdot10^{-14}-10^{-13})Q/w_{\max}\right).
\]
A maximal $10^{-7}$-separated subset of the complex unit sphere
is a net of cardinality at most $(1+2\cdot10^7)^{2m}$, by disjoint
balls of radius $10^{-7}/2$ in real dimension $2m$.
The sum of the two failure probabilities over this net is at most
$2\exp(34m-8\cdot10^{-14}Q/w_{\max})<1$.
Fix a successful $G$.

Set $J(u)^2=Q^{-1}\sum_j w_j|(Gu)_j|^2$ and
$M=\sup_{\|u\|=1}J(u)$. Approximation by the net gives
$M\le\sqrt{1+10^{-6}}+10^{-7}M$, hence $M<1.000002$.
By the Lipschitz estimate and Cauchy--Schwarz the change of the
weighted mean of the $F_{q_j}$ from a unit $u$ to its net point $v$
is at most
\[
 \frac1Q\sum_jw_j |(G(u-v))_j|
                   \big(|(Gu)_j|+|(Gv)_j|\big)
 \le J(u-v)(J(u)+J(v))\le2\cdot10^{-7}M^2.
\]
Thus for every unit $u$,
\begin{equation}\label{eq:adaptive-test}
 \sum_j w_jF_{q_j}(|(Gu)_j|^2)>
              \sum_j M_{q_j}-2\cdot10^{-6}Q\ge d_0 .
\end{equation}
The last lower bound is nonnegative by
$\sum_j M_{q_j}>0.186\sum_jq_j$ and $Q\le2\sum_j q_j$.
It follows that $G$ has full column rank, since all $F_a(0)=0$.

\emph{Step 2. The varying inner product.}
For $0\le b\le a$ put $f_{a,b}=(b+1)^{-1}\sum_{r=0}^b c_{a,r}$
and set $f_{a,-1}=f_{a,0}$. The $c_{a,r}$ decrease strictly and
sum to zero. Hence $f_{a,b}$ decreases strictly to $f_{a,a}=0$.
In block $j$ put $a=q_j$ and truncate after degree $a$.
Give its monomials the orthogonal Hermitian norm
\[
 \|Z^\nu\|^2=\nu!\prod_{r=0}^{|\nu|-1}f_{a,r}.
\]
All factors are positive. On input of degree $b\ge1$ the adjoint
of multiplication $X_h$ by $Z_h$ is $f_{a,b-1}\partial_h$ by
the ratio of consecutive monomial norms, and it kills constants.
On degree $b$ the matrix of commutators is therefore
\[
 \big([X_h^*,X_\ell]\big)_{h\ell}
   = f_{a,b} I +(f_{a,b}-f_{a,b-1})(Z_\ell\partial_h)_{h\ell}
   \ \ge\ c_{a,b} I .
\]
At $b=a$ the first product vanishes, as recorded by $f_{a,a}=0$.
The inequality uses the bound $(Z_\ell\partial_h)_{h\ell}\le bI$
proved in Lemma~\ref{lem:polar-block}, unchanged for the Hermitian
norm since the factor multiplying $\nu!$ is constant on degree $b$.
The coefficient of this matrix is nonpositive, so the lower bound
is $(b+1)f_{a,b}-bf_{a,b-1}=c_{a,b}$.

Use the tensor product norm and take the linear forms with matrix
$G$. In exterior degree one and multidegree $(b_j)$, the second
term of the Koszul Laplacian is bounded below by
\[
 \sum_j c_{q_j,b_j}\sum_h
                  \left\|\sum_iG_{ji}v_{ih}\right\|^2 .
\]
Indeed the adjoint conjugates the first matrix coefficient, so the
quadratic form involves a squared complex norm.
For each $h$ expand the coefficients in an orthonormal basis and
normalize each nonzero column in the $i$ index to a unit vector $u$.
Its contribution divided by its squared norm is, by the definition
of $F_a$ and \eqref{eq:adaptive-test},
\[
 \sum_j c_{q_j,b_j}|(Gu)_j|^2
 \ge \sum_jw_jF_{q_j}(|(Gu)_j|^2)-\sum_jb_j
 >d_0-\sum_j b_j\ge0
\]
for $\sum_j b_j\le d_0$. The first term of the Laplacian is
positive semidefinite. Orthogonal projection off the boundaries,
as in Lemma~\ref{lem:polar-block}, proves exactness at exterior
degree one in coefficient degrees $0,\ldots,d_0-1$.

\emph{Step 3. Specialization and lifting.}
Regard the entries of the matrix as independent indeterminates.
In each tested degree take one minor of the attained rank in each
of the two consecutive differentials, using $1$ for rank zero.
Multiply these minors and a nonzero column-rank minor of size $m$.
The resulting integral polynomial is nonzero at $G$.
All differential entries are linear in the indeterminates.
In each degree the two ranks sum to the dimension of the middle
term by exactness. Summed over all tested degrees this is at most
$ms\prod_j(q_j+1)^s$, since every exponent in block $j$ is at most
$q_j$. Hence the polynomial has total degree at most $D_{\rm grid}$.

A nonzero polynomial of total degree at most $D_{\rm grid}$ cannot
vanish on the whole grid $\{0,\ldots,D_{\rm grid}\}^{nm}$.
Regarding it as a univariate polynomial in the last variable would
force every coefficient to vanish on the smaller grid, and induction
would force the zero polynomial. Choose a nonvanishing integral
point $A$. Avoid the prime divisors of the resulting nonzero integer
and take $p>Q$. Both ranks in each tested degree are at least their
selected values and their sum cannot exceed the dimension of the
middle term, since the consecutive maps compose to zero. Thus the
complex remains exact in the stated range and $A$ retains full
column rank.

Since $M_a\le a$, we have $d_0<Q$.
The monomial lifting and minimal-relation argument of
Lemma~\ref{lem:polar-block} now supplies the free basis through
degree $d_0$. In the proof of Theorem~\ref{thm:joint-polar} replace
the exponent $q+1$ of the $j$th block ideal by $q_j+1$.
Remainder division is unchanged, the linear coordinates extend by
full column rank and $d\le d_0\Pi<p^s$. The auxiliary grading and
the transposed jet identity are unchanged. The largest surviving
weight in channel $j$ is at most
$q_j\Pi+\sum_{h=0}^{s-1}(p^{s-1-h}-1)p^h<(q_j+s)\Pi$.

Finally $\sum_j q_j\ge Q/2\ge10^{18}$, so
\[
 d_0>0.185996\sum_jq_j-1\ge0.18599\sum_jq_j.
\]
For all $q_j=q\ge10^6$ the other estimate of
Lemma~\ref{lem:optimal-test} gives
\[
 d_0>n\big(0.249998(q+1)-1/2\big)-1\ge0.24999nq.
\]
\end{proof}

\begin{remark}\label{rem:scalar-optimum}
The scalar optimum has $M_a/a\to1/4$ by the Riemann sums of the
continuous function $h$ in Lemma~\ref{lem:optimal-test}. Its
optimality concerns the scalar test alone and gives no upper bound
on polarization by other methods.
\end{remark}

\section{A periodic normal form for the packet}\label{sec:periodic-packet}

The three-colour transport in \cite[Theorem~55.2]{PM} uses periodic
integer masks. We impose period two on both the masks and the
variables of the normal form of \cite[Sections~6--7]{OA}.
Section~\ref{sec:two-group} specifies a congruence condition on the
integer masks that permits this change. This changes the
dimension entering the price estimate. In particular, this step
requires constructing the coefficient matrices again after identifying
variables. Taking a submatrix of the old section would require a
separate argument about its inverse.

\subsection{The low coordinates}
Use indices $0,\ldots,s$ for upper unitriangular matrices. For a
commutative ring $R$, let $P_s(R)$ consist of the matrices of this
type such that
\[
 G_{r,r+d}=G_{r',r'+d}\quad
 (1\le d\le s,\quad 0\le r,r'\le s-d,\quad r\equiv r'\pmod2).
\]
At distance $d$, write $I_d$ for the residues represented in
$[0,s-d]\cap\mathbb Z$. The product is periodic since
\[
 (GH)_{r,r+d}=\sum_{e=0}^{d}G_{r,r+e}H_{r+e,r+d}
\]
is unchanged under every allowed shift of $r$ by a multiple of two.
The inverse is periodic by the finite geometric series in $1-G$.
Thus $P_s(R)$ is a subgroup. Every central translation
$c(y)=1+y e_{0s}$ belongs to it, where $e_{ij}$ denotes a matrix unit.

Fix a prime $p$. Write $W_s(R)$ for the ring of length $s$,
$p$-typical Witt vectors of an $\mathbb F_p$-algebra $R$.
A matrix over $W_s(R)$ is called low if every entry at distance
$d>0$ has slots $\nu\ge d$ equal to zero. It is called high if
the slots $\nu<d$ vanish there. The high matrices form a subgroup.
Indeed the ideal of vectors starting in slot $d$ times the ideal
of vectors starting in slot $e$ is contained in the ideal of
vectors starting in slot $d+e$, interpreted as zero at $d+e\ge s$.
To check this on arbitrary algebras, first work with independent
slots over a polynomial ring and pass to its perfect closure. The
ideals there are $(p^d)$ and $(p^e)$ since multiplication by $p$
shifts slots and raises coordinates to the $p$-th power. The
injection on coordinates and specialization give the asserted
containment. The product and inverse formulas now prove the claim.

\begin{lemma}[Periodic factorization]\label{lem:periodic-factor}
Every $G\in P_s(W_s(R))$ factors uniquely as $G=N(G)H$ with
$N(G)$ low and $H$ high. Both factors are periodic. For periodic
matrices $G_1,G_2$ and periodic high $H'$ one has
\[
 N(G_1H')=N(G_1),\qquad N(G_1N(G_2))=N(G_1G_2).
\]
All the maps commute with substitution of the coefficient variables.
\end{lemma}
\begin{proof}
Compute the factors $L,H$ in increasing order of distance. At
distance $d$, subtract from $G_{r,r+d}$ the known sum
$\sum_{e=1}^{d-1} L_{r,r+e}H_{r+e,r+d}$. Split the resulting Witt
vector into slots below $d$ and slots at least $d$, padding each
part by zeros. Their Witt sum is the vector itself. Indeed the
sets of slots are disjoint, so the ghost polynomials of the two
parts add to those of their union over a torsion-free polynomial
ring, where the ghost map is injective. Specialize this identity
to $R$. These parts are forced, since equality of the sum determines
all the slots of the union. Each operation is polynomial and the
known sum is periodic by induction. This proves uniqueness,
periodicity and compatibility with substitution. The two identities
follow by absorbing a high right factor into $H$.
\end{proof}

Take independent variables $X_{i,d,\nu}$ with $i\in I_d$ and
$0\le\nu<d$. Let $\mathcal D(\mathbf X)$ be low with these slots
in class $i$ at distance $d$. We impose no determinant relation
on these variables. Their number is
\[
 m=\sum_{d=1}^s d\min(2,s+1-d)
   =s(s+1)-s=s^2.
\]
The small and Carnot weights of $X_{i,d,\nu}$ are respectively
$p^\nu$ and $dp^\nu$, extended additively to monomials. For
$g\in P_s(\mathbb Z)$, viewed over the Witt ring by the integer
map, define $o_g$ by
\[
 \mathcal D(o_g(\mathbf X))=N(g\mathcal D(\mathbf X)).
\]
Lemma~\ref{lem:periodic-factor} gives $o_u\circ o_g=o_{ug}$.
Write $X_{\rm cen}$ for the vector at distance $s$ and
$\vartheta_u=(o_{u^{-1}})_{\rm cen}$. Since there is only one
entry at distance $s$ and all its slots are low, we get
\begin{equation}\label{eq:periodic-center}
 \vartheta_u(o_{u c(y)}(\mathbf X))=y+X_{\rm cen}.
\end{equation}
Here and below the right side is a Witt sum.

\begin{lemma}[Two weight estimates]\label{lem:periodic-weights}
In the slot $(i,d,\nu)$ of $o_g$ the only term of Carnot weight
$dp^\nu$ is $X_{i,d,\nu}$ with coefficient one. All others have
strictly smaller weight. Suppose the entries at every positive
distance of a matrix have in slot $\nu$ only monomials of small
weight at least $p^\nu$. This second property is preserved by
products of such matrices, by $N$ and by conjugation by any
periodic matrix with polynomial entries of nonnegative weight.
\end{lemma}
\begin{proof}
A slot $\nu$ in Witt addition or subtraction is homogeneous of
weight $p^\nu$ in the two inputs together. For Witt multiplication
it is homogeneous of this weight in each input separately. These
identities follow by induction on the ghost equations over the
universal integer polynomial ring. In each equation the terms
from earlier slots have the asserted degrees by induction, and
division by the integer $p^\nu$ leaves the degrees unchanged.

Give entries of $g$ independent variables in each periodic class
for the moment, of Carnot weight $dp^\nu$. Matrix multiplication
preserves the upper bounds because along a split $d=e+(d-e)$ a
slot product has degree at most $ep^\nu+(d-e)p^\nu$. The recursion
of Lemma~\ref{lem:periodic-factor} uses only these products, sums,
differences and deletion of slots. Therefore normalization has the
same upper bounds. Setting the off-diagonal variables of $g$ to
zero gives $\mathcal D(\mathbf X)$. Every other surviving term
uses at least one variable of $g$ of strictly positive degree, so
specializing $g$ to constants proves the first assertion.

The same homogeneity proves the lower bound under sums, differences
and slot deletion, and under a product of Witt entries whenever
one factor has the lower bound and the other has nonnegative
weights. This proves the claims for matrix products and the
normalization recursion. For conjugation use
$hGh^{-1}=1+h(G-1)h^{-1}$. Each summand at positive distance uses
a positive-distance entry of $G$, proving the last assertion.
\end{proof}

\subsection{Frames and growth}
Fix $s\ge10^5$, an integer $q\ge s^3$, $a=s^{-4}$ and
$\Pi=p^{s-1}$. Let $\mathcal V$ be the set of monomials of
Carnot weight at most $4s^2q\Pi$, identified with their exponent
vectors. Write $\mathcal B_\sigma$ for those of small weight at
most $(a+\sigma)q\Pi$ and $\mathcal B=\mathcal B_0$. For
$0\le\sigma\le a/(2s^3)$ we have
$\mathcal B_\sigma\subseteq\mathcal V$ by the bound $s$ on
the ratio of weights. Put $v_0=|\mathcal V|$, $b_0=|\mathcal B|$.
The maps $\pi$ and $E$ denote restriction to $\mathcal B$ and
extension by zero from $\mathcal B$, respectively. Order monomials
by increasing Carnot weight, breaking ties in a fixed order.
For periodic $g$ define
\[
 M_g(v,\eta)=[\mathbf X^\eta]o_g(\mathbf X)^v
       \quad(v,\eta\in\mathcal V),\qquad
 F(g)=M_g E(\pi M_g E)^{-1}.
\]
Lemma~\ref{lem:periodic-weights} makes $M_g$ lower unitriangular,
with the identity on every weight block. Its indicated principal
submatrix is invertible, and $\pi F(g)=I_{b_0}$. Moreover
$M_g^{-1}F(g)$ is supported in the rows of $\mathcal B$.
These statements are proved in the new polynomial ring.

\begin{theorem}[Periodic packet]\label{thm:periodic-packet}
The sections $F(g)$ have
\[
 \log(v_0/b_0)\le 6.2s^2\log s,\qquad
 v_0\le p^{sm}\quad(p\ge4s^2q+1).
\]
For $0<\sigma\le a/(2s^3)$ and $\sigma q\ge s^3$ there is
a subspace $U_g$ containing their columns at $g$, with
\[
 \dim U_g\le(1+4s^3\sigma/a)b_0 .
\]
For $i\in\mathbb Z/2\mathbb Z$ put
$V_i(z)=1+z\sum_{0\le r<s,\ r\equiv i\, (2)}e_{r,r+1}$.
Each column of $F(g)$ is the value at zero of a vector polynomial
of degree at most $4s^2q$ whose Taylor coefficients at each
integer $x$, in orders $h$ with $h+1\le\sigma q$, belong to
$U_{gV_i(x)}$. The polynomial may depend on $i$.
\end{theorem}
\begin{proof}
For the simplex of small weights in $m$ variables let $V(u)$ be
its volume at cutoff $u$. The number $C(u)$ of lattice points
satisfies
\[
 V(u)\le C(u)\le V(u+m\Pi),\qquad V(u)=V(1)u^m.
\]
Indeed unit cubes at the lattice points cover the simplex by
rounding down each coordinate and are contained in the indicated
enlargement because each weight is at most $\Pi$. Their interiors
are disjoint. Carnot weight dominates small weight, so
\[
 \frac{v_0}{b_0}\le\left(\frac{4s^2+m/q}{a}\right)^m
 \le(8s^6)^m .
\]
Since $m=s^2$ and $\log 8<0.2\log s$ for $s\ge10^5$,
taking logs proves the ratio bound. Each exponent has at most
$4s^2q\Pi+1\le p^s$ choices for the stated primes. Similarly
$m/q\le\sigma$ gives
\[
 \frac{|\mathcal B_\sigma|}{b_0}
   \le (1+2\sigma/a)^m\le e^{2m\sigma/a}
   \le 1+4s^3\sigma/a.
\]
Here $2m\sigma/a\le1$ and $e^z\le1+2z$ on $[0,1]$ by
convexity. Take $U_g$ to be the span of the columns of $M_g$
indexed by $\mathcal B_\sigma$.

We now prove the line assertion, adapting the Cartier extraction
in \cite[Sections~6--7]{OA} and the simultaneous directions
in \cite[Theorem~55.2]{PM}. Abbreviate $V_i$ to $V$. Its
off-diagonal matrix units have zero pairwise products, so $V$
is additive over every coefficient ring. Use the Teichm\"uller
lift $[U]=(U,0,\ldots,0)$ and let $P(U,\mathbf X)$ be the
low coordinates of $N(gV([U])\mathcal D(\mathbf X))$. Assign
$U$ weight one. The upper bound argument in
Lemma~\ref{lem:periodic-weights} applies because the only new
entries are at distance one in slot zero. Thus for
$\eta\in\mathcal B$ the polynomial vector with entries
\[
 f_v(U)=[\mathbf X^\eta]P(U,\mathbf X)^v,\qquad v\in\mathcal V,
\]
has degree at most $4s^2q\Pi$ and value $M_g(\cdot,\eta)$ at zero.

At $U=x+W$ put
\[
 h_0=V([x+W]-x-[W]),\qquad
 D'=V([W])h_0\mathcal D(\mathbf X)h_0^{-1}.
\]
The scalar in $h_0$ has zero base coordinate, hence $h_0$ is high.
Additivity gives
$gV([x+W])\mathcal D(\mathbf X)=gV(x)D'h_0$.
If $\mathbf Y$ are the slots of $N(D')$, the factorization
identities show $P(x+W,\mathbf X)=o_{gV(x)}(\mathbf Y)$.
Giving $W$ small weight one, Lemma~\ref{lem:periodic-weights}
bounds each monomial in slot $\nu$ of $\mathbf Y$ below by
$p^\nu$. Consequently
\[
 [W^D]f_v(x+W)=\sum_{\mu\in\mathcal V}M_{gV(x)}(v,\mu)
             [\mathbf X^\eta W^D]\mathbf Y^\mu
\]
is a combination of columns indexed by $\mu$ of small weight
at most $aq\Pi+D$. Only $\mathcal V$ occurs because the
substitution $o_{gV(x)}$ preserves the Carnot cutoff.

For each component let
$\widehat f(U)=\sum_{j\ge0}([U^{j\Pi}]f)U^j$.
This retains the value at zero and divides the degree bound
by $\Pi$. In the decomposition
$U^{\Pi-1}f(U)=\sum_{r=0}^{\Pi-1}U^r f_r(U^\Pi)$, the component
$f_{\Pi-1}$ equals $\widehat f$. At $U=x+W$ use
$(x+W)^\Pi=x+W^\Pi$ in $\mathbb F_p[W]$. Only $r=\Pi-1$
and the top power of $(x+W)^r$ contribute to exponents
congruent to $-1$ modulo $\Pi$. Hence
\[
 [W^h]\widehat f(x+W)=
 [W^{(h+1)\Pi-1}](x+W)^{\Pi-1} f(x+W).
\]
All coefficients on the right use $D<(h+1)\Pi\le\sigma q\Pi$
for the required orders. They therefore belong to $U_{gV(x)}$
as vectors. Combining the reduced polynomial vectors with the
columns of $(\pi M_g E)^{-1}$ proves the assertion for $F(g)$.
\end{proof}

\subsection{Compatibility with decoding and transport}
For clarity we record how the restricted group enters the two
arguments. Suppose there are $n$ channels and the polarized
residual in the proof of \cite[Lemma~50.2]{PM} has weight at
most $d_{\rm ch}\Pi$ in each channel. If
\begin{equation}\label{eq:periodic-budget}
 s(d_{\rm ch}+aq)\le4s^2q,\qquad
 r_{\rm jet}\ge n(aq+\beta d_{\rm ch})\Pi ,
\end{equation}
then the same decoder identities hold at inclusive jet radius
$r_{\rm jet}$ for periodic masks and at most $\beta n$
arbitrary input matrices, where $0\le\beta\le1$.
Indeed the decoding row is the coefficient row of the
polarized polynomial after substituting $\vartheta_{u_j}$ and
multiplying by a test monomial in $\mathcal B$ in every channel.
The first inequality places each product in $\mathcal V$ by
Lemma~\ref{lem:periodic-weights}. Factor each input $P_j$ as
$M_{u_jc(y_j)}Q_j$, with central shift $y_j$. Outside the
exceptional set the rows of $Q_j$ vanish off $\mathcal B$.
After these substitutions \eqref{eq:periodic-center} turns the
residual into its expansion at the shifted centre. Every nonzero
monomial in it has total small weight greater than $r_{\rm jet}$.
On the other hand, a monomial contributing to a surviving coefficient
of the product divides a monomial with small weight at most
$aq\Pi$ in each good channel. On the others the residual itself
costs at most $d_{\rm ch}\Pi$ per channel since translation by a
constant preserves this upper bound. The second inequality gives
a contradiction. The constant matrix in a recovery identity
multiplies only the test monomial and hence selects the rows of
$\bigotimes_j\pi P_j$, exactly as required.

The Hermite interpolation in Section~\ref{sec:int-interp}
uses the line estimate at every projected starting mask and
left translate. The projection of the two-colour group in
Section~\ref{sec:two-group} takes all its values in $P_s(\mathbb Z)$.
Thus Theorem~\ref{thm:periodic-packet} applies, including to the
central translations. The full labels are retained for counting and
matching, even when distinct labels have the same projection.

\section{Multiplicative correction on primitive labels}\label{sec:bezout}
An additive displacement in a power test of exponent $h$ can cost
$(h+s-1)w$ in the base order for an increment of weight $w$,
as in \cite[Lemma~36.2]{PM}. The replacement argument of
\cite[Lemma~37.2]{PM} uses a B\'ezout identity modulo a prime power
to correct three integers. We use an exact identity on every label
and apply the correction to the polynomials entering the certificate.
The resulting Taylor expansion is in multiplicative factors.
Divisibility by the original powers then holds before truncation.

\subsection{Digits and the extra identity}
Let $a_0\le a_1$ be coprime positive integers, $a_2=a_0+a_1$,
$u_i=\log a_i$, $H=u_2$, $W=\log\operatorname{rad}(a_0a_1a_2)$.
For integers $s\ge10^5$, $k\ge s^{300}$ and $k^2\le T\le H^5$,
assume $H\ge k^3$ and set $w=H/k$, $B_{\rm dig}=\lceil e^w\rceil$.
For each prime with exponent $e$ in $a_i$, partition $e$ into
parts of size $s^2$ and a final smaller part if the remainder is
positive. Let $g_{i,h}$ be the product of primes assigned a part
of size $h$, with repetitions. All products over $h$ below use
$1\le h\le s^2$, including empty factors of value one. Then
\begin{equation}\label{eq:bez-group}
 a_i=\prod_h g_{i,h}^h,\qquad
 W_*:=\sum_{i,h}\log g_{i,h}\le W+3H/s^2 .
\end{equation}
Indeed a prime of exponent $e$ occurs $\lceil e/s^2\rceil\le1+e/s^2$
times and $\sum_i u_i\le3H$.

Use a common digit base variable $Z_*$ and independent digit
variables as in \cite[Section~37]{PM}. Put
\[
 \begin{aligned}
 d_{i,h}&=1+\lfloor\log(g_{i,h})/w\rfloor,&
 G_{i,h}&=\sum_{j=0}^{d_{i,h}-1}Z_{i,h,j}Z_*^j,\\
 A_i&=\prod_hG_{i,h}^{h},&
 K_i&=\sum_h h d_{i,h},\qquad K=\max_i K_i.
 \end{aligned}
\]
Choose integers $v_0,v_1$ with $a_0v_0+a_1v_1=1$ and
$|v_i|\le a_2$. One can take $0\le v_0<a_1$ representing an
inverse of $a_0$ modulo $a_1$ and $v_1=(1-a_0v_0)/a_1$,
using $v_0=0$ for $a_1=1$. Introduce
\[
 V_i=\sum_{j=0}^{k}Z'_{i,j}Z_*^j\quad(i=0,1),\qquad V_2=0 .
\]
At the distinguished point $z$ set $Z_*=B_{\rm dig}$ and take the ordinary
base-$B_{\rm dig}$ digits for $g_{i,h}$ and signed digits for $v_i$, using
the sign of the integer on all its digits. These lengths suffice
since $g_{i,h}<e^{d_{i,h}w}$ and $|v_i|\le e^{kw}<B_{\rm dig}^{k+1}$.
The total number $m_{\rm var}$ of variables and the degrees satisfy
\begin{equation}\label{eq:bez-digits}
 \begin{gathered}
 m_{\rm var}\le 1+(3s^2+2)(k+1)\le k^2,\qquad
 \|z\|_\infty\le e^w+1\le e^{2w},\\
 K_i w\le u_i+s^4w,\qquad K\le k+s^4 .
 \end{gathered}
\end{equation}
These follow from $d_{i,h}\le k+1$, $d_{i,h}w\le\log g_{i,h}+w$
and $\sum_{h=1}^{s^2}h\le s^4$.

Put $U=A_0V_0+A_1V_1$ and $\mathfrak e=A_0+A_1-A_2$.
A label is an integer point $y$ at which all $A_i(y)$ are
nonzero, $U(y)=1$ and $\mathfrak e(y)=0$. In particular $z$
is a label. The two identities will be needed at the replacement
labels as well.

\begin{lemma}[Primitive replacements]\label{lem:bez-replace}
Suppose $X=H^{1/1000}\ge k^{10000}$. For each prime
$H^{50}\le\ell\le H^{100}$ there is a label $y$ with
\[
 y\equiv z\pmod{\ell^s},\qquad \|y\|_\infty\le\exp(X^5).
\]
\end{lemma}
\begin{proof}
Set $M=\ell^s$. For a positive integer $b$ denote its factor
coprime to $\ell$ by $b^{(\ell)}=b/\ell^{v_\ell(b)}$.
First lift every coordinate of $z$ modulo $M$ to $[1,M]$.
Keep the base fixed at this lift. Adding a multiple of $M$
to the zeroth digit of any $G_{i,h}$ or $V_i$ changes that
polynomial by exactly the same multiple, leaving all the other
digit polynomials unchanged.

\emph{The factors of higher exponent.}
For $i=0,1,2$ in this order, write $C_i=\prod_{h\ge2}G_{i,h}^h$
for the integer value to be constructed. In block $i$ take
$P_i=(\prod_{j<i}C_j)^{(\ell)}$. For each $h\ge2$ add $Mt$
to the zeroth digit with $0\le t<P_i$ chosen so that
$G_{i,h}\equiv1\pmod{P_i}$. This is possible since $(M,P_i)=1$.
All $C_i$ are positive and pairwise coprime away from $\ell$.
At $\ell$ at most one of them can vanish modulo $\ell$,
since $C_iG_{i,1}\equiv a_i\pmod{M}$ and the $a_i$ are
pairwise coprime. Thus the $C_i$ are pairwise coprime.

Let $R_i=1+\log M+\sum_{j<i}\log C_j$ for $0\le i\le3$.
The adjusted digits in block $i$ are at most $MP_i$. Hence
$G_{i,h}\le d_{i,h}(MP_i)^{d_{i,h}}$ and
$\log C_i\le K_i R_i\le2kR_i$. In particular
\[
 R:=R_3\le(1+2k)^3(1+\log M)\le X^4 .
\]
Indeed $k^{10000}\le X$, $\log H=1000\log X\le X$ and
$\log M\le100s\log H\le100X^2$. These imply the last bound
since $27k^3(1+100X^2)\le X^4$.

\emph{The factors of exponent one.}
Let $u'_i$ be the initial lifted values of $G_{i,1}$. Since
$\log u'_i\le (k+1)R_0$, we use the common upper bound
\[
 R'= (1+2k)^3(1+\log M)\le X^4
\]
on $R$ and on $\log u'_i$, so $u'_i,C_i,M$ are at most $e^{R'}$.
Choose $U_2$ congruent to $u'_2$ modulo $M$ and to one modulo
$(C_0C_1)^{(\ell)}$ in the interval
$[1,M(C_0C_1)^{(\ell)}]$. Put $a'_2=C_2U_2$.
Then $a'_2\equiv a_2\pmod M$ and
$\gcd(a'_2,C_0C_1)=1$. At $\ell$ this again uses pairwise
coprimality of the original triple.

To correct the sum, put
\[
 D_0=\frac{a'_2-C_0u'_0-C_1u'_1}{M}\in\mathbb Z .
\]
Choose $0\le\alpha_0<C_1$ with
$C_0\alpha_0\equiv D_0\pmod{C_1}$ and set
$\alpha_1=(D_0-C_0\alpha_0)/C_1$. Then for every integer $t$,
\[
 U_0=u'_0+M(\alpha_0+C_1 t),\qquad
 U_1=u'_1+M(\alpha_1-C_0 t)
\]
satisfy $C_0U_0+C_1U_1=a'_2$. The coefficient of $t$ in
$C_0U_0$ is invertible modulo $P=(a'_2)^{(\ell)}$. Choose
$0\le t_0<P$ so that $C_0U_0\equiv1\pmod P$ there.
Of $t_0,t_0+P,t_0+2P$ at least one avoids both $U_0=0$ and
$U_1=0$, since both affine functions have nonzero slope.
Set $a'_i=C_iU_i$ for $i=0,1$ with this choice. Away from
$\ell$ we have $\gcd(a'_0,a'_2)=1$ by construction, and
at $\ell$ by the congruences. The sum identity gives
$\gcd(a'_0,a'_1)=1$. Set the values of $G_{i,1}$ to $U_i$
by adjusting their zeroth digits.

\emph{One free integer in the B\'ezout lift.}
Let $e_i$ be the initial values of $V_i$ at the lifted digits.
Choose any solution $c_0,c_1$ of $a'_0c_0+a'_1c_1=1$.
The compatible values are obtained by
\[
  V_0(y)=c_0+a'_1 t,\qquad V_1(y)=c_1-a'_0 t,
  \qquad t\equiv c_1e_0-c_0e_1\pmod M .
\]
Indeed $a'_0e_0+a'_1e_1\equiv1\pmod M$, so the first right
side is congruent to
$c_0(1-a'_1e_1)+a'_1c_1e_0\equiv e_0$ and the second to
$c_1(1-a'_0e_0)+a'_0c_0e_1\equiv e_1$. Conversely the
difference of any two solutions of the identity is an integral
multiple of $(a'_1,-a'_0)$ by coprimality, and the two
congruences determine that multiple modulo $M$. Thus a single
residue parameter suffices to choose the lift. We keep both
polynomial values as coordinates in the certificate.
Take $0\le t<M$ in this last display and modify the two zeroth
digits by the differences from $e_i$.

\emph{Sizes.}
Write $R'$ as above, so $R'\ge10$. The integer $U_2$ is
at most $e^{R'}$ because $M C_0 C_1\le e^R$.
Consequently
\[
 |a'_2|\le e^{2R'},\quad |D_0|\le 3e^{2R'},\quad
 |\alpha_1|\le4e^{2R'},\quad |t_0+2P|\le3e^{2R'} .
\]
These imply $|U_i|\le e^{6R'}$ and $|a'_i|\le e^{7R'}$.
Take $0\le c_0<|a'_1|$ representing an inverse of $a'_0$
modulo $|a'_1|$, using zero for modulus one. Then
$|c_1|\le 1+|a'_0|$ from the identity. The two final B\'ezout
values have absolute value at most $e^{9R'}$, and the original
$e_i$ have size at most $e^{(k+1)R_0}\le e^{R'}$.
Each adjusted zeroth digit therefore has absolute value at most
$e^{10R'}\le e^{X^5}$. All other coordinates satisfy the same
bound. This proves the lemma.
\end{proof}

\subsection{Saving and prescribed jets}
Assume $0<\delta<1$ and introduce real parameters
\[
 \begin{gathered}
 2.70\le\beta\le2.754,\quad 1.267824\le r\le1.26821,\quad
 L=\log s+\beta,\qquad d=\frac12-\frac{r}{2L},\\
 \rho=\frac{0.109}{L^2},\quad
 J_W=\lfloor\rho T\rfloor,\quad J_o=\lfloor T/k\rfloor,\quad
 C_*=\frac{1.02s}{L}+4.
 \end{gathered}
\]
Suppose
\begin{equation}\label{eq:bez-length}
 W\le(1-\delta)H,\qquad L\ge 2r/\delta+1.53.
\end{equation}
For a prime $p$ put $\Pi=p^{s-1}$, $D=T\Pi$ and $D_-=(T-2)\Pi$.
In expressions with a chart, $X$ denotes a vector variable, while
in numerical bounds it denotes the positive real scale $H^{1/1000}$.
The charts used below are
\[
 f_0(X,Y)=f(X,Y),\quad f_1(X,Y)=f(Y,X),\quad
 f_2(X,Y)=f(X-Y,Y)
\]
with Witt subtraction. Directional order means the least first-vector
weight and power order at $h$ means the least exponent of $G_0$
after replacing $X$ by $G^h$.

\begin{theorem}[Correction by multipliers]\label{thm:bezout}
Assume the above hypotheses and $X=H^{1/1000}\ge k^{10000}$
for the real height parameter $X$. Suppose that for every sufficiently
large prime there is a nonzero homogeneous form of weight $D_-$
and energy at most $1.019sD_-/L$ satisfying, in all three charts,
the directional and power bounds
\[
 \left(\frac12-\frac{1.074}{2L}\right)D_-,
 \qquad (h-1)dD_-\qquad(2\le h\le s^2),
\]
respectively. Then the probes constructed below have the dimensions,
entry bounds and saving described as follows. With $N_r$ rows and $N_c$ columns,
$\log(N_r/N_c)\le3m_{\rm var}\log k+\log3$ and
$\log N_r,\log N_c\le X^5$. At $z$ the log entry bound is $3TH$,
and the sum of the logarithms of three pairwise coprime divisors
of the respective probes exceeds the log maximum entry of the
first probe by $TH/s$. At each replacement the entry bound in
logs is $3TX^{995}$.

For every fixed finite family of labels, every prescribed target
$y_*$ in it and all sufficiently large $p$, there is an
$N_c$ by $N_r$ matrix $\mathcal C$ over the polynomial ring
in the $m_{\rm var}$ Witt vectors, of weight at most $C_*D$.
Denote the probes at $y$ by $S_i(y)$ and reduce modulo $p$ by a bar.
Through Witt increment weight $\rho D$ at the Witt image of $y$,
$\mathcal C\overline S_i(y)$ is independent of $i=0,1,2$.
At $y=y_*$ the common jet is that of the constant identity.
\end{theorem}
\begin{proof}
We have $L>14$, $s/L^2>440$ and $s/L>6000$: at $s=10^5$
we have $L<15$ and $s/L^j$ increases for $L>j$, $j=1,2$.
Thus $s^{-3}\le\rho<1/2$. We distinguish two cutoffs. $J_W$ bounds the number of base increments raised to $\Pi$
under the Witt cutoff. $J_o$ bounds total degree in independent
ordinary increments.

\emph{Ordinary degrees.}
Set $R_c=K+k+1\le2.01k$, $x_+=\max(x,0)$, and define
\[
 \begin{aligned}
 \beta_h&=\big((1-1/h)d-s^{-2}\big)_+,&
 q_h&=\lfloor hT\beta_h\rfloor,& q'_h&=(q_h-J_W-J_o)_+,\\
 \mu_0&=(1-d)K+dK_0,&\mu_1&=\mu_2=K,&
 \widetilde\mu_i&=\mu_i+R_c\rho,\\
 B_i&=\prod_h G_{i,h}^{q'_h},&
 b_i&=\sum_h q'_h d_{i,h},&
 L_i&=\lceil\widetilde\mu_iT-b_i\rceil+T .
 \end{aligned}
\]
Here the degree allowance $R_c\rho$ is paid once for the joint
Taylor expansion below. As $0\le q'_h\le hT$,
$b_i\le K_iT\le\mu_iT$, $L_i\ge T$ and
$b_i+L_i\le(\widetilde\mu_i+2)T$. We have
$\widetilde\mu_i+2\le k+s^4+2.01k\rho+2\le2k$.

\emph{Integral probes.}
For any label $y$ let $S_i(y)$ be an integer matrix with rows $(j,\alpha)$ with
$0\le j\le2$, $|\alpha|\le L_j$, and columns $\lambda$ with
$|\lambda|\le J_o$. These are ordinary multi-indices on the
$m_{\rm var}$ variables. With ordinary increments $W'$ put
\[
 S_i(y)_{(j,\alpha),\lambda}
   =\mathbf1_{j=i}[(W')^\lambda]B_i(y+W')(y+W')^\alpha .
\]
The row supports are disjoint. For $\|y\|_\infty\le e^v+1$, $v\ge0$,
the log of the maximum absolute entry is at most
\[
 b_i+(v+2)(b_i+L_i)\le(v+3)(\widetilde\mu_i+2)T .
\]
Indeed the coefficient $1$-norm of $G_{i,h}$ is $d_{i,h}\le e^{d_{i,h}}$,
and translating a single variable costs at most $e^v+2\le e^{v+2}$
in that norm. Taking $v=w$ at $z$ gives the bound $3TH$, since
$w\ge k^2\ge6$ and $kw=H$. At a replacement of
Lemma~\ref{lem:bez-replace}, take $v=X^5$ to obtain the bound
$3TX^{995}$ because $k\le X$. The congruences modulo $\ell^s$
hold entrywise by integrality.

Write $N_r,N_c$ for the row and column counts. As $J_o+1>T/k$
by the floor inequality, we have $T\le k(J_o+1)$ and
$L_i+1\le k^2 T$. For $j\ge1$ this gives
$L_i+j\le k^3(J_o+j)$. Thus
\[
 N_c=\binom{J_o+m_{\rm var}}{m_{\rm var}},\qquad
 N_r=\sum_i\binom{L_i+m_{\rm var}}{m_{\rm var}}
 \le 3k^{3m_{\rm var}}N_c.
\]
Using $N_c\le(J_o+1)^{m_{\rm var}}\le T^{2m_{\rm var}}$ and
$m_{\rm var}\le k^2$, we get
$\log N_r-\log N_c\le k^5$ and $N_r,N_c\le T^{k^5}$.
Their logarithms are at most $5k^5\log H\le X^5$.

\emph{The saving.}
The integer $D_i=\prod_h g_{i,h}^{(q_h-J_W-2J_o)_+}$ divides every
entry of $S_i(z)$ because at most $J_o$ factors can contribute a
positive ordinary increment degree. The $D_i$ are pairwise
coprime since $D_i\mid a_i^T$. The quota floor gives
\[
 \frac1T\sum_i\log D_i
 \ge d(u_0+u_1+H-W_*)-3H/s^2-(1/T+\rho+2/k)W_* .
\]
At the first probe, \eqref{eq:bez-digits} and the entry bound give
\[
 \frac1T\log\|S_0(z)\|_{\max}\le
 H-d(H-u_0)+(s^4+2)H/k+2.01\rho H+6k.
\]
By \eqref{eq:bez-length}, $\delta>2r/L>3/s^2$, hence
$W_*\le(1-\delta+3/s^2)H\le H$ by \eqref{eq:bez-group}.
Subtracting the two estimates and using $u_1\ge H-\log2$ yields
\[
 \begin{aligned}
 \frac{\sum_i\log D_i-\log\|S_0(z)\|_{\max}}{TH}
 &\ge d(2+\delta)-1-3.01\rho-\frac{4.5}{s^2}-\frac1{2H}\\
 &\hspace{8mm}{}-\frac1T-\frac{s^4+4}{k}-\frac{6k}{H}.
 \end{aligned}
\]
Here $3d/s^2+3/s^2\le4.5/s^2$. Also
\[
 d(2+\delta)-1=\frac{\delta(L-r)-2r}{2L}
 \ge \frac{\delta(1.53-r)}{2L}
 >\frac{(1.53-r)r}{L^2}>\frac{0.3319}{L^2},
\]
where $(1.53-1.26821)1.267824=0.33190364496$.
The last four error terms beginning with $1/(2H)$ have sum at
most $1/(2k^3)+7/k^2+(s^4+4)/k<1/s^2$, since $k\ge s^{300}$,
$T\ge k^2$ and $H\ge k^3$.
The lower bound is therefore greater than
$0.00381/L^2-5.5/s^2>1/s$ by $s/L^2>440$, proving the saving.

\emph{Specialization.}
Fix the finite label family. Take $p>s^2$ sufficiently large,
larger than the size of the family and avoiding the prime divisors
of all $A_i(y)$. At every label the two Witt images of $A_0(y)$
and $A_1(y)$ give an admissible pair in the sense of
Section~\ref{sec:span}. Indeed their base ratio is neither zero
nor $-1$, and the second base is nonzero. In the three charts
the complementary coefficients of the vanishing linear form
at a ratio $a$ are $-a,1,-1-a$ respectively.

Apply Corollary~\ref{cor:span-transport} with fractions
$\alpha=1/2-1.074/(2L)$ and $\gamma_h=(h-1)d$ for
$1\le h\le s^2$. These satisfy $\alpha\le1/2$,
$\gamma_h\le h/2$, and the zero quota at $h=1$ is automatic.
The output has weight at most $D$ and energy at most
\[
 1.019sD_-/L+\Pi/2\le 1.019sD/L\le1.02sD/L
\]
by $s/L>6000$. Its directional fraction is at least
$1/2-1.074/(2L)-5/(2T)\ge d$ by $(r-1.074)/2>0.096$
and $5L/(2T)<0.001$. Its power orders with independent
multipliers at $h\ge2$, divided by $hD$, are at least
$(1-1/h)d-5/(2T)\ge(1-1/h)d-s^{-2}$ since $T\ge k^2$.
Nonnegativity gives the positive part.

The coefficient conditions on the output, including divisibility
with free multipliers, form a finite homogeneous linear system
over $\mathbb F_p$. Row reduction commutes with field extension,
so each of the evaluations, nonzero on the solution space over
the algebraic closure, is nonzero on its prime-field form. As in
Step~6 of Theorem~\ref{thm:span-affine}, the union of their
kernels is proper. Choose $f$ over $\mathbb F_p$ nonzero at all
the indicated pairs. The final inversion will still be made at
the prescribed target $y_*$.

\emph{A polynomial identity.}
Use the polynomials
\[
 t_i=U-V_i\mathfrak e,\qquad E_i=t_i-1\qquad (0\le i\le2).
\]
They satisfy
\begin{equation}\label{eq:bez-mult}
 t_0A_0+t_1A_1-t_2A_2=U\mathfrak e-\mathfrak e U=0,
 \qquad E_i(y)=0,\qquad \deg E_i\le R_c.
\end{equation}
For an integer polynomial $P$, let $P^W$ be its evaluation
by Witt operations on the independent Witt vectors $\mathcal Z$
indexed by the digits, including the common base. Write $\widehat y$
for the corresponding tuple of Witt images of integers. Consider
\[
 \Phi=f\big(t_0^W A_0^W,t_1^W A_1^W\big).
\]
It is nonzero at $\widehat y_*$ since the two multipliers there
are one. For $j(0)=1$, $j(1)=0$, $j(2)=1$, the identity
\eqref{eq:bez-mult} gives, as polynomials,
\[
 \Phi=f_i\big((1+E_i^W)A_i^W,(1+E_{j(i)}^W)A_{j(i)}^W\big).
\]

\emph{Division before truncation.}
In chart $i$ introduce independent Witt vectors $U_h,Y,E,F$
and expand
\[
 f_i\left((1+E)\prod_h U_h^h,(1+F)Y\right).
\]
For each $h$ the free-multiplier bound just proved gives
divisibility of $f_i(U_h^h V,Y')$ by $U_{h,0}^{\Pi q_h}$,
since $q_h$ rounds the quota down. Substitute
$V=(1+E)\prod_{\ell\ne h}U_\ell^\ell$ and $Y'=(1+F)Y$.
The distinct base variables are pairwise coprime, so the product
of their required powers divides the expansion. As this divisor
does not involve $E,F$, it divides every coefficient in their slots.

Keep the terms of combined $E,F$ weight at most $\rho D$,
divide by $\prod_hU_{h,0}^{\Pi q_h}$, and substitute
\[
 U_h=G_{i,h}^W,\quad Y=A_{j(i)}^W,\quad E=E_i^W,
 \quad F=E_{j(i)}^W .
\]
Call the result $R_i$. At every label, the slot of index $l$ in
$E_i^W(\widehat y+\mathcal U)$ has increment weight at least $p^l$
in the Witt increments $\mathcal U$. Indeed the expansion of the
ordinary polynomial about $y$ has zero constant term, so each
positive term contains an increment factor. Separate homogeneity
of Witt multiplication and joint homogeneity of Witt addition give
the stated lower bound. The discarded terms therefore vanish on
all jets through $\rho D$. With reduction modulo $p$ denoted by
a bar and $P_i=\prod_h G_{i,h}^{q_h}$, this proves
\begin{equation}\label{eq:bez-res}
 \Phi\equiv_y \overline P_i((\mathcal Z_{j,0}^{\Pi})_j) R_i ,
\end{equation}
where $\equiv_y$ denotes agreement on these jets. Here we used
Frobenius over the prime field to express the extracted product.

\emph{Degree and energy.}
Give the slots of $U_h,Y$ the usual weights multiplied respectively
by $d_{i,h},K$, and those of $E,F$ the weights multiplied by $R_c$.
These dominate the weights after substitution by the ordinary degree
bounds and homogeneity of Witt operations. A monomial of $f_i$ with
first weight $u$ and remaining weight at most $D-u$ contributes
before division and after truncation at most
\[
 K_i u+K(D-u)+R_c\rho D\le\widetilde\mu_i D.
\]
Indeed the multipliers $1+E,1+F$ leave the upper bounds on the
weights in the other factors unchanged by separate homogeneity,
and their combined retained weight is at most $\rho D$. For
$i=0$ use $u\ge dD$ and $K_0\le K$. For $i=1,2$ use
$K_i\le K$. Hence, with $c_i=\sum_h q_h d_{i,h}$,
\[
 \deg_{\rm wt}R_i\le(\widetilde\mu_i T-c_i)\Pi,
 \qquad \deg_{\rm en}R_i\le 1.02sD/L.
\]
The energy estimate uses slot weights $lp^l$ in slot $l$.
Witt polynomial evaluation and the charts preserve this upper
bound by \cite[Lemma~2.2]{OA}, as expanded in
\cite[Proposition~38.2, Step~3]{PM}. Truncation only deletes
monomials and the divided factor has energy zero.

\emph{Reassembly of the certificate.}
We include the details matching the modified residual with
\cite[Proposition~38.2, Steps~4--5]{PM}. Split each monomial of
$R_i$ as $r_0(\mathcal Z) (\mathcal Z_0^\Pi)^\alpha$ by division of
the base exponents by $\Pi$ with remainder. Its quotient degree
is $|\alpha|\le\widetilde\mu_iT-c_i$. Every positive-slot weight
is at most its energy, so
$\deg_{\rm wt}r_0\le1.02sD/L+m_{\rm var}\Pi$.
For ordinary variables $V$ and $Q(V)=\overline P_i(V)V^\alpha$
expand with a separate tuple of dummy variables $U'$ as
\[
 Q(\mathcal Z_0^\Pi)=
 \sum_\nu [(U')^\nu]Q(V+U')\,(\mathcal Z_0^\Pi-V)^\nu .
\]
At $\mathcal Z=\widehat y+\mathcal U$ and $V=\bar y+W'$,
each displacement is a base increment to power $\Pi$ minus
an ordinary increment. On the product of Witt jets through
$\rho D$ and ordinary jets through $J_o$, a term selecting $a$
Witt displacements and $b$ ordinary ones can survive only if
$a\Pi\le\rho D$ and $b\le J_o$. Hence $a\le J_W$ and
$|\nu|=a+b\le J_W+J_o$. Discard terms above this joint limit.
For retained terms at most $J_W+J_o$ copies of any $\overline G_{i,h}$ can contribute positive
increment degree. Thus every coefficient is divisible by
$\overline B_i(V)$, a nonzero polynomial by its digit construction.
After division, its ordinary degree is at most
$c_i-b_i+|\alpha|-|\nu|$, since extracting degree $|\nu|$
lowers that degree budget by $|\nu|$. The displacement restores
at most $|\nu|$ ordinary degrees.

Multiplying these truncated quotients by $r_0$ and summing
over monomials gives a polynomial $M_i(\mathcal Z,V)$ with
$\overline B_i(V)M_i$ equal to $\Phi$ on all product jets by
\eqref{eq:bez-res}. Its ordinary degree is at most
$\widetilde\mu_iT-b_i$, and its Witt weight is at most
$1.02sD/L+(m_{\rm var}+J_W+J_o)\Pi$. Expand the inverse of $\Phi$
at $\widehat y_*$ by a geometric series in the positive-weight
part divided by its nonzero constant. This series terminates in
the jet quotient, since any product of more than $\rho D$
positive-weight terms vanishes. Truncate at weight $\rho D$
and translate back by the constant $-\widehat y_*$, which
cannot raise weight. The resulting $A$ has weight at most
$\rho D$ and $A\Phi\equiv_{y_*}1$.

For $|\lambda|\le J_o$ define the matrix $\mathcal C$ by
\[
 \mathcal C_{\lambda,(i,\alpha)}
   =[V^\alpha]M_i(\mathcal Z,V)A(\mathcal Z)
                          (V-\bar y_*)^\lambda .
\]
The ordinary degree is at most $\widetilde\mu_iT-b_i+J_o\le L_i$,
so these rows retain every coefficient. Its Witt weight is at most
$1.02sD/L+(m_{\rm var}+J_W+J_o)\Pi+\rho D\le C_*D$ since
$m_{\rm var}\le T$, $J_W,J_o\le T$ and $\rho<1/2$. Multiplication by the column
$\lambda'$ of $\overline S_i(y)$ reassembles precisely
\[
 [(W')^{\lambda'}]\,
 \overline B_i(\bar y+W')M_i(\mathcal Z,\bar y+W')A(\mathcal Z)
                       (\bar y+W'-\bar y_*)^\lambda .
\]
On Witt jets this equals the same coefficient with
$\overline B_i M_i$ replaced by $\Phi$. Hence it is independent
of $i$ at every label and equals $\mathbf1_{\lambda=\lambda'}$
at $y_*$. This gives the required certificate.
\end{proof}

\begin{remark}[One matrix at all the labels]\label{rem:common-units}
The simultaneous evaluation also gives a single unnormalized
matrix that is invertible after testing at every label. More
precisely, omit the factor $A(\mathcal Z)$ from the formula for
$\mathcal C$ and replace $(V-\bar y_*)^\lambda$ by $V^\lambda$.
Call the result $\mathcal C^0$. For each label $y$, modulo the
same jet ideal,
\[
 \mathcal C^0\overline S_i(y)=\Phi L(y),\qquad
 L(y)_{\lambda,\lambda'}=[(W')^{\lambda'}](\bar y+W')^\lambda .
\]
Indeed the same coefficient reassembly now retains the monomial
$V^\lambda$. The matrix $L(y)$ is triangular in total degree with
identity diagonal blocks, since the only term of degree $|\lambda|$
is $(W')^\lambda$. The scalar $\Phi$ is a unit in every one of
these jet rings by the simultaneous nonvanishing of $f$.
Consequently the displayed product is invertible for all $i,y$.
This does not assert simultaneous normalization to the identity.
That normalization uses the target in the preceding construction.
\end{remark}

\section{Assembly at the chosen scale}\label{sec:design}
We now prove Theorem~\ref{thm:rev-trans}. Local variables used in
other constructions are reset here. $A$ without a subscript will
denote a polarization matrix until the four sites are introduced.
The scalar $B$ is the transport budget. $K(s)$ is the numerical
prefactor, independent of the digit degree $K$. The letter $i$ for a
row of Theorem~\ref{thm:rev-trans} will be suppressed. Subscripts
on $a_i$ index summands. A position index will be used only after
the probes and masks have been fixed.
\subsection{The number of channels and the height threshold}
Fix one row and omit $i$. Use regime I for $10^5\le s<10^{40}$ and regime II for $s\ge10^{40}$.
Let $\gamma_{\rm tr}=1.57$, $\tau_{\rm tr}=0.318$. The two
geometric parameters are $a_{\rm L}=1/u_{\rm L}$ and the
compression $\lambda_{\rm R}$ of the right gap. The exponential
rate of the marking length is $\mu$, the fraction of the cutoff
assigned to common errors is $\theta$ and the multiplier defining
$\kappa$ is $\chi$. The column $V_*$ budgets the volume loss,
and $E_*$ the saving on the two residual errors, in units of $\Delta$
defined just below. All choices precede the test on $H$.
{\small
\[
\begin{array}{c|rrr|rr|rr|rrr}
 &u_{\rm L}&\lambda_{\rm R}&\mu&\theta&\chi&V_*&E_*&c_v&c_B&c_A\\ \hline
 I&3&24&72&0.113&163&6.6&56&2.10&34&5800\\
 II&120&57600&116644&0.001&233522&14450&3499400&1.16&0.00515&1250
\end{array}
\]}
\begin{equation}\label{eq:revised-design}
\begin{aligned}
 b_*&=38sL,&\Lambda&=b_*s^2,&\kappa&=\chi b_*,\\
 B&=c_B\Lambda s^6\log s,&
 \mathcal A&=c_A b_*^2s^8\log s,&
 k&=2^{\lceil\mathcal A/\log2\rceil},\\
 n&=2^{70}k\lceil\log k\rceil,&
 t&=\tau_{\rm tr}/s^2,& g&=\gamma_{\rm tr}\kappa s^2/\lambda_{\rm R},\\
 R&=g+1+a_{\rm L},&\Delta&=nt^2 B,&
 \rho&=0.109/L^2 .
\end{aligned}
\end{equation}
Define $m_*=\lceil e^{\mu nB}\rceil$ and $N_*=\lceil e^{(\mu+0.01)nB}\rceil$.
We will contradict
\begin{equation}\label{eq:rev-contradiction}
 H\ge\exp(120000000nB).
\end{equation}
Write $X=H^{1/1000}$, $h_0=\lceil H^3\rceil$,
$q_\flat=\lceil4.085s/L\rceil$, $q=q_\flat h_0$ and $T=nh_0$.
We have $L>14$, $s/L^2>440$, $s/L>6000$ and
$b_*/s^2<0.0055$ in both regimes, improving to $10^{-30}$ in II. At $10^5$ use
$\log(10^5)+2.754<14.27$ and then differentiate $s/L^j$ for $j=1,2$.
For II use $38(\log(10^{40})+2.754)<3700$.
The entries satisfy $1.0275\chi c_B<c_A$ by multiplication.
Consequently $0.5\cdot2.055\kappa B<\mathcal A$.
The scale gives
\[
 k\ge s^{300},\quad k\le n\le k^6,\quad
 \log X\ge120000nB\ge\max\{10000\log k,s^{300}\}.
\]
For the upper bound use $2^{70}(\log k+1)<k^5$.
Consequently $k^{10000}\le X$, $2n\le H$, $H^3\le q\le H^4$,
$q\le T\le H^5$ and $T\ge k^2$.

Order the summands as $a_0\le a_1$ and set $a_2=c$. Split the
exponents into parts of size $s^2$ and a possible positive remainder,
as in Section~\ref{sec:bezout}. Let $g_{i,h}$ be the product of the
primes contributing a part of size $h$ in $a_i$, counted with
repetition. The number of parts contributed by exponent $e$ is
at most $1+e/s^2$, so
\[
 W_*=\sum_{i,h}\log g_{i,h}\le W+3H/s^2\le H,
\]
where $\delta\ge 2r/(L-1.53)>3/s^2$. The length of a digit block
is $d_{i,h}=1+\lfloor k\log g_{i,h}/H\rfloor$. There are three
families of $s^2$ blocks, one base variable and two additional
B\'ezout blocks. Summing first gives the sharper estimate
\[
 m_{\rm var}=1+\sum_{i,h}d_{i,h}+2(k+1)
 \le 3+3s^2+2k+kW_*/H\le 4k .
\]
It follows that $10^{18}m_{\rm var}\le n$. Since
$q\ge H^3=X^{3000}\ge k^{30000000}>10^6$, take the integral
matrix of Theorem~\ref{thm:adaptive-polar} with $m=m_{\rm var}$
and all $q_j=q$. Denote this matrix by $A^{(0)}$. Use instead
\[
 J_2=2^{s^2},\qquad A=J_2 A^{(0)}.
\]
At every sufficiently large odd prime the two Koszul differentials in each tested
degree are scaled by the nonzero residue of $J_2$, so their ranks
are unchanged and the matrix still has full column rank. The lifting
and transposition in Theorem~\ref{thm:adaptive-polar} apply directly
to $A$. In particular the jet centres are now $Az$ with integer
coordinates divisible by $J_2$.

This choice depends on $H$ and precedes every residue prime.
The row $\ell^1$ norms are at most $m_{\rm var}J_2 D_{\rm grid}$.
In fact
\[
 \begin{aligned}
 \log(m_{\rm var}J_2 D_{\rm grid})
 &\le s^2\log2+\log(2m_{\rm var}^2s)+sn\log(q+1)\\
 &\le 6 k^7\log H\le X\le H/k .
 \end{aligned}
\]
For the second inequality use $m_{\rm var}\le k^2$, $s\le k$,
$n\le k^6$, $q+1\le H^5$ and
$s^2\log 2+\log(2k^5)\le k^3\le k^7\log H$. For the third use
$\log H=1000\log X$, $\log X\le\sqrt X$ and
$6000k^7\le k^{5000}\le\sqrt X$. The last inequality follows
from $k\le X$ and $H=X^{1000}$.
Thus the translated distinguished label has coordinates of absolute
value at most $e^{3H/k}$ and the translated replacements at most
$e^{X^6}$. Integrality preserves every congruence modulo $\ell^s$.

In particular $X\ge k^{10000}$ is available. Lemma~\ref{lem:bez-replace}
at this scale furnishes a label for each prime
$\ell\in[H^{50},H^{100}]$. The construction is made simultaneously
in the sense of choosing a fixed finite family before passing to $p$.
An individual lift only prescribes its own congruence.

\subsection{Checking the local hypotheses}
The bound $L\ge 2r/\delta+1.53$ follows by taking the log of
the unrounded lower bound for $s$. Take any sufficiently large
prime $p>s^2$ and put $\Pi=p^{s-1}$, $D=T\Pi$, $D_-=(T-2)\Pi$.
Since $T\ge k^2$, $D_-\ge3s^6\Pi$. For rows $\mathrm A,\mathrm B$
apply Propositions~\ref{prop:fourpairs} and~\ref{prop:fourfloor}
with $t=\rho$ in the notation of the local table. The unprescribed
power threshold there reduces to
$(h-1)(1/2-r/(2L))D_-$. For $\mathrm E,\mathrm F$ use
Proposition~\ref{prop:asymmetric}, and for
$\mathrm G_{16},\mathrm H_{16}$ use Proposition~\ref{prop:alt-square}.
The independent single-form option uses Theorem~\ref{thm:c}.
In each case the directional loss parameter is at most $1.074$
and energy is at most $1.019sD_-/L$. The three standard charts
have distinct moving directions even before excluding small primes.
Theorem~\ref{thm:bezout} therefore applies with the radius
$\rho=0.109/L^2$ of \eqref{eq:revised-design}. In particular
\[
 \log(N_r/N_c)\le\log3+3m_{\rm var}\log k\le13k\log k<n.
\]
Here the probe uses the ordinary cutoff $J_o=\lfloor T/k\rfloor$
and the Witt count $J_W=\lfloor\rho T\rfloor$. We have
$C_*D\le0.24999nq\Pi$ by the estimate below, so a nonintegral bound
on weight is interpreted by its floor.

\section{A smaller periodic space}
By Theorem~\ref{thm:adaptive-polar} each polarized channel
has weight below $(q+s)\Pi$, since
\[
 C_*\le(1.02+4/6000)s/L<0.24999q_\flat,\qquad
 q_\flat\le4.086s/L .
\]
Rebuild the periodic frame of Section~\ref{sec:periodic-packet} with aperture
$\eta=(200b_*)^{-1}$ and ambient Carnot cutoff $1.01sq\Pi$.
At distance $d$ the $m_d=d\min(2,s+1-d)$ variables have small
weights $p^\nu$, $0\le\nu<d$, and corresponding Carnot weights
$dp^\nu$. Denote the numbers of monomials under the ambient
cutoff and small cutoff $\eta q\Pi$ respectively by $v_0,b_0$.

\begin{lemma}\label{lem:revised-volume}
These spaces have $\log(v_0/b_0)\le c_v s^2\log s$. They permit
$n/b_*$ arbitrary channels at inclusive radius $\rho T\Pi$.
\end{lemma}
\begin{proof}
The fixed-multiplier criterion of
\cite[Section 7, Proposition 4]{Alder} suggests charging the
residual rather than an ambient monomial. In the current
normalization \eqref{eq:periodic-budget} already charges $q+s$
in units of $\Pi$. In detail, a residual term surviving the
coefficient extraction after the central translations has weight
at most $\eta q\Pi$ on good channels, since it divides a tested
monomial. On an exceptional channel its translated polynomial
has weight at most $(q+s)\Pi$. Thus for $h$ exceptional channels
the bound is $((n-h)\eta q+h(q+s))\Pi$. It suffices to drop
the subtraction $-h\eta q\Pi$. For $h\le n/b_*$ the sufficient
budget and the ambient bound follow from
\[
 b_*\eta+1+s/q\le1+1/200+s^{-2}
 <38(0.109)/4.086\le b_*\rho/q_\flat,\qquad
 s(q+s+\eta q)<1.01sq .
\]
This accounts once for the exceptional-channel improvement.
The sharper two-label result of \cite[Corollary 3]{Alder}
has different hypotheses.

Write $m=\sum_dm_d=s^2$.
A simplex of weights $w_j$ at cutoff $U$ has volume
$U^m/(m!\prod_jw_j)$ by diagonal scaling. Its lattice count
lies between this volume and the volume at cutoff $U+\sum_jw_j$,
by rounding down and attaching disjoint half-open unit cubes.
For the numerator take $\sum_jw_j\le ms\Pi$.
Since $m/q\le1/s$, division by the denominator volume gives
\[
 \log(v_0/b_0)\le m\log(1.02/\eta)+\sum_{d=1}^s m_d\log(s/d)
 \le m\log(1.02/\eta)+s(s-1) .
\]
Indeed $m_d\le2d$ and $\log(s/d)\le s/d-1$.
Division by $s^2\log s$ bounds the result by
\[
 1+\frac{1+\log(1.02\cdot200\cdot38L)}{\log s}.
\]
This decreases in $\log s$ because $(\log s)/L<1$. At $10^5$
and $10^{40}$ the values are below $2.096$ and $1.158$
respectively, using $\beta\le2.754$.

To verify the remaining packet properties, use the triangular
action from Lemma~\ref{lem:periodic-weights} on the new cutoff and invert
the new principal block. For $0<\sigma\le\eta/(2s^3)$ the
small cutoff $(\eta+\sigma)q\Pi$ still lies in the ambient
space. If $\sigma q\ge s^3$, its dimension divided by $b_0$
is at most $(1+2\sigma/\eta)^m\le1+4s^3\sigma/\eta$
by the same cube estimate and $e^x\le1+2x$ on $[0,1]$.
In the line argument of Theorem~\ref{thm:periodic-packet} the degree
before Cartier extraction is now at most $1.01sq\Pi$, and
after extraction at most $1.01sq\le4s^2q$. The leakage proof
may therefore retain the old degree allowance. Also
$v_0\le p^{sm}$ for $p>4s^2q$, by counting each exponent
separately. This constructs the required new sections.
\end{proof}

\section{The two-colour transport at each level}\label{sec:path}
Sections~\ref{sec:cut} and~\ref{sec:periodic-packet} supply the
composition identity and the line polynomial. A step
is represented by an integral square matrix acting on synchronized
lists of labels. Its row cost is an upper bound for the logarithm
of its maximum absolute row sum. Such costs add under multiplication
by the triangle inequality. Its relative discrepancy rank is the rank
of the discrepancy in \eqref{eq:tel} divided by the product of the list
length and $b_0$. The rank is measured over the decoding residue
field. At two successive steps the rank of the sum in \eqref{eq:tel}
is at most the sum of the two ranks. Replication preserves this
normalized bound since it gives a direct sum of copies.
The transport level $A_j$ here is unrelated to the digit polynomial
of the same subscript in Section~\ref{sec:bezout}.
The distinguished and replacement entry heights are \(h_*=TH\) and
\(h_\ell=TX^{995}\), respectively. Put \(\zeta=1/s\).
Then \(\zeta/q_\flat\ge1/(12s^2)\ge\max(s^{-20},960/\sqrt k)\).
Write \(\D\) for the common list length after synchronization.
We adapt the integer interpolation and encoding construction of
\cite[Section~50.5, pp.~196--203]{PM} and the three-colour group of
\cite[Section~55.2, pp.~228--230]{PM}. The congruence subgroup and
the factor of two in the word construction below are required by
the change to two colours. For the rational interpolation
argument see \cite[Section~7.3, Lemma~7.3]{OA}. The
expansion below partitions integer orbits into blocks of consecutive
nodes of variable length. This replaces the two offset permutations
of a grid step. The degree allowance in the rank estimate is
charged once per block. We retain every orbit, including those
shorter than the nominal block length.
Take
\[
 A_0=\frac{B}{0.76s^2},\qquad r_g=1+\frac1{1000s},
 \quad A_1=\min\{A_0 r_g^j:j\ge0,\ A_0r_g^j\ge2.054\kappa B\}.
\]
Then \(s^4\le A_0\le A_1\le2.055\kappa B\le s^{40}\) and
\(0.50A_1\le\log k\), by the design inequalities
$0.50\cdot 2.055\kappa B\le\log k$ and
$2.055\kappa B\le s^{40}$.
In particular \(A_1\le\log X\).
Each level carries the ordered product of independent uniform boxes
up to that level. The common path runs from \(A_0\) to \(A_1\)
and ends by rounding the product frequencies to uniform labels.
We call that final list the hub.

\subsection{The group with period two and its boxes}\label{sec:two-group}
Work over $\mathbb Z[\omega]/(\omega^{s+1})$ and index the rows and
columns of two-by-two matrices by $\mathbb Z/2\mathbb Z$. Write
$E_i(d)=\omega^d e_{i,i+d}$ with indices reduced modulo two.
Let $\widetilde{\mathcal G}$ consist of determinant-one matrices
\[
 1+\sum_{d=1}^s\sum_{i\bmod2}z_i(d)E_i(d),\qquad z_i(d)\in\mathbb Z .
\]
The rule $E_i(d)E_j(e)=\mathbf1_{j=i+d}E_i(d+e)$, with terms beyond
degree $s$ set to zero, gives closure under products and the finite
inverse series. It proves that inserting $z_{r\bmod2}(d)$ in position
$(r,r+d)$ defines a homomorphism to $P_s(\mathbb Z)$. Put
\[
 u_i(v)=1+vE_i(1),\qquad
 Z(y)=1+y\big(E_0(s)-\mathbf1_{2\mid s} E_1(s)\big).
\]
Both have determinant one. The positive-degree part of $Z(y)$ times
any positive-degree term vanishes, so $Z(y)$ is central.
Their images are $V_i(v)$ and $c(y)$. Both families are additive.

The degree-three bracket of alternating letters has a factor two.
Let $J_2=2^{s^2}$ and $\mathcal H_2$ be the subgroup generated by
$u_0(1),u_1(1)$ after reduction modulo $J_2$. Use the group
\[
 \mathcal G=\{x\in\widetilde{\mathcal G}:x\bmod J_2\in\mathcal H_2\}.
\]
It contains every $u_i(v)$, $v\in\mathbb Z$, and every $Z(y)$ with
$J_2\mid y$. The latter holds for all polarized translations by
our choice of integral matrix. Retain labels in $\mathcal G$ until
the sections are evaluated.

Every determinant term has even degree by parity of the sum of
column indices minus row indices. At each positive even degree $d$
solve $z_0(d)+z_1(d)+H_d=0$ for $z_1(d)$, where $H_d$ uses only
lower degrees. Call the remaining coordinates free.
The integer recursion commutes with reduction. Hence fixing free
residues belonging to a member of $\mathcal H_2$ and lifting them
arbitrarily gives an element of $\mathcal G$.

A box at $C\ge s^4$ consists of all $x\in\mathcal G$ whose free
coordinates satisfy $0\le z_i(d)<e^{dC}$. It contains the identity.
Conditional on an allowed tuple of residues modulo $J_2$, the free
coordinates of a uniform box element are independent uniform integers
in their indicated residue classes and intervals. In a coordinate of
degree $d$, a strip of length $D$ contains at most $D/J_2+1$ such
integers among at least $e^{dC}/J_2-1$ choices. Its conditional
probability, and hence its probability, is at most
\begin{equation}\label{eq:two-strip}
 2(D+J_2)e^{-dC}.
\end{equation}
For $x,P\in\mathcal G$ the orbit $xP u_i(j)P^{-1}$ belongs to
$\mathcal G$ for every integer $j$, so the only remaining membership
tests for the box are inequalities on its free coordinates.

Set $D_0=12(s+1)^3$ in this section. If the free coordinates
are bounded by $e^{dC}$ in absolute value then every degree-$d$
entry is bounded by $e^{dC}D_0^{d-1}$.
Indeed $H_d$ has at most $2(s+1)$ terms using two positive degrees
summing to $d$. Induction bounds each by $e^{dC}D_0^{d-2}$, and
the free linear term costs at most $e^{dC}$. If a product uses
$r'$ boxes through level $C\le A_1$, then
$r'\le1+(1000s+1)40\log s\le s^3$. The degree-$d$ coefficients
are bounded by $\exp(d(C+\log D_0+\log r'))$, by assigning each
of the $d$ unit degrees in order to factors. The sum of free degrees is
\[
 s(s+1)-\lfloor s/2\rfloor(\lfloor s/2\rfloor+1)
 \le 3s^2/4+s+1 .
\]
The logarithm of the number of distinct products is thus at most
\[
 2s\log3+(3s^2/4+s+1)(C+\log D_0+3\log s)\le0.76s^2 C .
\]
Here $\log D_0+3\log s\le7\log s$ and $C\ge s^4$.
Keep all tuple indices for transports. The count of values only
bounds a span and the cost of rounding the hub distribution.

The input therefore has log cardinality at most \(B\).
At the hub take \(K_+=\lceil\exp(0.76s^2A_1+\kappa B+5)\rceil\).
Allocate \(\lfloor K_+p_z\rfloor\) labels to each product \(z\)
of frequency \(p_z\), then fill remaining labels with products from the
same support. On a common multiple of both list lengths the two
lists can be matched except on a fraction at most
\(e^{0.76s^2 A_1}/K_+\le e^{-\kappa B-5}\). This is a permutation
step with that relative discrepancy rank. The output has
\[
 \log K_+\le0.76s^2 A_1+\kappa B+6\le1.57\kappa s^2B=\lambda_{\rm R}gB .
\]
All these estimates are upper bounds before projecting to the
periodic mask group, so identification after projection is harmless.

\subsection{Words and matching in the auxiliary group}\label{sec:int-words}
We give a word estimate including the divisibility needed for
repairs. Let $l$ be a positive odd integer and let $y\in\mathcal G$
have degree-$d$ entries divisible by $l^d$. Assume they are bounded
by $e^{dU_0}$, where $U_0\ge s^4$ and $\log l\le U_0/2$.
There is a word for $y$ in letters $u_i(v)$ with $l\mid v$,
of length at most $N'=\lfloor e^{s^2}\rfloor$. Its shifts satisfy
$|v|\le e^{U_0+3s^2}$. Every prefix and its inverse have degree-$d$
entries bounded by $e^{d(U_0+4s^2)}$.

\emph{The residue word.}
The images of $u_i(l)$ generate $\mathcal H_2$ because $l$ is
invertible modulo $J_2$. We first give a short word representing
the image of $y$. Put $\Gamma_1=\mathcal H_2$ and let
$\Gamma_{d+1}$ be generated by commutators of $\Gamma_d$ with
$\mathcal H_2$, using $[a,b]=aba^{-1}b^{-1}$. Nonconstant terms of
$\Gamma_d$ start in degree at least $d$, since
\[
 [a,b]-1=(ab-ba)a^{-1}b^{-1}.
\]
Thus $\Gamma_{s+1}=1$. Each quotient $\Gamma_d/\Gamma_{d+1}$
is central in $\mathcal H_2/\Gamma_{d+1}$ and generated by the at
most $2^d$ left-nested commutators of length $d$ in the two generators.
For $d=1$ this is generation of the abelianization. Inductively the
formulas
\[
 [ab,c]=a[b,c]a^{-1}[a,c],\qquad
 [a,bc]=[a,b]b[a,c]b^{-1}
\]
make the commutator of $\Gamma_d$ with $\mathcal H_2$ multiplicative
in both arguments modulo $\Gamma_{d+2}$. Changing the first argument
modulo $\Gamma_{d+1}$ has no effect. This proves the induction,
including inverse letters by multiplicativity. Each such commutator
uses at most $2^{d+1}$ letters by the recurrence $L_1=1$,
$L_{d+1}\le2L_d+2$.

Every element of $\mathcal H_2$ raised to the power
$E=2^{s^2+\lceil\log_2 s\rceil}$ is the identity. Indeed in $(1+N)^E$
all powers of $N$ beyond $s$ vanish, and, for $1\le r\le s$,
$r\binom Er=E\binom{E-1}{r-1}$ shows $J_2\mid\binom Er$.
Represent successive remainders in each central quotient by
these generators with exponents between $0$ and $E-1$.
Lifting the words to the integers gives a product $P_0$ congruent
to $y$ modulo $J_2$, of length at most
$E\sum_{d=1}^s 2^{2d+1}\le e^{0.8s^2}$ for $s\ge10^5$.
All shifts are $\pm l$, so each degree-$d$ entry of $P_0$ is
divisible by $l^d$.

\emph{Leading terms.}
For $1\le d\le s$ put $a_d=\lfloor(d-1)/2\rfloor$.
Given integers $v_1,\dots,v_d$, a word of length at most $2^{d+1}$
with shifts among $\pm v_r$ has no terms of degrees $1,\ldots,d-1$
and has degree-$d$ term $2^{a_d}\prod_r v_r$ times
\[
 E_i(d)\quad(d\ \text{odd}),\qquad
 E_i(d)-E_{1-i}(d)\quad(d\ \text{even}).
\]
For $d=1$ use one letter. At even $d$ take the bracket of the
preceding odd word in row $i$ with $u_{1-i}(v_d)$. At odd $d>1$
take the bracket of the preceding even word in row $i$ with
$u_i(v_d)$. The leading matrix commutator is the diagonal difference
in the former case and twice $E_i(d)$ in the latter. The identity
for $[a,b]-1$ proves the claim and the same length recurrence applies.
Setting any one factor to zero makes the entire word the identity.

\emph{Degree corrections with controlled shifts.}
Begin with $P=P_0$. Before correcting degree $d$ maintain agreement
below $d$ and
\[
 P\equiv y\pmod{2^{R_d}},\qquad
 R_d=s^2-\sum_{r<d}a_r.
\]
Both matrices have their degree-$d$ entries divisible by $l^d$.
For even $d$ the difference has trace zero by the determinant recursion.
There are thus at most two required coefficients $D$, each divisible
by $l^d 2^{R_d}$ since $l$ is odd.

Allow at most $d$ bracket words for each coefficient at degree $d$.
Their total number of letters is at most
$N_1=\sum_{d=1}^s2d\,2^{d+1}\le e^{2s}$.
This plus the residue length is below $N'$. Suppose the correction
shifts already used are bounded by $e^U$, with $U\ge U_0$.
The sum of absolute shifts of any current prefix or its inverse is at most
\[
 l e^{0.8s^2}+N_1 e^U\le(1+N_1)e^U .
\]
The magnitude of a degree-$d$ entry is bounded by the $d$th power of
that sum, by expansion. Comparing with $y$ gives
$|D|<(3(1+N_1)e^U)^d$. Choose
\[
 b=\lceil3(1+N_1)e^U/l\rceil,\qquad z=D/(l^d2^{R_d}).
\]
Then $|z|<b^d/2^{R_d}$. Write $z=\sum_{h=0}^{d-1}\theta_h b^h$
using digits of $|z|$ with its sign attached. In particular
$|\theta_{d-1}|\le |z|/b^{d-1}<b/2^{R_d}$.

For digit $h$ use the bracket word with factors $l\theta_h$, $h$ copies
of $lb$ and $d-h-1$ copies of $l$. Multiply one of the last copies
by $2^{R_d-a_d}$ if $h<d-1$. For $h=d-1$ multiply the digit factor
by $2^{R_d-a_d}$ instead. This includes $d=1$.
The exponent is nonnegative because $\sum_{r=1}^s a_r\le s^2/4$.
The leading coefficient becomes $l^d2^{R_d}\theta_h b^h$. Each word
reduces to the identity modulo $2^{R_d-a_d}$ since one factor
vanishes. Thus multiplying by the correction words on the right
maintains the congruence for $R_{d+1}=R_d-a_d$ while matching the
next degree. All shifts remain divisible by $l$, preserving the other
divisibility as well.

The modified factor has size at most $lb$. For a modified padding
factor use $2^{R_d-a_d}\le2^{s^2}\le e^U/l\le b$ and for a modified
digit use the upper bound on $|\theta_{d-1}|$. Every other factor is also
bounded by $lb$. Since $lb\le4(1+N_1)e^U$, increasing $U$ by
$\log(4(1+N_1))\le3s$ once per degree suffices. This gives the
claimed shift bound, and the sum of the absolute shifts is at most
$(1+N_1)e^{U_0+3s^2}\le e^{U_0+4s^2}$. Expansion for every prefix
and for its reversed, negated inverse gives the asserted entry bound.
Pad shorter words with zero shifts.
For a box at $C'$ apply the result with $l=1$ and
$U_0=C'+\log D_0$. In particular the shifts are bounded by
$e^{C'+4s^2}$ and the degree-$d$ entries of all prefixes and their
inverses by $e^{d(C'+5s^2)}$.

We use two elementary facts about matching. A permutation matching
two lists except on a fraction $\epsilon$ has zero row cost and
relative discrepancy rank at most $\epsilon$, since each mismatched
block column contributes at most $b_0$ to the rank. Applying the
same function to both lists preserves every exact match. In
particular, if $P$ matches a first list to a second, and $S$ takes
the second to its image under a fixed function, then $P^{-1}SP$
takes the first to its corresponding image, losing at most
$2\epsilon$ in additional relative rank by \eqref{eq:tel}.
It remains congruent to the identity whenever $S$ is. Here and below
a matrix takes one list to another in the sense of a transport with
the stated discrepancy, allowing mismatches.

For a fixed $u\in\mathcal G$ with positive-degree entries bounded by
$e^{C/2}$, a uniform box variable $x$ at $C\ge s^4$ matches $xu$
except on a fraction at most $e^{-C/4}$. In fact
$x(u-1)$ displaces a free degree-$d$ coordinate by at most
\[
 (s+1)e^{(d-1)(C+\log D_0)+C/2}\le e^{dC-C/3}.
\]
By \eqref{eq:two-strip} the probability of lying in one of the
two boundary strips is at most $4(e^{-C/3}+J_2e^{-dC})$.
Summing over at most $2s$ coordinates gives the asserted bound
since $s^2\log 2\le C/2$ and $\log(16s)\le C/12$. Multiplication is
injective and the free coordinates determine the whole element,
so the partial matching extends to a permutation. The same proof
works after any fixed left translation of the two lists.

\subsection{Integral interpolation}\label{sec:int-interp}
Let $X^{-510}\le\sigma\le\eta/(2s^3)$ and put
\[
 m_{\max}=\lceil 2/\sigma^2\rceil,\qquad
 1\le m_0\le m_{\max},\qquad
 \nu=\lfloor\sigma q\rfloor,\qquad M=m_0\nu.
\]
Since $q\ge X^{3000}$, we have $\sigma q\ge X^{2490}\ge s^3$.
Choose $m_0$ integral in the indicated interval. Thus
$m_{\max}\le3/\sigma^2$, $\sigma q/2\le\nu\le\sigma q$
and $M\le3q/\sigma$. At $m_0=m_{\max}$ we also have $M\ge q/\sigma$.

\begin{lemma}\label{lem:int-interp}
For $x\in\mathcal G$, a colour $i$ and an integer $w$, consider
the lists with masks $xu_i(j)$ and $xu_i(j+w)$ at the slots
$(j,h)$, $0\le j<m_0$, $0\le h<\nu$. There is a nonsingular
integer matrix $\mathsf H(w)$ of row cost at most
$10M\log(2+m_0+|w|)$ with relative discrepancy rank at most
$8s^3\sigma/\eta+4s^2q/M$ for every sufficiently large residue prime
$p$. When $m_0=m_{\max}$ this is at most $10s^3\sigma/\eta$.
Its entries are integer polynomials in $w$, independent of $x$.
If a prime $\ell\ge m_0$ divides $w$, one may instead use a matrix
congruent to the identity modulo $\ell$, at additional cost
$\log(1+\ell M)$ and with the same rank bound.
\end{lemma}
\begin{proof}
For a polynomial $f$ write $[u^h]f(j+u)$ for its Taylor coefficient,
without division by a factorial. Set
\[
 B_{j,h}(z)=(z-j)^h\prod_{0\le l<m_0,\ l\ne j}(z-l)^\nu,
 \qquad
 \mathsf H(w)_{(j',h'),(j,h)}=[u^{h'}]B_{j,h}(j'+w+u).
\]
These polynomials have degree below $M$. The matrix at $w=0$ is
block diagonal, with triangular blocks of diagonal entry
$\prod_{l\ne j}(j-l)^\nu\ne0$ at node $j$. The empty product equals one in the single-node
case. Thus for every positive $m_0$ the polynomials form a basis over $\mathbb Q$ and over every field of prime
characteristic at least $m_0$. The translated samples are still
invertible because a kernel polynomial would be divisible by
$\prod_j(z-j-w)^\nu$ of degree $M$. The sum of absolute coefficients
of each translated linear factor is at most $2+m_0+|w|$. Multiplying
these bounds and then allowing $M$ entries per row gives the claimed
cost. The formulas show integrality and polynomial dependence.

Take $p\ge m_0$ large enough for Lemma~\ref{lem:revised-volume}.
For $a=0,w$ let $\mathcal U(a)$ be the direct sum over all slots
of the enlarged spaces at $xu_i(j+a)$, after projection to the
periodic mask group. Their dimensions are bounded by
$M(1+\xi)b_0$ with $\xi=4s^3\sigma/\eta$. On vector samples
the map from nodes $j$ to nodes $j+w$ is
\[
 J=(\mathsf H(w)\mathsf H(0)^{-1})^{[v_0]}.
\]
Set $D_{\rm line}=4s^2q$. We claim
\[
 \dim\big(J\mathcal U(0)\cap\mathcal U(w)\big)
 \ge\max(0,M-D_{\rm line})b_0.
\]
When $M>D_{\rm line}$ take the polynomial lifts $f_a(z)$ of the
$b_0$ columns at $x$ from Theorem~\ref{thm:periodic-packet} with
the cutoff of Lemma~\ref{lem:revised-volume}. Use $z^r f_a(z)$,
$0\le r<M-D_{\rm line}$. At every node $z_0$ on either list,
\[
 [u^h](z_0+u)^r f_a(z_0+u)
 =\sum_{l=0}^{\min(h,r)}\binom rl z_0^{r-l}
                      [u^{h-l}] f_a(z_0+u).
\]
Here $h-l+1\le\nu\le\sigma q$, so all terms lie in the required
enlargement. These polynomials are independent since at the smallest
power $r$ occurring in a relation the coefficient is a combination
of the independent columns $f_a(0)$, with common left inverse
$\pi$. Their degrees are below $M$, so sampling is injective.
Their output samples prove the claim. For $M\le D_{\rm line}$
the lower bound is zero.

A column in the first term of the discrepancy is the output sample
of $B_{j,h}$ times one section column at $xu_i(j)$. Its input
samples are supported at node $j$, so it belongs to $J\mathcal U(0)$.
The second term is in $\mathcal U(w)$. Applying $\pi$ on each slot
annihilates the difference and surjects from $\mathcal U(w)$ onto
dimension $Mb_0$, because the section columns belong to the
enlargement. The dimension of the kernel on the sum, divided by
$Mb_0$, is at most
\[
 2(1+\xi)-\frac{\max(0,M-D_{\rm line})}{M}-1
 \le 2\xi+D_{\rm line}/M
 =8s^3\sigma/\eta+4s^2q/M.
\]
The last estimate is valid also if the bound exceeds one. At the
maximum number of nodes use $q/M\le\sigma$ and $4s^2\le 2s^3/\eta$.

Finally, if $\ell\mid w$ then $\mathsf H(w)\equiv\mathsf H(0)
\pmod\ell$. For $\ell\ge m_0$ lift $\mathsf H(0)^{-1}$ modulo
$\ell$ entrywise to $[0,\ell-1]$. The lift has nonzero determinant
modulo $\ell$, hence also over $\mathbb Q$. It is block diagonal by
node, so as a move on the destination list it has zero discrepancy
because all slots at one node have the same mask. Left multiplication
by it gives the correction with row sum at most $\ell M$ for this
extra factor.
\end{proof}

\subsection{Repair and simultaneous encoding}\label{sec:int-repair}
Let $A_p$ be the first grid level at least $X^{100}$ and $A_f$
the first at least $10H/k$, so $A_p\le2X^{100}$ and
$A_f\le20H/k$. Both exceed $A_1$ and are at most $H$.
A path on this grid has at most $X^2$ steps because
$\log r_g\ge 1/(1000s+1)$ and $(1000s+1)\log H\le X^2$.
Define the pad index set $\mathcal I$ as the product of all box
indices from $A_0$ through $A_p$, together with the slots of
Lemma~\ref{lem:int-interp} at $\sigma_0=X^{-80}$ and $m_0=m_{\max}$. This parameter
lies in the allowed range since $\eta\ge s^{-4}$.
The pad list $b$ consists of the products of the boxes in order,
independent of the slot. For any free coordinate there are at most
$2e^{dC}$ choices in its box. Thus a box has log cardinality at
most $\sum_{d=1}^s3(dC+\log2)\le4s^2 C$, and
\[
 \log|\mathcal I|\le (X^2+1)4s^2 A_p+\log(3qX^{80})\le X^{200}.
\]
Fix a replacement prime $H^{50}\le\ell\le H^{100}$.

\begin{lemma}\label{lem:int-repair}
For $x,y\in\mathcal G$ with coordinates of magnitude at most
$e^{X^{10}}$ and $x\equiv y\pmod{\ell^s}$ there is a nonsingular
integral transport from $bx$ to $by$ congruent to the identity
modulo $\ell$. It has cost at most $qX^{200}$ and relative
discrepancy rank at most $X^{-50}$.
\end{lemma}
\begin{proof}
The entries of $x^{-1}y$ have magnitude at most $e^{X^{20}}$.
Indeed the truncated inverse series gives at most
$(s+1)[3(s+1)]^{s+1}$ terms, each a product of at most $s+1$
entries. Each positive degree $d$ of $x^{-1}y$ is divisible by
$\ell^d$, since $d\le s$ and $x^{-1}y\equiv1\pmod{\ell^s}$.
Since $x^{-1}y\in\mathcal G$, apply Section~\ref{sec:int-words}
with $l=\ell$, which is odd, and $U_0=X^{20}$. We have
$\log\ell\le100000\log X\le U_0/2$. Thus the word has length
at most $N'$, with all shifts divisible by $\ell$ and of magnitude
at most $e^{X^{20}+3s^2}\le e^{X^{21}}$.

For a letter $u_i(w)$ of this word the repair slots satisfy
$m_0\le3X^{160}\le\ell$ and $M\le3qX^{80}$. Apply the corrected
matrix of Lemma~\ref{lem:int-interp}. Its cost is bounded by
\[
 60qX^{101}+\log(1+\ell M)\le qX^{150},
\]
since $\log(2+m_0+e^{X^{21}})\le2X^{21}$ and $q\le H^4$.
Its relative rank is at most $10s^3 X^{-80}/\eta\le X^{-70}$.
For each fixed earlier tuple and each slot, match $b$ with
$bu_i(j)$ in the last box. The matching estimate of
Section~\ref{sec:int-words} applies to this shift, to $u_i(w)$
and to $x$ because their entries are bounded by $e^{A_p/2}$.
It costs at most $e^{-A_p/4}\le X^{-70}$ in relative rank.
The corrected matrix acts for each fixed box tuple over the slots.
The two permutations removing the offsets are inverse to each
other since $u_i(j+w)=u_i(j)u_i(w)$. Thus the transport from $b$
to $bu_i(w)$ is congruent to the identity and loses at most
$3X^{-70}$ in relative rank.

For a word beginning with $u$, first take this move from $b$ to
$bu$. Transfer the move for the suffix from $b$ to $bu$ by
conjugating with the matching permutation as above, with the fixed
function being right multiplication by the suffix. This costs
at most $2X^{-70}$ in additional relative rank and preserves the
congruence. Induction starting with the empty word gives a move
from $b$ to $b(x^{-1}y)$. Transfer it from $b$ to $bx$ by the
same argument, now with the entire word. The endpoint is $by$.
The total relative rank is at most $(5N'+2)X^{-70}\le X^{-50}$
and the total cost at most $N'qX^{150}\le qX^{200}$, since $N'\le X$.
Independent prefixes in $b$ cause no loss, by taking block sums.
\end{proof}

For $x\in\mathcal G$ let $r_*(x)=x$ and form $r_\ell(x)$ by
reducing the free coordinates modulo $J_2\ell^s$ to the interval
$[0,J_2\ell^s)$ and reconstructing the others. The determinant
recursion preserves both reductions. Thus $r_\ell(x)$ belongs
to $\mathcal G$ and is congruent to $x$ modulo $\ell^s$.
Since $\log(J_2\ell^s)\le s^2\log2+100000s\log X\le X^2$,
all its entries are bounded by $e^{s(X^2+\log D_0)}\le e^{X^4}$.
For a scenario
$\iota\in\{*\}\cup\{\text{replacement primes}\}$ encode $x$ by
the list $br_\iota(x)$ on its own copy of the pad. Equal masks in
$\mathcal G$ have equal encodings on every pad index. Thus a
permutation matching ordinary masks before encoding works in all
scenarios, tensored with the identity on the pad. It incurs at most
the same relative rank loss.

\begin{lemma}\label{lem:int-encoded}
The step of Lemma~\ref{lem:int-interp} admits simultaneous integral
transports between its encoded lists. Each replacement matrix is
congruent modulo its own prime to the target matrix. Their relative
discrepancy ranks are at most $8s^3\sigma/\eta+4s^2q/M+X^{-40}$.
The cost bound at the target is unchanged, and the replacement cost
is at most $qX^{600}$. The same conclusions hold after translating
the initial masks on the left before encoding and in the reverse
direction.
\end{lemma}
\begin{proof}
Write $w_*=w$ and take $w_\ell$ to be its least nonnegative residue
modulo $\ell^s$. At fixed pad index use the matrix
$\mathsf H(w_\iota)$ from Lemma~\ref{lem:int-interp} between
\[
 br_\iota(x)u_i(j)\quad\text{and}\quad
 br_\iota(x)u_i(j+w_\iota).
\]
The starting masks vary with the pad and the scenario, but the
matrices depend only on the shift. Their polynomial entries give
the required congruences. At the target the endpoints are the
desired ones. At a replacement, with the common factor $b$ removed,
the endpoints are congruent modulo $\ell^s$ to the respective
canonical representatives of $xu_i(j)$ and $xu_i(j+w)$. They
are bounded in magnitude by $e^{X^{10}}$, by the representative
bound, $j<m_0\le3X^{1020}$ and $w_\ell<\ell^s\le e^{X^2}$.
At each fixed slot apply Lemma~\ref{lem:int-repair} over the pad
to pass from the canonical start to the displayed start and from
the displayed end to the canonical end. At the target use the
identity for both repairs. The extra loss is at most
$2X^{-50}\le X^{-40}$ and all congruences survive. The replacement
cost is at most
\[
 2qX^{200}+10(3qX^{510})\log(2+3X^{1020}+e^{X^2})
 \le qX^{600}.
\]
Only the upper bounds on $m_0$ and $M$ enter this cost estimate.
The two repairs use the independent pad with its own fixed full
node count at $\sigma_0$. They are block sums over the outer slots,
so shortening the outer block, even to one node, does not increase
their costs or normalized ranks. No bound was needed on $x$ itself, so left translation is allowed
before encoding. For reversal start at $xu_i(w)$ and use $-w$,
reducing this new shift separately at every replacement.
\end{proof}

\subsection{Consecutive blocks on integer orbits}\label{sec:int-orbits}
The next estimate uses the full tuple indices, prior to projection
and prior to compression of the hub. For a path from grid level
$A$ to grid level $Y$ take at every step $C\to C'=r_g C$
\begin{equation}\label{eq:orbit-schedule}
 \sigma_C=e^{-0.490C}+e^{-0.490A}\sqrt{C/Y}.
\end{equation}
Here $s^4\le A\le A_1\le\log X$, $A\le C<Y\le H=X^{1000}$.
The second term is at least $X^{-0.490} X^{-500}$ since $C\ge1$.
In particular $X^{-510}\le\sigma_C\le2e^{-0.490s^4}
\le\eta/(2s^3)$. In this subsection use
$m_{\max}=\lceil2/\sigma_C^2\rceil\le3e^{0.980C}$
and $\nu=\lfloor\sigma_C q\rfloor$.

\begin{lemma}[Counting orbit blocks]\label{lem:int-boundary}
Let $P$ be a prefix of the word for a fixed element at level $C'$
and let $i$ be a colour. Define
\[
 T_j(x)=xP u_i(j)P^{-1},\qquad j\in\mathbb Z,\quad x\in\mathcal G.
\]
Let $J_C$ be the number of elements in the box at level $C$.
Partition its intersections with the $T$-orbits into consecutive
blocks of length $m_{\max}$ and a final nonempty shorter block
when necessary. Writing $J_{\rm bl}$ for the total number of
blocks, we have
\[
 \frac{J_{\rm bl}}{J_C}
 \le \frac{1}{m_{\max}}+e^{-0.988C}
 \le \frac32\sigma_C^2 .
\]
\end{lemma}
\begin{proof}
The additive law gives $T_jT_l=T_{j+l}$ and
\[
 T_j(x)-x=jxP E_i(1)P^{-1}.
\]
Thus each free coordinate is affine in $j$ and the free degree-one
coordinate in row $i$ increases by $j$. The action is free, and
each orbit has a unique origin at which this coordinate is zero.
The free coordinate inequalities cut out intervals in $j$, whose
intersection is bounded by the degree-one inequality. The remaining
coordinates are determined by the determinant. Any additional
congruence condition defining the group is invariant along the
orbit, since $P,u_i(j)$ and $x$ all belong to the group.
Consequently every nonempty intersection consists of consecutive
integer points and contains exactly one $x$ with $T_{-1}(x)$
outside the box.

For $x$ in the box, a free degree-$d$ coordinate is displaced by
$T_{-1}$ by at most
\[
 (s+1)^2 e^{(d-1)(C'+5s^2)}
 \le e^{dC-0.989 C}=:D_d .
\]
Indeed the degrees in $x,P,P^{-1}$ sum to $d-1$, giving at most
$(s+1)^2$ choices in the matrix-unit multiplication rule. The
prefix bound holds also for $x$ since $\log D_0\le5s^2$. Use
$s(C'-C)=0.001C$ and $5s^3+2\log(s+1)\le0.010C$, valid since
$C\ge s^4$ and $s\ge10^5$.

An exit requires an initial free coordinate in one of the two
boundary strips of width $D_d$. By \eqref{eq:two-strip}, their
combined probability is at most
\[
 4(e^{-0.989 C}+2^{s^2}e^{-C})\le8e^{-0.989 C},
\]
using $s^2\log2\le0.011 C$. Sum over at most $2s$ coordinates.
The fraction of first points is at most
$16s e^{-0.989C}\le e^{-0.988C}$, since $\log(16s)\le0.001 C$.

An intersection of $a$ points contributes $\lceil a/m_{\max}\rceil
\le a/m_{\max}+1$ blocks, also when $a=1$. The sum of the lengths
is $J_C$ and the sum of the additive ones counts exactly the first
points just bounded. Divide by $J_C$ and use
$1/m_{\max}\le\sigma_C^2/2$ and $e^{-0.988C}\le e^{-0.980C}
\le\sigma_C^2$. This proves both estimates.
\end{proof}

\begin{proposition}[Expansion by orbit blocks]\label{prop:int-orbit}
For an individual letter at this step there are ordinary and
simultaneously encoded transports with respective cost bounds
$90qC/\sigma_C$ in the ordinary and target cases and $qX^{600}$
at a replacement. In each case the relative discrepancy rank is
bounded by
\[
 10s^3\sigma_C/\eta+X^{-40}.
\]
They use only $\nu$ copies of each tuple, apart from the independent
pad in the encoded case. These conclusions hold under a common
left translation of the masks before encoding and in both directions.
\end{proposition}
\begin{proof}
Append a new independent index for the box at level $C'$. Express
its element as a word from Section~\ref{sec:int-words}, padded by
zero shifts to length $N'$. Hold this new index and the indices
earlier than the level-$C$ box fixed. Write $a$ for the product
of the earlier factors, $x$ for the uniform level-$C$ box variable,
$P$ for the current prefix and $u_i(w)$ for the next letter.
We must pass, on the same tuple indices, from $axP$ to
$axPu_i(w)$, with $\nu$ copies for each $x$ at both ends.

Partition the $x$ indices by Lemma~\ref{lem:int-boundary}. In a
block starting at $x_0$ the indices are $T_j(x_0)$ for
$0\le j<m_0$. The two endpoint masks for each such $j$ are
\[
 aT_j(x_0)P=ax_0Pu_i(j),\qquad
 aT_j(x_0)Pu_i(w)=ax_0Pu_i(j+w).
\]
Thus the tuple indices themselves supply the distinct nodes.
The $\nu$ copies supply the Taylor orders. Apply
Lemma~\ref{lem:int-interp} on exactly this block, or
Lemma~\ref{lem:int-encoded} on its product with the independent
pad. For the reverse direction the same block starts at
$ax_0Pu_i(w)$ with shift $-w$. This also gives the correct reverse
encoding, since the starting mask is translated before reduction.
As $m_0\le3e^{0.980 C}$ and $|w|\le e^{C'+4s^2}$, we have
$\log(2+m_0+|w|)\le3C$. Using $M\le3q/\sigma_C$ gives the
claimed ordinary and target cost. All encoded replacement blocks
have cost at most $qX^{600}$, regardless of their length.

Take the direct sum over all blocks, indexed by $l$. Write $m_l$
for their respective numbers of nodes. Then $\sum_l m_l=J_C$
and the number of Taylor slots in block $l$ is $m_l\nu$.
Any independent pad has the same size throughout, so its factor
cancels in the relative rank. By additivity of rank on block sums,
the relative discrepancy rank is at most
\[
 \begin{aligned}
 &\frac{1}{J_C\nu}\sum_l m_l\nu
    \left(8s^3\sigma_C/\eta+
                \frac{4s^2q}{m_l\nu}+X^{-40}\right)\\
 &\qquad=8s^3\sigma_C/\eta+X^{-40}
            +\frac{4s^2q}{\nu}\frac{J_{\rm bl}}{J_C}\\
 &\qquad\le 8s^3\sigma_C/\eta+X^{-40}+12s^2\sigma_C
 \le 10s^3\sigma_C/\eta+X^{-40}.
 \end{aligned}
\]
Here $\nu\ge\sigma_C q/2$, Lemma~\ref{lem:int-boundary}
controls the block count, and $6\eta\le s$. This calculation
does not require a lower bound on any individual block length
apart from positivity. Taking further block sums over the fixed
earlier indices and new box index preserves the bound.

Return both endpoints to the original tuple ordering.
The blocks were chosen solely by $P,i,x$ in the ordinary
group, with no dependence on the replacement prime or the pad.
Thus reindexings before and after the block sum are identical
across scenarios and preserve the matrix congruences. A common
left translation changes only $a$. The next letter may have a
different partition since we are back in tuple ordering and
$\nu$ is fixed throughout the step. At completion the $C'$ factor
has been appended to the full tuple product.
\end{proof}

\subsection{Summing the interpolation schedule}\label{sec:sched}
Here $\eta\ge s^{-4}$ since $200b_*\le s^4$, so the
coefficient of $\sigma_C$ in the leakage estimate is at most
$10s^7$. For a final grid level $Y$, summing the geometric
progression backwards costs at most
$(1-r_g^{-1/2})^{-1}\le4000s$.
For nonempty paths the successive terms \(e^{-0.490C}\) have ratio
at most \(1/2\) and \(\sum_C\sqrt{C/Y}\le4000s\).
Consequently
\[
 \sum_C\sigma_C\le(2+4000s)e^{-0.490A},\qquad
 \sum_C C/\sigma_C\le4000sY e^{0.490A}.
\]
Summing Proposition~\ref{prop:int-orbit} gives relative rank
at most
\[
 e^{s^2}(3+10s^7)(2+4000s)e^{-0.490A}+X^{-37}
 \le e^{-0.488A}.
\]
For this bound the path has at most \(X^2\) steps,
\(e^{s^2}\le X\), and the logarithm of twice the displayed prefactor
is at most \(0.001A\), since \(A\ge s^4\).
The total ordinary or target cost is at most
\(90e^{s^2}4000s qY e^{0.490A}\le qY e^{0.491A}\).
The folded replacement cost is at most \(qX^{610}\).
Reversing moves by starting with the translated list and negating
the shift gives the same estimates. Empty paths use the identity.

\subsection{Common and individual savings}\label{sec:savings}
On the common path restart the schedule on every single step.
The total ordinary cost is at most \(s^3q A_1e^{0.491A_1}\le qX^3\).
Record a rank saving \(l_\ell=0.4875C\) on a step starting at \(C\)
and \(l_\ell=\kappa B\) for the final rounding. In other words,
\(\operatorname{rank}E_\ell\le\D b_0e^{-l_\ell}\).
At a grid step the logarithm of the number of sections in the union
of its two endpoint supports is at most
\[
 \log2+0.76s^2 C'\le0.765375s^2 C=1.57s^2 l_\ell.
\]
At rounding, both endpoints use products from level \(A_1\), so the
same bound holds with \(l_\ell=\kappa B\). Every \(l_\ell\)
is at least \(B/(1.57s^2)\).

\subsection{Synchronization and the translated legs}\label{sec:int-sync}
Use three expansions from $A_0$ to $A_1$, from $A_1$ to $A_f$,
and from $A_1$ to $A_p$. For each expansion take the product
of the cardinalities of its step index sets, including all box
tuple indices through the new level and the $\nu$ Taylor orders for
that step, but excluding the independent pad of the encoded
construction. Multiply also by the two endpoint tuple lengths,
which covers an empty expansion. Let $d_{\rm rep}$ be the product
of these three integers and $K_+$. Set
\[
 \D=d_{\rm rep}|\mathcal I|.
\]
Each step has at most $X^2+2$ boxes of log size at most $4s^3H$
and at most $q$ Taylor orders. There is
no factor for the lengths of the orbit blocks, since the nodes
are actual box indices. Its log size and that of
each endpoint are below $X^4H$. Therefore
\[
 \log\D\le3(X^2+2)X^4H+\log K_++X^{200}\le H^3,
\]
using $\log K_+\le\lambda_{\rm R}gB\le X$ from \eqref{eq:revised-design} and
$\log X\ge120000nB$, with $\lambda_{\rm R}g=1.57\kappa s^2\le n$.

Repeat each ordinary step uniformly on $\D$ positions. At a joint
the output tuple of the preceding step and the input tuple of
the next both have uniform multiplicity, since the new box index
is independent and every slot is retained. A permutation matching
tuple identities therefore identifies the two endpoints exactly.
For encoded paths use the same argument on $d_{\rm rep}$ positions
and leave the independent pad unchanged. In particular the ordinary
padding endpoint may be ordered as $b$ repeated $d_{\rm rep}$
times, since its extra repair slots are just uniform repetitions.
All these choices of indices and permutations are independent of
the decoding prime. The common path, including its final hub
rounding, has one matrix for every label and channel. Fix the input
ordering and the ordering of the $K_+$ hub labels, repeated
uniformly. These two label maps will serve in every scenario.

In one channel write $y_*,y_\ell$ for the signed distinguished
and replacement translations. They satisfy
\[
 |y_*|\le e^{3H/k}\le e^{A_f/2},\qquad |y_\ell|\le e^{X^6},
 \qquad y_\ell\equiv y_*\pmod{\ell^s}.
\]
As $J_2$ divides every $y_\iota$, we have $Z_\iota=Z(y_\iota)\in\mathcal G$. On $d_{\rm rep}$ positions let $x$
be the uncompressed hub tuple product, independent of the pad.
Take the expansion to $A_f$, match the last box to its left
translate by $Z_*$ and return by the reversed expansion translated
on the left by $Z_*$. Centrality moves the translation through
the fixed earlier factors. The matching estimate of
Section~\ref{sec:int-words} gives relative loss at most $e^{-A_f/4}$.
Make this match before encoding and lift the same permutation
to every scenario. Using the encoded expansions on both sides
thus gives simultaneous paths on $\D$ positions from
$br_\iota(x)$ to $br_\iota(Z_*x)$.

Connect these paths to the ordinary pad. First, for each fixed
$x$, match $b$ to $bx$ using the last pad box. The count at
$A_1$ gives $|z_i(d)|\le e^X$ for $x$, since
$d(A_1+\log D_0+3\log s)\le X$. At each replacement repair
$bx$ to $br_\ell(x)$ by Lemma~\ref{lem:int-repair}. On the return
side repair $br_\ell(Z_*x)$ to $bZ_\ell x$. This is legitimate
because $Z_\ell x\equiv Z_*x\pmod{\ell^s}$ and the entries of
$Z_\ell x$ have magnitude at most $(s+1)e^{X^6+X}\le e^{X^{10}}$.
Use identity repairs at the target, where no size bound on
$Z_*x$ is required. Finally $bZ_\iota x=Z_\iota bx$ matches
$Z_\iota b$ by the inverse of the initial matching permutation
in every scenario. Each connector costs zero at the target,
at most $qX^{200}$ at a replacement and at most
$e^{-A_p/4}+X^{-50}\le2X^{-50}$ in relative rank.

For the entire leg, undo the hub rounding, expand to the ordinary
pad, perform this path from $b$ to $Z_\iota b$, reverse the
ordinary padding expansion translated by $Z_\iota$, and restore
the rounded hub with the same left translation. The ordinary
matrices are independent of this left translation because the
matching equalities persist and the Hermite matrix is independent
of its starting mask. All permutations used to compare scenarios
are common to them, and each pair of repair matrices is congruent
to the corresponding target identities. By block sums and
composition the entire replacement matrix agrees with the target
modulo $\ell$. Nonsingularity over $\mathbb Q$ follows from
nonsingularity of each factor. After projection the endpoints at
each hub label differ by exactly $c(y_\iota)$. Four expansions,
one central match, two connectors and two hub matches remain in
the relative rank account.
Summing gives for each individual leg
\[
 4e^{-0.488A_1}+e^{-A_f/4}+4X^{-50}
                     +2e^{-\kappa B-5}\le e^{-\kappa B}.
\]
Here \(A_1\ge2.054\kappa B\), \(A_f\ge10H/k\gg A_1\)
(in particular \(A_f\ge 10 A_1\)), and \(\log X\ge A_1\).

The largest target cost for a far expansion is
\[
 q A_f e^{0.491 A_1}\le20qH k^{-0.018}
       \le \zeta TH/(48n).
\]
The last inequality uses \(k^{0.018}\ge s^{5.4}\ge960s q_\flat\).
The padding expansion costs at most \(2qX^{101}\), and each
replacement expansion or connector costs at most \(qX^{610}\),
below \(\zeta TX^{995}/(48n)\) by \(s q_\flat\le12s^2\).
Thus each leg and the common path cost at most \(\zeta h_i/(8n)\)
separately, for the indicated heights \(h_i\). Rounding and ordinary
matches are permutations. This verifies the weaker requirement on
\(\log k\) directly.

For later use the ordinary expansion to a padded endpoint costs at most
$qX^{610}$ as well. The common path costs $qX^3$ or less.
For each height $h_i$ the product of the common path and the individual
leg thus has row cost at most $\zeta h_i/(4n)$. The tensor product
over the $n$ channels has maximum log entry at most $\zeta h_i/4$.
Each leg ends at the corresponding output mask shifted in the centre
by the signed integer coordinate of the polarized label. In a replacement
scenario use the congruent matrices constructed above on precisely the
same indices. The integrated price argument requires the same input
and output maps for every scenario.

\section{Stacks, the price theorem and recovery}\label{sec:price-laws}
We give the arrays before stating the price theorem. This formulation makes the dependence on a single
price explicit. It follows the layout of \cite[Lemma~50.5,
Steps~1--5, pp.~207--211]{PM}. All index sets below are finite.
A tensor in a layout is an array, one index for each factor with
its site specified. Maps on all indices at one site are local.
A wire of size $d$ between two sites is the equality matrix of
size $d$ in those two indices. Products concatenate indices.
Widths below are half the perimeter of the convex hull of the
sites, with a segment counted twice. The four sites are
$A=(-a_{\rm L},0)$, $L'=(0,t)$, $M=(1,t)$ and $Z=(1+g,0)$.
Write $w,w_3$ for the widths of the full scene and of $\{A,M,Z\}$.
In particular $|AZ|=R$ and
$w-w_3=(|AL'|+1-|AM|)/2$. Site names apply only to this geometry.

The labels $x_-,x_D,x_+$ in the diagram are the log sizes
of the input mask set, the full transport tuple set and the output
mask set, respectively. The probe has $N_r$ rows.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\coordinate (A) at (0,0);
\coordinate (L) at (2.1,1.2);
\coordinate (M) at (6.2,1.2);
\coordinate (Z) at (11.3,0);
\draw[thick] (A)--node[above left]{$x_-$}(L)
 --node[above]{$x_D$}(M)--node[above right]{$x_+,\log N_r$}(Z);
\draw[dashed,linkred] (A)--(M);
\draw[thin] (A)--(Z);
\draw[dotted] (L)--(2.1,0) (M)--(6.2,0);
\draw[<->] (2.35,0)--node[right]{$t$}(2.35,1.2);
\foreach \X/\Name in {A/A,L/L',M/M,Z/Z}{
 \fill (\X) circle (1.5pt);
 \node[above=2pt] at (\X) {$\Name$};}
\foreach \x/\y/\n in {0/2.1/a_{\rm L},2.1/6.2/1,6.2/11.3/g}
 \draw[<->] (\x,-0.24)--node[below]{$\n$}(\y,-0.24);
\end{tikzpicture}

\small The dashed edge replaces the two edges through $L'$ for the
three-site width. Horizontal gaps are schematic.
\end{center}

\subsection{Arrays and the residue test}
Fix a list of $N_*$ positions with assigned labels and allow repetitions.
For $i$ a position and $a'=0,1,2$, write $S_{i,a'}$ for the probe
of that label with alternative $a'$. Let $m_-,m_+$ be the endpoint
mask label maps on the $\D$ transport indices. They have constant
positive fibre sizes by replication. Their componentwise versions
on $n$-tuples use the same notation. Let $x_-,x_+$ be $n$ times
the logarithms of the respective alphabet sizes and put
\[
 x_D=n\log\D,\quad v=n\log v_0,\quad \bp=n\log b_0,\qquad
 \pc=|AL'|x_-+x_D+|MZ|(x_++\log N_r).
\]
For any collection $Q_{i,a'}$ of $N_r$ by $N_c$ matrices the stack
has the following coefficient at the indicated indices,
\[
 \begin{aligned}
 &\mathsf S(Q)_{\alpha,x,(i,a',y,c'),(\delta',r')}\\
 &\quad=\mathbf1_{\{\alpha=m_-(x),\,\delta'=m_+(y)\}}
    \left(\prod_{j=1}^n R_{ij}(y_j,x_j)\right) Q_{i,a'}(r',c').
 \end{aligned}
\]
Here $R_{ij}$ denotes the composite transport at position $i$ in channel $j$, $x,y$ are transport tuples, $\alpha,\delta'$ are label tuples
and $r',c'$ are a probe row and column. The four grouped indices
belong in order to $A,L',M,Z$. The input mask labels are read at
$L'$ and copied to $A$, even when projection identifies masks.

Take $1\le l<N_*$ old positions with replacement labels, followed
by the distinguished one at $i_*=l+1$. Define $U$ using
$Q_{i,a'}=S_{i,0}-S_{i,a'}$ for $i\le l$, zero elsewhere.
Let $U^+$ include the next difference block as well. The spike
$C_{a'}$ has just the block $(i_*,0)$ with value $S_{i_*,a'}$.
Write $C=C_0$. These letters refer to entire tensors in the price
argument. For the simultaneous residue test one uses the two pairs
$(U,0)$ and $(C,C)$ of actual and ideal stacks. Let $Q'_{i,a'}$
be the corresponding ideal block. The test consists of one input
map at $A$ from a packet of dimension $b_0^n$ to an ambient space
of dimension $v_0^n$, and one output map at $Z$ from that space
and the probe row to the packet and a new row. Each map may depend
only on its local indices. For both pairs the error is the resulting
array minus the ideal stack tensored with the packet identity.
In particular the maps must agree for the two comparisons.

\subsection{A common price and a directional stack bound}\label{sec:prices-derived}
We use the existence theorem \texttt{prices} of OpenAI
\cite[\texttt{ABC/Cost/Main.lean}, lines 23--26]{Code} with
$K=\mathbb Q$. Source paths in this subsection are relative to
\texttt{lean/OAI/NumberTheory/}. In that theorem the quantifiers are
\[
  \exists\,\Phi\in\texttt{ColdPrice}(\mathbb Q)
  \quad \texttt{Menu}(\Phi)\ \wedge\ \texttt{Recovery}(\Phi).
\]
Fix this $\Phi$ once, before any list, prefix, replacement, tensor
power or distinguished position is chosen. We give the resulting
rules and check the change of parameters explicitly. For the earlier
specialization see \cite[Sections~50.7--50.9]{PM}.

\begin{enumerate}[label=\textup{(P\arabic*)},leftmargin=3.8em]
\item\label{p:stack} \emph{Rational price and stacks.}
A cold price is a plane price with trivial absolute value. Thus
$\Phi(0)=-\infty$, tensor products add prices and local restrictions
cannot increase price. In fact the kernel of such a restriction is
the product of its local matrix entries, each of trivial absolute
value at most one. A wire of size $d\ge1$ costs the distance between
its endpoints times $\log d$. If $m\ge1$ blocks can be distinguished
by their local indices at every site of a nonempty set containing
the layout, and each has price at least $b$, their sum has price
at least $b+w'\log m$ for $w'$ the width of that set, with equality
when all have price $b$. Indeed the direct sum formula at $w'>0$
is $w'\log\sum_j\exp(\Phi_j/w')$ for block prices $\Phi_j$, and
at $w'=0$ it is their maximum. See
\cite[\path{ExtendedRiemannHypothesis/Price/Defs.lean}, lines 37--76,
\texttt{Basic.lean}, lines 100 and 234, and \texttt{Sum.lean},
lines 119--123]{Code}.

Write $a_{\rm L}=\|A\|_2$, so $A=(-a_{\rm L},0)$ and
$R=1+a_{\rm L}+g$. The following calculation allows arbitrary
$a_{\rm L},g>0$. Let
\[
  F_{\rm flat}=a_{\rm L}x_-+x_D+gx_+,\qquad
  \mathbf q_{\rm st}=x_-(L'-A)+x_D(M-L')+x_+(Z-M).
\]
Every stack has price at most $\pc$. Suppose one block has invertible
transport and a probe of full column rank, and both mask maps have
constant positive fibre sizes. Then
\begin{equation}\label{eq:directional-stack}
 \begin{aligned}
 \Phi(\mathsf S(Q))
 &\ge \|\mathbf q_{\rm st}\|_2+|MZ|\log N_c\\
 &=\sqrt{F_{\rm flat}^{\,2}+t^2(x_--x_+)^2}+|MZ|\log N_c\\
 &\ge \pc-\big((|AL'|-a_{\rm L})x_-+(|MZ|-g)x_+
                         +|MZ|\log(N_r/N_c)\big).
 \end{aligned}
\end{equation}
This uses the supporting-line argument of OpenAI
\cite[Proposition~10.1 and Lemma~11.1, pp.~51--52 for the latter]{OA}
in every direction. The weaker reflection estimate in
\cite[\texttt{ABC/Cost/StackBoundSpec.lean}, lines 92--111,
and \texttt{StackBoundProof.lean}, line 224]{Code}
has twice the last loss. We derive the stronger estimate here.

For the upper bound take wires on $AL',L'M,MZ,MZ$ of sizes
$e^{x_-},e^{x_D},e^{x_+},N_r$, respectively. At $L'$ keep $x$
and require the first wire value to equal $m_-(x)$. At $M$ use
the matrix entry
\[
 \mathbf 1_{\{\delta'=m_+(y)\}}
 \left(\prod_{j=1}^n R_{ij}(y_j,x_j)\right) Q_{i,a'}(r',c')
\]
with incoming wire value $x$, outgoing wire values $\delta',r'$
and retained tuple $(i,a',y,c')$. This produces exactly the stack
and costs the sum of the four wire prices. The tag occurs only at
$M$.

For the lower bound project at $M$ to the indicated block. Its
transport matrix $E_{\rm tr}=\bigotimes_j R_{ij}$ has inverse
$\bigotimes_j R_{ij}^{-1}$. At $Z$ apply a left inverse of the
probe to its row alone. Such a left inverse is obtained by selecting
$N_c$ independent rows and multiplying by the inverse of that
square minor. The result is a wire of size $N_c$ on $MZ$ times
the carrier
\[
 W_{\rm tr}(\alpha,x,y,\delta')
   =\mathbf1_{\{\alpha=m_-(x),\,\delta'=m_+(y)\}}
        E_{\rm tr}(y,x).
\]
Thus it remains to bound the price of this nonzero carrier.

For a placement $\mathbf z=(z_0,z_1,z_2,z_3)$ of its four legs
write $f(\mathbf z)$ for this price and set
\[
 F(\mathbf z)=x_-\|z_1-z_0\|_2+x_D\|z_2-z_1\|_2+x_+\|z_3-z_2\|_2 .
\]
The preceding construction with the probe omitted gives $f\le F$
everywhere. For a unit vector $\mathbf e$ take the placement
$\mathbf z^0=(0,a_{\rm L}\mathbf e,(a_{\rm L}+1)\mathbf e,
(a_{\rm L}+1+g)\mathbf e)$. Number the elements of every input
fibre from $1$ to $\exp(x_D-x_-)$ and every output fibre from
$1$ to $\exp(x_D-x_+)$. At the second and third sites retain just
these numbers and send them by wires to the first and fourth,
respectively. Pairing each number with the mask already there
recovers $x$ and $y$ uniquely. This yields $E_{\rm tr}$ between
the outer sites, equivalent by an invertible local map to a wire of
size $e^{x_D}$. Hence
\[
 (a_{\rm L}+1+g)x_D
 \le f(\mathbf z^0)+a_{\rm L}(x_D-x_-)+g(x_D-x_+).
\]
This is $f(\mathbf z^0)\ge F_{\rm flat}=F(\mathbf z^0)$, giving equality.

Joint convexity of $f$ is
\cite[\path{ExtendedRiemannHypothesis/Price/Joint/Convex.lean},
\texttt{convexOn\_real}, lines 21--33]{Code}.
For $\mathbf z=(A,L',M,Z)$, $\mathbf h=\mathbf z-\mathbf z^0$
and $\tau>0$, write $\mathbf z^0$ as the convex combination of
$\mathbf z$ and $\mathbf z^0-\tau\mathbf h$ with respective weights
$\tau/(1+\tau)$ and $1/(1+\tau)$. It follows that
\[
 f(\mathbf z)\ge F(\mathbf z^0)+
     \frac{F(\mathbf z^0)-F(\mathbf z^0-\tau\mathbf h)}{\tau}.
\]
For $\ell>0$ and a vector $\mathbf v$, rationalizing the difference
gives
\[
 \frac{\ell-\|\ell\mathbf e-\tau\mathbf v\|_2}{\tau}
 =\frac{2\ell\,\mathbf e\cdot\mathbf v-\tau\|\mathbf v\|_2^2}
        {\ell+\|\ell\mathbf e-\tau\mathbf v\|_2}
 \ \longrightarrow\ \mathbf e\cdot\mathbf v .
\]
Apply this to the three edges with $\ell=a_{\rm L},1,g$ and
$\mathbf v=h_{j+1}-h_j$ for $j=0,1,2$. The constant terms cancel
$F(\mathbf z^0)$, giving $f(\mathbf z)\ge
\mathbf e\cdot\mathbf q_{\rm st}$. Taking the supremum over all
unit vectors proves \eqref{eq:directional-stack}. This argument
changes placements of the same carrier throughout. It requires no
invariance of $\Phi$ under rotations.

\item\label{p:menu} \emph{Placewise approximation.}
Let $X_0$ be an integral tensor of format size $d$ on sites of
width $w$, with entries at infinity of absolute value at most
$e^{10h}$, $h>0$. Fix $0<\epsilon\le1$ with
$16+8\log d\le\epsilon h$. For each place $v'$ of $\mathbb Q$
suppose there is a rational tensor $Y_{v'}$ in the same layout
such that
\[
 \Phi(Y_{v'})\le u_0,\qquad
 \max_x |X_0(x)-Y_{v'}(x)|_{v'}\le e^{f_{v'}} .
\]
Here $|\ell|_\ell=\ell^{-1}$ for primes $\ell$. If the real
family $(f_{v'})$ has finite support and
$\sum_{v'}f_{v'}\le-\epsilon h/2$, then
\[
 \Phi(X_0)\le u_0+300(w+1)/\epsilon.
\]
Indeed $16\le\epsilon h$ and $\log d\le\epsilon h/8$ separately,
and the integral entries have finite-place norms at most one.
Over $\mathbb Q$ all local weights are one, so finite support
and the displayed sum give precisely the lightness and mean
conditions in \texttt{Menu}. Apply
\cite[\texttt{ABC/HeightPrice/Spec.lean}, lines 24--33,
\path{Transcendence/Arith/Gauge/NF.lean}, lines 28--43,
and \path{Transcendence/Arith/Place/Defs.lean}, lines 171--186]{Code}.
There is no constraint on the number of distinct approximants.

\item\label{p:recovery} \emph{Recovery with one fixed focus.}
For $j\ge1$ and a spike $Q$ put
\[
 \mathsf M_j(Q)(d,z_1,\ldots,z_j)
      =Q(z_d)\prod_{b\ne d}U(z_b),\qquad 1\le d\le j,
\]
where each $z_b$ indexes one full stack and $d$ is held at $M$.
The focus is $\mathsf M_{m_*}(C)$ with two further indices at
$A,Z$ required to equal $d$ and zero off the equalities.
In general fix any integral focus $J$ of format size $d_J$ in a
fixed layout, a width budget $w_0$ and an integer $e_0\ge0$.
For all sufficiently large primes $p$, reduction
$\mathbb Z\to\mathbb F_p$ admits an upper price for these data by
\cite[\texttt{ABC/Cost/UpperDefs.lean}, lines 33--94]{Code}.
This is a predicate certifying upper costs. In the following rules
the same predicate is used throughout.

A certified bound can be increased. Zero has every upper cost.
Local restrictions preserve upper bounds, tensor products add
upper bounds, and a wire has upper cost distance times log size.
For an integral tensor $Y$ with $\Phi(Y)\le b$, the reduction
$\overline Y$ has upper cost $b$, even if $Y$ differs from the
focus. A sum of $m\ge1$ terms of upper cost $D_0$ in one layout
supported on a nonempty site set of width $w'$ has upper cost
$D_0+w'\log m$. These operations require no format bound.

For the midpoint rule, the same residue tensor must have two
placements of upper costs $u_1,u_2$. If its format size is at
most $p^{e_0}$ and the second placement is contained in a
nonempty site set of width $w'\le w_0$, its coordinatewise
midpoint placement has upper cost $(u_1+u_2+w'\log2)/2$.
In Section~\ref{sec:route} use the maps $(x,y)\mapsto(0,2y)$
and $(x,y)\mapsto(2x,0)$ in this order on the rectangle before
restoration. Its second placement lies on the segment of length
two, giving the additive cost $\log 2$ after division by two.

The reverse comparison applies to the focus. If $\overline J$
tensored with a wire of size $d\ge1$ on $A,Z$ has upper cost
$c'$, if all sites including $A,Z$ lie in a set of width
$w'\le w_0$, and if $d_Jd^2\le p^{e_0}$, then
\[
             \Phi(J)+R\log d\le c'+w'\log2+1 .
\]
This is the field \texttt{recover} of \texttt{UpperPrice.Recovers}.
In our application fix the list, focus, $w_0=\max(2,w)$ and
$e_0=1+2nsm_{\rm per}$, where $m_{\rm per}=s^2$,
before choosing $p$. The residue predicate may vary with the
focus and the prime. Within one test, reduction of all integral
upper bounds, every rectangle, both sums of errors and the final
comparison use this one predicate. The size checks below use only
the midpoint and final comparison budgets. In particular, changing
$a_{\rm L}$ or $g$ changes the containing width and the wire
lengths, with no effect on either format size. No simultaneous
reverse comparison for different foci enters the argument.

\item Let $m=m_*\ge2$, $\Phi(U)=u\in\mathbb R$, $\Phi(C)\ge c_0$
and $F_0\ge0$. Suppose that
\[
 \Phi(\mathsf M_j(C))\le ju+F_0\qquad(j=m-1,m).
\]
Use (P3) for the integral focus with its packet wire within the
specified budgets. If the two errors of a single test have upper
cost at most $E$ in this residue price, then
\begin{equation}\label{eq:activation-P4}
 \begin{aligned}
 c_0+w_3\log m+R\bp
 &\le F_0+2w\log2+1\\
 &\quad+\max\{u+R\log m+Rv,\ E+w\log(2m)\}.
 \end{aligned}
\end{equation}
\end{enumerate}

\subsection{The cost of a tag at three sites}
We prove (P4) from the preceding price results. The key coefficient
is the half-detour of
\cite[\texttt{Switch.lean}, \texttt{copy\_filter\_bound}, line~122]{Code}.
The estimate in \cite[Lemma~10.2]{OA} pays the full detour.
We include the sharpened argument because its factor of two affects
the gain in \eqref{eq:activation-P4}.

\begin{lemma}\label{lem:cap-tag}
Suppose two sites $a,b$ of a rational tensor $Y$ carry the same
label on its support, with alphabet size $m$. Let $Y'$ append that
label at a third site $c$. Then
\[
 \Phi(Y')\le\Phi(Y)+\frac{|ac|+|bc|-|ab|}{2}\log m .
\]
In particular, writing $\mathsf F_m$ for the focus above, one has
\begin{equation}\label{eq:focus-cold}
 \Phi(\mathsf F_m)\ge (m-1)u+c_0+w_3\log m .
\end{equation}
\end{lemma}

\begin{proof}
The zero tensor and the one-letter alphabet are immediate by local
restriction. Otherwise take $k$ copies and identify the words in the
alphabet with the integers $0,\ldots,N-1$, where $N=m^k$.
There is a set $J\subseteq\{0,\ldots,N-1\}$ with
$\log |J|=\log N-o(\log N)$ on which $j_1+j_3=2j_2$ forces
$j_1=j_2=j_3$. Here are the details of the sphere construction of
Behrend \cite[pp.~331--332]{Behrend}. For $N$ sufficiently large put
$q=\lfloor\sqrt{\log N}\rfloor$ and $r=\lfloor N^{1/q}/2\rfloor$.
Encode the vectors in $\{0,\ldots,r-1\}^q$ in base $2r$.
The encodings are below $(2r)^q\le N$. Choose a squared Euclidean
norm attained at least $r^q/(1+q(r-1)^2)$ times and take the
corresponding encodings. Addition of two such vectors has no carries.
A midpoint of two distinct vectors of that norm has strictly smaller
squared norm, giving the progression assertion. Finally
$r\ge N^{1/q}/4$ and
$\log(1+q(r-1)^2)\le\log(1+q)+2(\log N)/q$.
These estimates give the claimed logarithmic size.

Adjoin to $Y^{\otimes k}$ two wires of size $3N$, from $a$ and $b$
to $c$. Give the output a tentative word $y$ at $c$ and independent
indices $j_a,j_b,j_c\in J$ at the three sites. Retain all original
indices. On the support write $x$ for the common input word. At $a$
select wire index $x+j_a$ and at $b$ select $x+2j_b$. At $c$ select
the pair $(y+j_c,y+2j_c)$. These are local operations with indices
in $\{0,\ldots,3N-1\}$. The two wire equalities become
\[
 x-y=j_c-j_a=2(j_c-j_b).
\]
Thus $j_a+j_c=2j_b$, so all three new indices agree and $x=y$.
Conversely these equalities suffice. The resulting array is
$(Y')^{\otimes k}$ times the independent equality tensor on $J$
at $a,b,c$. Put $w_{abc}=(|ab|+|ac|+|bc|)/2$.
The three-site equality tensor has price $w_{abc}\log|J|$ by the
full direct sum rule applied to its singleton blocks. Additivity
and restriction give
\[
 k\Phi(Y')+w_{abc}\log|J|
 \le k\Phi(Y)+(|ac|+|bc|)\log(3N).
\]
Divide by $k$ and let $k$ tend to infinity. Since
$|ac|+|bc|-w_{abc}=(|ac|+|bc|-|ab|)/2$, this proves the first claim.

Apply the claim with $(a,b,c)=(A,M,L')$ to $\mathsf F_m$.
For every convex quadrilateral in cyclic order $A,L',M,Z$ the
two perimeter formulas give
\[
 2(w-w_3)=|AL'|+|L'M|-|AM|.
\]
The added cost is therefore at most $(w-w_3)\log m$.
Now each of the four sites can read the position. Fixing that position
gives one copy of $C$ and $m-1$ copies of $U$ up to local permutations
and fixed indices, which can be inserted and removed locally. Every
block therefore has price at least $(m-1)u+c_0$. The full direct sum
has price at least $(m-1)u+c_0+w\log m$. Subtracting the copying
cost proves \eqref{eq:focus-cold}. This is the specialization of
\cite[\texttt{Copy.lean}, \texttt{bonus\_insert}, line~37, and
\texttt{FocusLower.lean}, line~81]{Code}.
\end{proof}

\subsection{A sharp loss bound by copying the two masks}
The common-label estimate applies a second time to the stack itself.
The following bound keeps the two mask contributions separate.

\begin{proposition}\label{prop:stack-half}
In the setting of (P1), suppose at least one block has invertible
transport and a full-column-rank probe. Then
\begin{equation}\label{eq:stack-half}
 \begin{aligned}
 \Phi(\mathsf S(Q))\ge\pc
 &-\tfrac12\big((|AL'|-a_{\rm L})x_-+(|MZ|-g)x_+\big)\\
 &-|MZ|\log(N_r/N_c).
 \end{aligned}
\end{equation}
The coefficient $1/2$ on the mask loss cannot be decreased uniformly
over the balanced formats of (P1).
\end{proposition}

\begin{proof}
Project to this block and apply a left inverse to the probe as in
(P1). It remains to bound the price of the carrier $W_{\rm tr}$,
since the probe contributes $|MZ|\log N_c$. Let $\xi>\max(a_{\rm L},g)$
and take
\[
 A_\xi=(-\xi,t),\qquad Z_\xi=(1+\xi,t).
\]
On the support, $A$ reads $\alpha$ and $L'$ reads the same label
as $m_-(x)$. At $L'$ one can append it locally while retaining
$x$. Likewise $M$ can append $m_+(y)$, which equals the label
$\delta'$ at $Z$. Copy these labels to $A_\xi,Z_\xi$ from $A,L'$
and $M,Z$, respectively, by Lemma~\ref{lem:cap-tag}. The two costs
are bounded by
\[
 \frac{|AA_\xi|+\xi-|AL'|}{2}\,x_- ,
 \qquad
 \frac{|ZZ_\xi|+\xi-|MZ|}{2}\,x_+ .
\]
Delete the old copies at $A,Z$ and the redundant ones at $L',M$ by
contraction against ones. At fixed $x,y$ each deleted index has
exactly one possible value on the support, so no multiplicity
appears. This produces the same carrier on four collinear sites
$A_\xi,L',M,Z_\xi$ with consecutive gaps $\xi,1,\xi$.

The balanced-fibre argument of (P1) gives this new array price
at least $\xi x_-+x_D+\xi x_+$. Indeed, sending the input and output
fibre numbers to the new endpoints costs
$\xi(x_D-x_-)+\xi(x_D-x_+)$ and recovers a wire of price
$(2\xi+1)x_D$. Subtract the two copying costs to deduce
\[
 \Phi(W_{\rm tr})\ge x_D+
 \frac{|AL'|+\xi-|AA_\xi|}{2}\,x_-+
 \frac{|MZ|+\xi-|ZZ_\xi|}{2}\,x_+ .
\]
For fixed $d>0$ one has
\[
 \xi-\sqrt{(\xi-d)^2+t^2}
  = d-\frac{t^2}{\sqrt{(\xi-d)^2+t^2}+\xi-d}
  \longrightarrow d .
\]
Apply this with $d=a_{\rm L}$ and $d=g$. The left side of the
carrier bound is independent of $\xi$, so the limit gives
\[
 \Phi(W_{\rm tr})\ge
 x_D+\tfrac12(|AL'|+a_{\rm L})x_-+\tfrac12(|MZ|+g)x_+ .
\]
Adding the probe price yields \eqref{eq:stack-half}.

For sharpness take a single block with scalar probe $1$, identity
transport of size $d>1$ and both masks the identity. Then
$x_-=x_D=x_+=\log d$. The carrier is the four-site equality tensor,
of price $w\log d$ by the direct sum rule. The right side above
is precisely this number, since $2w=|AL'|+1+|MZ|+R$ and
$R=a_{\rm L}+1+g$. For $t>0$ the mask loss is strictly positive.
\end{proof}

\subsection{Partial direct sums for arbitrary planar sites}
OpenAI's common-label inequality for spectral spaces
\cite[Proposition~5.2, pp.~23--24, and Theorem~5.3]{OAEuclidean}
bounds the cost of copying by the increment in mean width. We derive
the planar case directly from the two-site construction of
Lemma~\ref{lem:cap-tag} and use it to treat blocks of unequal prices.
All maps in this argument have entries in $\{0,1\}$. Thus the argument
also works for a plane price over a nontrivially valued field when
local maps with entries of norm at most one preserve upper bounds,
as in \cite[\path{ExtendedRiemannHypothesis/Price/Defs.lean},
lines~37--76]{Code}.

\begin{corollary}\label{cor:polygon-direct}
Let $\mathcal V$ be any finite set of planar sites and let
$\mathcal D\subseteq\mathcal V$ contain at least two sites.
For a nonempty finite set $\mathcal E$ write $w_{\mathcal E}$ for
its width. Suppose $Y_1,\ldots,Y_r$ are nonzero tensors in a common
layout supported on $\mathcal V$, where $r\ge1$. At each site of
$\mathcal D$ assume the projections of their supports onto the
local index set are pairwise disjoint. Then
\[
 \Phi\!\left(\sum_{i=1}^rY_i\right)
 \ \ge\ w_{\mathcal D}\log
          \left(\sum_{i=1}^r e^{\Phi(Y_i)/w_{\mathcal D}}\right).
\]
\end{corollary}

\begin{proof}
At each site of $\mathcal D$ the local index determines the block on
the support. Thus the label can be appended by local maps. We first
show that, given copies of this label at a set $\mathcal E$ with at
least two sites, one can append a copy at any new point $z$ with cost
at most
\begin{equation}\label{eq:poly-increment}
 (w_{\mathcal E\cup\{z\}}-w_{\mathcal E})\log r .
\end{equation}
Auxiliary copies can always be removed by contracting their indices
against the all-ones vector. For each original entry on the support
only one choice of each auxiliary label survives.

If $z$ lies in the convex hull of $\mathcal E$, form it by successive
binary convex combinations of points in $\mathcal E$. Indeed one can
normalize the first $j$ positive coefficients of a convex combination
by their partial sum, then combine that point with the next one.
Each intermediate point lies on a segment with labelled endpoints
and costs zero by Lemma~\ref{lem:cap-tag}. If the hull is a segment
and $z$ is exterior, use its two endpoints in that lemma. The cost
is exactly the bound in \eqref{eq:poly-increment}, since the
perimeter counts the segment twice.

Now assume the hull is a polygon and $z$ is exterior. Orient the
boundary counterclockwise, omitting redundant collinear vertices.
The edges with $z$ strictly to their right form a chain
$v_0,\ldots,v_\ell$ with $\ell\ge1$. Indeed an old edge stays on the
boundary of the enlarged hull exactly when $z$ is in its closed left
half-plane. Each new edge must contain $z$, since an edge supported
on old points alone was already on the boundary. The two new edges
incident to $z$ meet the old hull in terminal points or segments,
so the discarded old edges are consecutive. Split the new edges at
their first contacts with the old hull if necessary. The chain is
replaced by the two segments from $v_0$ to $z$ and $z$ to $v_\ell$.

Set $q_\ell=v_\ell$. For $i=\ell-1,\ldots,1$ take the intersection
$q_i$ of the line through $v_{i-1},v_i$ with $[z,q_{i+1}]$.
To check this recursion, $q_{i+1}$ is on the ray from $v_i$ through
$v_{i+1}$ at or beyond $v_{i+1}$. It is strictly left of the
oriented line $v_{i-1}v_i$ by the strict left turn at $v_i$.
The point $z$ lies strictly to the right. The intersection is
therefore unique and interior to $[z,q_{i+1}]$. It lies strictly
right of $v_iv_{i+1}$ since $q_{i+1}$ is on that line and $z$ is
strictly right of it. On the line $v_{i-1}v_i$ this places $q_i$
strictly beyond $v_i$, proving the induction.

In this decreasing order copy the label from $v_i,q_{i+1}$ to $q_i$.
Finally put $q_0=z$ and copy from $v_0,q_1$ to $q_0$. If $\ell=1$
only this final copy is needed. By Lemma~\ref{lem:cap-tag} the total
cost is bounded by $\tfrac12\log r$ times
\[
 \begin{aligned}
 &\sum_{i=0}^{\ell-1}
  \big(|v_iq_i|+|q_iq_{i+1}|-|v_iq_{i+1}|\big)\\
 &\qquad= |v_0z|+|zv_\ell|-
                    \sum_{i=0}^{\ell-1}|v_iv_{i+1}|.
 \end{aligned}
\]
Here $|v_iq_{i+1}|=|v_iv_{i+1}|+|v_{i+1}q_{i+1}|$ and
$q_0,\ldots,q_\ell$ are in order on $[z,v_\ell]$.
The right side is the perimeter increment, proving
\eqref{eq:poly-increment}.

Suppose first every block price is at least $b$. Insert all sites
of $\mathcal V\setminus\mathcal D$ successively. The width increments
telescope to $w_{\mathcal V}-w_{\mathcal D}$. After all insertions
each block still has price at least $b$, since forgetting the added
indices recovers it locally.
The full direct sum rule gives
\[
 \Phi\!\left(\sum_iY_i\right)
 \ge b+w_{\mathcal V}\log r-(w_{\mathcal V}-w_{\mathcal D})\log r
 =b+w_{\mathcal D}\log r .
\]

Put $Y=\sum_iY_i$. For $k\ge1$ and integers $q_i\ge0$ with
$\sum_i q_i=k$, project $Y^{\otimes k}$ at one vertex of
$\mathcal D$ onto the words containing $q_i$ occurrences of $i$.
Every vertex of $\mathcal D$ can read the whole word. The retained
$k!/\prod_i q_i!$ blocks all have price $\sum_i q_i\Phi(Y_i)$.
Applying the preceding bound and exponentiating gives
\[
 \frac{k!}{\prod_i q_i!}
       \prod_i e^{q_i\Phi(Y_i)/w_{\mathcal D}}
 \le e^{k\Phi(Y)/w_{\mathcal D}} .
\]
Sum over the at most $(k+1)^r$ choices of multiplicities. By the
multinomial formula,
\[
 \left(\sum_i e^{\Phi(Y_i)/w_{\mathcal D}}\right)^k
 \le (k+1)^r e^{k\Phi(Y)/w_{\mathcal D}} .
\]
Take logarithms, divide by $k$, and let $k$ tend to infinity.
\end{proof}
\subsection{Activation with two marked bounds}
We allow different upper costs for a hit and a miss. This refines
the accounting in \cite[\texttt{FocusResult.lean},
\texttt{Focus.error}, \texttt{Focus.upper} and \texttt{activation}]{Code}.
In the present application the last factor is the probe row at $Z$.
Retaining this independent factor permits a local change of that row.

\begin{proposition}\label{prop:activation-split}
Let $m\ge2$ and use (P3) for $\mathsf F_m$ with the packet wire.
Assume $\Phi(U)=u\in\mathbb R$, $\Phi(C)\ge c_0$ and
$\Phi(\mathsf M_j(C))\le ju+\varphi_j$ for $j=m-1,m$.
Let $E_U,E_C$ bound the respective errors of the same test on $U,C$.
Define
\[
 \lambda_{\rm act}=u+\varphi_m+R\log m+Rv,\qquad
 \lambda_{\rm hit}=E_C,\qquad
 \lambda_{\rm miss}=E_U+\varphi_{m-1}.
\]
Then
\begin{equation}\label{eq:activation-split}
 \begin{aligned}
 c_0+w_3\log m+R\bp
 &\le 2w\log2+1\\
 &\quad+\max\{\lambda_{\rm act},\,
   \max(\lambda_{\rm hit},\lambda_{\rm miss})+w\log(2m)\}.
 \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
In the residue calculation use the same letters for reduced tensors.
Write $\mathsf I$ for the packet wire between $A,Z$. For a stack
index $z$ let $z[h]$ replace its final row $r'$ by $h$.
Let $f_\alpha$ and $G_{\delta'}$ be the input and output matrices.
With packet labels $\mu,\nu$ at $A,Z$, define the tested array
\[
 \mathsf J(Q)(z,\mu,\nu)=
 \sum_{\eta=1}^{v_0^n}\sum_{h=1}^{N_r}
 G_{\delta'}((\nu,r'),(\eta,h))\,
 f_\alpha(\eta,\mu)\,Q(z[h]).
\]
Thus the errors are $e_U=\mathsf J(U)$ and
$e_C=\mathsf J(C)-C\otimes\mathsf I$. This is the test of
\cite[\texttt{FocusSpec.lean}, lines~45--51]{Code}.

By reduction in (P3), $U$ and the two marked tensors have the
respective upper costs $u$ and $ju+\varphi_j$. Start with
$\mathsf M_m(C)$ and adjoin two independent wires from $A$ to $Z$,
of sizes $m$ and $v_0^n$. Keep the first wire as two equal tags $j$.
At its endpoints use $j$ to apply $f$ and $G$ to factor $j$, contracting
the second wire as in the displayed formula. The mark $d$ at $M$
is untouched. Neither endpoint uses $d$. This gives an actual array
$\mathsf Y$ with upper cost
\[
 mu+\varphi_m+R\log m+Rv=(m-1)u+\lambda_{\rm act}.
\]
Off the equality of the two endpoint tags both $\mathsf Y$ and
$\mathsf F_m\otimes\mathsf I$ vanish.

For fixed equal tags $j$ separate the following disjoint cases.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=3em]
\item If $d=j$, the difference
$\mathsf Y-\mathsf F_m\otimes\mathsf I$ is $e_C$ in factor $j$
times $U$ in the other $m-1$ factors. Insert the fixed tags $j$
at $A,M,Z$. This gives a tensor supported on this case with cost
at most $(m-1)u+\lambda_{\rm hit}$.
\item If $d\ne j$, the ideal output is zero. The actual array is
$e_U$ in factor $j$ times $\mathsf M_{m-1}(C)$ in the remaining
factors. For this fixed $j$ use the increasing bijection from
$\{1,\ldots,m-1\}$ to $\{1,\ldots,m\}\setminus\{j\}$
to place those factors. Apply the same bijection to the mark at
$M$, extending by zero at $d=j$. Insert the fixed endpoint tags.
All maps are local and this single tensor includes all $m-1$ misses
for the given $j$. Its cost is at most $(m-1)u+\lambda_{\rm miss}$.
\end{enumerate}
There are exactly $2m$ summands in this description of the difference.
Their common layout is supported on the four sites, so (P3) charges
$w\log(2m)$ above their maximum cost. Subtract the difference from
$\mathsf Y$ by a local sign change and a two-term sum, at extra cost
$w\log2$. Recover the rational focus, paying $w\log2+1$. Combining
with \eqref{eq:focus-cold} and cancelling $(m-1)u$ proves
\eqref{eq:activation-split}. Taking $\varphi_{m-1}=\varphi_m=F_0$
and $E_U=E_C=E$ gives (P4) since $F_0\ge0$.
\end{proof}

The rational price is fixed before varying the list or taking a
maximum over prefixes. Each invocation chooses the focus from the
integral data, then chooses a sufficiently large prime and a single
residue price for that focus. All the reductions and both tests in
that invocation use this same residue price. The comparison is
returned to the fixed rational price before any change of list.

\subsection{Activation by tensor powers}
The following refinement applies when the error bounds are uniform
after subtracting the cost of the packet wire. It uses only the
one-sided price operations of (P3). In particular it does not require
a rule for taking tensor roots in a residue price.

\begin{corollary}\label{cor:activation-powers}
Fix the rational data and the two marked bounds of
Proposition~\ref{prop:activation-split}. Suppose $w>0$ and choose
real constants $d_{\rm act},d_{\rm hit},d_{\rm miss}$ independent of
the residue prime. For each positive integer $k$, use (P3) for
$\mathsf F_m^{\otimes k}$ with its packet wire of size $b_0^{nk}$.
Assume the same single-copy test construction in that residue price
gives
\[
 \lambda_i-R\bp\le d_i
 \qquad(i={\rm act},{\rm hit},{\rm miss})
\]
at some sufficiently large prime for these budgets. The prime and
the kernels may depend on $k$. Then
\begin{equation}\label{eq:activation-powers}
 c_0+w_3\log m
 \le w\log\!\left(
     e^{d_{\rm act}/w}
       +m e^{d_{\rm hit}/w}
       +m e^{d_{\rm miss}/w}\right).
\end{equation}
\end{corollary}

\begin{proof}
Write $L_{\rm base}=(m-1)u+R\bp$ locally in this proof. The decomposition in
Proposition~\ref{prop:activation-split} writes the reduced ideal output
as the sum of one actual array, $m$ negative hit arrays and $m$
negative miss arrays. Their respective costs are at most $L_{\rm base}+d_i$.
Expand the $k$-fold tensor power by distributivity. For nonnegative
integers $a,b,c$ with $a+b+c=k$, the number of terms with these
counts of the three kinds is
\[
 N_{abc}=\frac{k!}{a!b!c!}\,m^{b+c}.
\]
Every such term has cost at most
$kL_{\rm base}+a d_{\rm act}+b d_{\rm hit}+c d_{\rm miss}$. The sum of those terms
adds $w\log N_{abc}$, since all factors use the same four sites.
Write $S_{\rm sum}$ for the positive quantity inside the logarithm in
\eqref{eq:activation-powers}. The multinomial expansion over the real
numbers gives
\[
 N_{abc}
 \exp\!\left(\frac{a d_{\rm act}+b d_{\rm hit}+c d_{\rm miss}}{w}\right)
 \le S_{\rm sum}^k .
\]
Thus each group costs at most $kL_{\rm base}+kw\log S_{\rm sum}$.
There are at most $(k+1)^2$ groups. Summing them adds at most
$2w\log(k+1)$. The resulting tensor is the reduction of
$\mathsf F_m^{\otimes k}$ times a single wire of size $b_0^{nk}$
after local reindexing of the packet words. Recover once. By
additivity in the rational price and \eqref{eq:focus-cold},
\[
 k(L_{\rm base}+c_0+w_3\log m)
 \le kL_{\rm base}+kw\log S_{\rm sum}+2w\log(k+1)+w\log2+1 .
\]
Cancel $kL_{\rm base}$ at this prime before taking any limit. The remaining
quantities are independent of the prime. Division by $k$ and passage
to the limit give \eqref{eq:activation-powers}.
\end{proof}

For the formats in Section~\ref{sec:route}, let $d_X$ be the product
of all index sizes of a single stack. Fix $k$ before choosing the
prime. With $m_{\rm per}=s^2$ take width budget $\max(2,w)$
and size exponent $D_k=1+2kns m_{\rm per}$. Choose
\[
 p>\max\{(m^3d_X^m)^k,\,(\NN\D^{2n})^k\}
\]
above the recovery and local thresholds. The inequalities
$b_0\le v_0\le p^{s m_{\rm per}}$ imply
\[
 (m^3d_X^m)^k b_0^{2nk}\le p^{D_k},\qquad
 \big(\NN\D^{2n}(b_0v_0)^h\big)^k\le p^{D_k}
 \quad(0\le h\le n).
\]
Hence the powered focus and every single rectangle fit. Reduction
of the two single-copy marked tensors is available even when
recovery is reserved for the powered focus. For example, any uniform
estimates $R(v-\bp)\le D_v$ and
$E_U,E_C\le\pc+R\bp-D_e$ in that argument permit
\[
 \begin{aligned}
 d_{\rm act}&=u+\varphi_m+R\log m+D_v,\\
 d_{\rm hit}&=\pc-D_e,&
 d_{\rm miss}&=\pc-D_e+\varphi_{m-1}.
 \end{aligned}
\]
In particular \eqref{eq:activation-powers} costs at most
\[
 w\log2+
 \max\{d_{\rm act},\,\max(d_{\rm hit},d_{\rm miss})+w\log(2m)\}.
\]
This follows by bounding the two contributions to $S_{\rm sum}$ by their
larger one and multiplying by two. Relative to applying
\eqref{eq:activation-split} with the same uniform upper bounds, the
display saves at least $w\log2+1$. The unpowered argument suffices
for the numerical estimate below.

\subsection{From a jet certificate to the common decoder}
For the label at $i_*$ take the certificate $\mathcal C$ of
Theorem~\ref{thm:bezout}. For each label its product with
$S_{i,0}-S_{i,a'}$ vanishes on jets through weight $\rho T\Pi$.
Its product with $S_{i_*,0}$ is the identity to that order at
the target. Apply Theorem~\ref{thm:adaptive-polar} to each
entry. Since polarization is linear and fixes constants, these
identities persist at the translated centres. The rows for a fixed
output mask tuple are obtained by substituting the central
coordinates $\vartheta$ from \eqref{eq:periodic-center} and
multiplying by the packet test monomials, as in
\eqref{eq:periodic-budget}. Lemma~\ref{lem:revised-volume}
checks the two required cutoffs for the rebuilt sections.
Specifically, for matrices $P_j$ equal to the sections at those
centres except for at most $n/b_*$ indices, the output map
$D_{\rm dec,\delta'}$ annihilates
$(\bigotimes_jP_j)\otimes(S_{i,0}-S_{i,a'})$.
At the distinguished first probe it gives
$(\bigotimes_j\pi P_j)\otimes I_{N_c}$.
Postcompose the column index with $S_{i_*,0}$ to recover a row
index at $Z$. With $D_{\delta'}=(I_{b_0^n}\otimes S_{i_*,0})
D_{\rm dec,\delta'}$ this says
\[
 D_{\delta'}\big((\bigotimes_jP_j)\otimes Q_{i,a'}\big)
   =(\bigotimes_j\pi P_j)\otimes Q'_{i,a'}
\]
for the two pairs of stacks. Neither output map varies with the
old position, the alternative or the pattern.

\section{Two ranks for each retained error term}\label{sec:ranks}
Recall the block notation of Section~\ref{sec:cut}.
Write \(F_j=G_j+C_j+I_j\) for transported input, proper output
and the common and individual parts of their difference.
Write \(\pi\) for packet projection, \(R_{ij}\) for the composite
transport of channel \(j\) at position \(i\), and \(F^-\) for
the input sections. Thus \(F_j\) is the input section times the
corresponding scalar entry of \(R_{ij}\). For the common step \(\ell\)
write \(E_\ell\) for its discrepancy matrix and \(U_\ell\) for
its integral transport. Superscript \([b_0]\) means tensoring
with the identity of size \(b_0\). Use the truncated sum \(Q\)
of Theorem~\ref{thm:b} at
\[
 d=\lfloor\theta n/\bb\rfloor,\qquad e=\lfloor(1-\theta)n/\bb\rfloor .
\]
In \(Q\) at most \(d+e\le n/\bb\) channels are arbitrary. Every
positive-error term in \(Q\) is annihilated by the decoder, since
\(\pi C_j=\pi I_j=0\) blockwise, in the sense of applying \(\pi\)
to the output of each block. For the empty term the decoder gives
the ideal output, namely zero on the prefix and the packet identity
times the spike on the distinguished block. Here the unchanged
\(G_j\) blocks are scalar multiples of the proper sections. Scalars
are taken outside by multilinearity, including zero scalars. This is
the robust decoding identity in \cite[Section 50.9, Step 4]{PM}.

Expand \(C_j\) on each surviving position as in the discrepancy identity in Section~\ref{sec:cut}.
A pattern now consists of inactive factors \(F_j\), specific common
steps and individual factors. Let \(h\) be the number of active
factors, \(i_0\) the number of individual ones, and put
\[
 D_c=\sum_{\text{common occurrences}} l_\ell,\qquad
 D_i=i_0\kappa B,\qquad D'=D_c+D_i,\quad
 U=\mathbf1_{\{i_0>0\}}\log\NN .
\]
For this paragraph \(U\) denotes a scalar, separate from the common
transport matrix. At each inactive factor retain only the scalar
\(R_{ij}(y_j,x_j)\) in the tensor for the rectangle. Its section
will be supplied at the input site in Section~\ref{sec:route}.
The rectangle has packet indices of sizes \(b_0^h,v_0^h\), all
transport columns \(x\), all transport rows \(y\) and one position \(i\).
Write \(x_D=n\log\D\).

\begin{lemma}\label{lem:cuts}
For any nonzero such pattern the logarithms of its two matrix ranks
are at most
\[
 h_{\rm hor}=x_D+h\log b_0-D'+U,\qquad
 h_{\rm ver}=1.57s^2D'+U .
\]
\end{lemma}
\begin{proof}
For the horizontal cut put the input packet and \(x\) against
\((i,y)\) and the output packet. A common step factors on the
right through \(E_\ell(U_{\ell-1}\cdots U_1)^{[b_0]}\),
independent of \(i\). Its input row space is fixed and has
dimension at most \(\D b_0 e^{-l_\ell}\).
An individual factor at a fixed position has rank at most
\(\D b_0e^{-\kappa B}\). Each inactive scalar matrix uses
an input space of dimension \(\D\). Taking the product yields the
claimed bound before adding \(U\). With only common errors use
the fixed input spans and the full inactive input spaces for all
positions simultaneously. Otherwise sum the ranks over the positions
once. This accounts for exactly \(U\).

For the vertical cut put the input and output packets against
\((x,i,y)\). Every block of a common step, even after composing
with the other matrices, belongs to the span of its endpoint sections.
Indeed its original block is a scalar times their difference, and
composition on transport indices only forms scalar linear combinations.
The dimension of this span is at most \(\exp(1.57s^2 l_\ell)\),
uniformly in the position. For an individual factor at fixed \(i\)
the two endpoints have at most \(2K_+\) section values in total.
The logarithm of that number is at most \(1.57s^2\kappa B\), since
\(\log2+0.76s^2A_1+\kappa B+6<1.57s^2\kappa B\).
The same bound continues to hold after composition on the right.
Inactive channels contribute only scalars. Taking the product of
the spans and summing over positions only when needed proves the
second bound for the very same tensor.
\end{proof}

\section{Restoring the packet and summing the errors}\label{sec:route}
Take the four sites \(A=(-a_{\rm L},0)\), \(L'=(0,t)\), \(M=(1,t)\),
\(Z=(1+g,0)\). Write \(w,w_3\) for the semiperimeters for the
four sites and for \(A,M,Z\), respectively. Use
\(v=n\log v_0,\ \bp=n\log b_0\) and let \(x_-,x_+\)
be \(n\) times the log sizes of the two endpoint label sets.
The stack benchmark is
\[
 \pc=|AL'|x_-+x_D+|MZ|(x_++\log N_r).
\]
We use the rank-to-price argument of
\cite[Cost/TailRectangle.lean]{Code}. For the two packet indices
at \((0,0),(1,0)\) and the transport indices at \(L',M\),
the rectangle is the midpoint of its doubled horizontal and vertical
projections. The latter placements cost at most \(2h_{\rm hor}\)
and \(2t h_{\rm ver}\) by rank factorization through wires.
The horizontal projection has width two, so the midpoint costs at most
\[
 h_{\rm hor}+t h_{\rm ver}+\log2 .
\]
The recovery size condition holds for every pattern. Fix all
characteristic-zero data, the list and the focus tensor first.
If \(m_{\rm per}=s^2\), take the size exponent
\(1+2nsm_{\rm per}\) and width budget \(\max(2,w)\).
By Lemma~\ref{lem:revised-volume}, \(b_0\le v_0\le p^{s m_{\rm per}}\).
The rectangle has size \(\NN\D^{2n}(b_0v_0)^h\), hence it fits
for all sufficiently large \(p\). The same holds for the fixed
focus tensor times the packet wire of size \(b_0^n\). Thus one
recovery price works for all terms. Zero tensors have arbitrary
upper cost.

\subsection{Inactive factors}
Move the active packet indices to \(A,Z\) by wires of total cost
\(a_{\rm L}h\log b_0+gh\log v_0\). At the input site the mask index
\(\alpha\) is already present. On each inactive channel form
\(F^-(\alpha_j)\) there as a local matrix on its packet input and
send the resulting ambient index directly to \(Z\) on a wire of
cost \(R\log v_0\). The mask wire \(AL'\) enforces
\(\alpha=m_-(x)\). Hence the scalar left inside the rectangle
times this section gives exactly the missing block of \(F_j\).
At \(Z\) put all ambient indices in their original order before
applying the same decoder. This uses no knowledge of the varying
position at \(A\) or at \(Z\). The other two wires on \(MZ\) enforce
the output mask and transport the probe row as in
\cite[Section 50.9, Step 4]{PM}. Together with \(AL'\) they cost
\(\pc-x_D\). The probe block itself is selected at \(M\).
Both tests therefore have the same local kernels in the definition
of \texttt{HasTest} in \cite[Cost/FocusSpec.lean]{Code}. The
pattern-dependent constructions certify the costs of their error
tensors after restriction to a common layout.

Adding the \(h\log b_0\) in the horizontal rank, the packet cost is
\[
 h((1+a_{\rm L})\log b_0+g\log v_0)+(n-h)R\log v_0\le Rv.
\]
Consequently each restored summand costs at most
\begin{equation}\label{eq:sum}
 \pc+R\bp+R(v-\bp)+\log2-0.5D'+(1+t)U .
\end{equation}
Here \(1-1.57s^2t>0.5\). Integer coefficients are absorbed by
a scalar local restriction, including when they vanish modulo \(p\).

\subsection{Paying for the list only when it occurs}
Set $G_*=\gamma_{\rm tr}\chi/\lambda_{\rm R}$, so
$g=G_*\Lambda$. First suppose $i_0=0$. Theorem~\ref{thm:b}
forces more than $\theta n/\bb$ common errors. By
Section~\ref{sec:savings},
\[
 \tfrac12D'>
 \frac{\theta}{2\gamma_{\rm tr}}\frac{nB}{\Lambda}
 >(E_*+V_*+1)\Delta .
\]
For the last inequality, multiply by $2\gamma_{\rm tr}\Lambda/(nB)$.
It suffices that
\[
 2\gamma_{\rm tr}\tau_{\rm tr}^2(E_*+V_*+1)b_*/s^2<\theta.
\]
In I use $b_*/s^2<0.0055$, which makes the left side less than
$0.112$. In II use $b_*/s^2<10^{-30}$, giving less than $10^{-22}$.
When $i_0>0$, it exceeds $(1-\theta)n/\bb$, even for a mixed
pattern. Since $\log\NN\le(\mu+0.02)nB$,
\[
 \begin{aligned}
 \tfrac12 D'-(1+t)U
 &>\big[\tfrac12(1-\theta)\chi-(1+t)(\mu+0.02)\big]nB\\
 &>0.1nB>(E_*+V_*+1)\Delta .
 \end{aligned}
\]
The bracket exceeds $0.2$ by substitution of the two rows and
$t\le s^{-2}$. The last inequality uses
$E_*+V_*+1<4\cdot10^6$, $s\ge10^5$ and $\Delta\le nB/s^4$.
No division by an entry or by a binomial coefficient occurs.

There are at most $(s^3+4)^n$ patterns by the number of levels.
By (P3) summing the restored arrays adds at most
$wn\log(s^3+4)\le 4(g+3)n\log s<0.001\Delta$. Indeed
$\Delta=\tau_{\rm tr}^2 c_B n\Lambda s^2\log s$ and
$4(G_*+3/s^3)<0.001\tau_{\rm tr}^2 c_Bs^2$ by evaluation at
each lower endpoint. Also
\begin{equation}\label{eq:volume-charge}
 R(v-\bp)\le (G_*\Lambda+2)c_vns^2\log s<V_*\Delta .
\end{equation}
After cancellation the sufficient inequalities in I and II are
$(G_*+2/s^3)c_v<V_*\tau_{\rm tr}^2 c_B$. The ratios of the
two sides are below $0.995$ in both cases by direct substitution.
Since $\log2<0.001\Delta$, \eqref{eq:sum} now gives an upper
bound for each of the complete error tensors,
\begin{equation}\label{eq:error}
 \operatorname{err}=\pc+R\bp-E_*\Delta .
\end{equation}
The sum uses a single residue price and a single layout.

\subsection{The common test}
The two maps of the test must be the same for all retained patterns. Use
\[
 f_\alpha=\bigotimes_j F^-(\alpha_j),\qquad
 D_{\delta'}=(1_{b_0^n}\otimes S_{i_*,0})D_{\rm dec,\delta'}
\]
for the fixed distinguished position \(i_*\).
Let \(Q_{i,a'}\) denote the probe block at position \(i\) and
alternative \(a'\), and \(Q'_{i,a'}\) its ideal output, zero for a
difference and equal to the probe block for the first spike.
On matching masks the sum of the restricted terms is precisely
\[
 \Big(\prod_jR_{ij}(y_j,x_j)\Big)
 \left[D_{\delta'}(f_\alpha\otimes Q_{i,a'})
        -1_{b_0^n}\otimes Q'_{i,a'}\right].
\]
The first term comes from \(\bigotimes F_j\), the second from
the truncated \(Q\) of Theorem~\ref{thm:b} by the vanishing of all its
positive-error terms. On unmatched masks the sum vanishes. Thus
the two kernels are fixed for the entire test, even though the
restrictions proving the separate cost estimates depend on the pattern.

\section{Activation and the height estimate}\label{sec:end}
The balanced lists are the uniform input indices and the rounded
output labels. Each integral transport block is invertible over
$\mathbb Q$. Decoding at a distinguished label with no arbitrary
channels gives a left inverse of its first probe modulo $p$.
Indeed if a nonzero column vector were killed, tensoring it with
any nonzero packet column would contradict the decoded identity.
A nonzero maximal minor modulo $p$ remains nonzero over $\mathbb Q$.
This applies with any selected label, and the disjoint row supports
give the same rank for the difference with a distinct alternative.
Repeated labels cause no loss. Thus (P1) gives the upper bound
$\pc$ and Proposition~\ref{prop:stack-half} applies at every
nonempty prefix and first spike.

Write $d_*=(u_{\rm L}+\lambda_{\rm R})/4+0.001$. The price is at least
$\pc-d_*\Delta$. Indeed $x_-\le nB$ and
$x_+\le\lambda_{\rm R}ngB$. Rationalizing the two excess
distances in \eqref{eq:stack-half} bounds the loss by
\[
 \frac{t^2}{4a_{\rm L}}nB+
 \frac{t^2}{4g}\lambda_{\rm R}ngB+(g+1)n\le d_*\Delta.
\]
Here $\log(N_r/N_c)\le13k\log k<n$, and
$G_*+s^{-3}<0.001\tau_{\rm tr}^2c_Bs^2\log s$ as above.
For $\ell>0$ the excess in a sloping edge is
$t^2/(\sqrt{\ell^2+t^2}+\ell)$. Thus
\begin{align}
 w-R&\le (u_{\rm L}/4+0.00001)t^2,\label{eq:width-full}\\
 w_3-R&\ge \left(\frac{u_{\rm L}}{4(u_{\rm L}+1)}-0.00001\right)t^2 .
 \label{eq:width-three}
\end{align}
For the first bound use half the sum of the excesses at
$a_{\rm L}$ and $g$, and $g>10^6$. For the second retain just
half the excess at $\ell=1+a_{\rm L}$. Its coefficient is at
least $1/(4\ell+t^2/\ell)\ge1/(4\ell)-t^2/(16\ell^3)$.
Here $t^2\le s^{-4}$ and $\ell>1$.

\subsection{Checking marking and recovery}
In the notation of \cite[Section 50.9, Steps 2--3]{PM} take
\[
 \begin{aligned}
 I_0&=nB+\log\NN+\log s+\lambda_{\rm R}ngB,\\
 Y_0&=s(16+8(\log m_*+m_*(I_0+2n))),\qquad F_0=1+300s(w+1).
 \end{aligned}
\]

The inequalities \(B\le s^{34},\ g+4\le s^{14}\) follow from
\(\Lambda\le s^4\) and \eqref{eq:revised-design}. Thus
\(\log m_*\le(\mu+0.01)nB\le 120000nB\le\log X\) and
\(I_0+2n\le2ns^{85}\le X\). It follows that \(Y_0\le X^4\) and
\(1+64m_*s\le X^5\). In particular
\[
 \begin{aligned}
 Y_0(1+\log N_r+\log N_c+\log\D)&\le4X^4 H^3\le TX^{995},\\
 (1+64m_*s)TX^{995}&\le TH .
 \end{aligned}
\]
The first bound uses \(T\ge H^3\), the second uses \(H=X^{1000}\).
For clarity, the prime count of \cite[Section~50.8]{PM} follows
as follows. Put $N=\lfloor H^{100}/2\rfloor$. The largest term
in the sum $4^N$ is $\binom{2N}N\ge4^N/(2N+1)$. The exponent of
a prime $l$ in this binomial coefficient is the sum over $j\ge1$
of $\lfloor2N/l^j\rfloor-2\lfloor N/l^j\rfloor\in\{0,1\}$,
so its contribution to the logarithm is at most $\log(2N)$.
The interval $[H^{50},H^{100}]$ therefore contains at least
\[
 \frac{N\log4-\log(2N+1)}{\log(2N)}-H^{50}
 \ \ge\ H^{90}
\]
primes, since the numerator exceeds $H^{100}/3$ and
$300\log H\le H^9$. This exceeds $(1+600(w+1)m_*)10TH$
as $m_*\le X$, $w\le g+3\le s^{14}$, $T\le H^5$.

Each old entry has log absolute value at most \(4TX^{995}\)
when nonzero. The distinguished transport contributes at most
\(\zeta TH/4\) in log size, and the first probe saves \(\zeta TH\)
against the three coprime divisors. These are the entry and
separation hypotheses of marking. The prime for residue recovery is
chosen after fixing this integral data, as in Section~\ref{sec:route}.

\subsection{Marking at every place}
Use the notation of Section~\ref{sec:price-laws}, $h=TH$ and
$u=\Phi(U)$. Assume for contradiction $\Phi(U^+)\le u+1/m_*$.
For $1\le j\le m_*$ the tensor $\mathsf M_j(C-C_{a'})$ is a
local restriction of $(U^+)^{\otimes j}$ at $M$. In the factor
selected by $d$ retain the difference with tag $a'$ at $(i_*,0)$
and put tag zero elsewhere. In every other factor retain the old
positions and put tag zero beyond them. A difference with tag zero
vanishes. This is a single linear operation on the indices at $M$
since $d$ is generated there. By (P1) the price is at most
$j\Phi(U^+)$.

Let $d_X$ be the format size of a stack and put
$L_0=\log N_r+\log N_c+\log\D$. Counting the grouped indices gives
\[
 \log d_X=x_-+x_++2x_D+\log\NN+\log3+\log N_c+\log N_r
 \le I_0+2nL_0.
\]
The inequalities above imply
\[
 16+8\log(jd_X^j)\le (Y_0/s)(1+L_0)\le \zeta h,\qquad
 4jTX^{995}\le \zeta h/4.
\]
The last inequality uses $64m_*s\,TX^{995}\le h$.
Let $M_0>0$ be the maximum absolute entry of $S_{i_*,0}$.
Write $D_{\rm div}$ for the product of the three divisors $D_i$
in the proof of Theorem~\ref{thm:bezout}. For the tensor
$\mathsf M_j(C)$ use the bounds
\[
 f_\infty=\log M_0+\zeta h/2,\qquad
 f_\ell=-v_\ell(D_{\rm div})\log\ell .
\]
Their sum is at most $-\zeta h/2$ by the saving. At infinity use
$a'=0$. The error has log magnitude at most $f_\infty$ since the
distinguished transport costs at most $\zeta h/4$ and the old
factors together cost at most the same amount. At each prime
dividing the product use the alternative corresponding to the
unique divisor it divides. The error is $\mathsf M_j(C_{a'})$,
entrywise divisible by that divisor. At all remaining primes
use any alternative, by integrality. The marked tensor itself
has log maximum entry at most $3h+\zeta h/2<10h$ and is nonzero
as $U$ and $C$ are nonzero. Thus (P2) gives
\[
 \Phi(\mathsf M_j(C))\le j\Phi(U^+)+300s(w+1)\le ju+F_0 .
\]
The distinguished position and all integral data are fixed.
The focus has size $m_*^3 d_X^{m_*}$. Take the common prime in
(P3) larger than this integer, $\NN\D^{2n}$ and all local
thresholds. Since $b_0\le v_0\le p^{sm_{\rm per}}$, adjoining
the packet wire multiplies the focus size by at most
$p^{2nsm_{\rm per}}$. This gives the size requirement of (P4)
at the same prime as the rectangle computation.

\subsection{The contradiction}
Apply (P4) with $c_0=\pc-d_*\Delta$ and $E=\operatorname{err}$.
Subtract $\pc+R\bp+R\log m_*$ from \eqref{eq:activation-P4}.
We obtain
\[
\begin{aligned}
 (w_3-R)\log m_*-d_*\Delta
 &\le F_0+2w\log2+1\\
 &\quad+\max\left\{\begin{array}{l}
 u-\pc+R(v-\bp),\\
 -E_*\Delta+(w-R)\log m_*+w\log2 .
 \end{array}\right.
\end{aligned}
\]
The left side divided by $\Delta$ is at least
\[
 \mu\left(\frac{u_{\rm L}}{4(u_{\rm L}+1)}-0.00001\right)-d_*
 > V_*+0.02 .
\]
These lower bounds are $6.74828$ and $14488.83256$ in the two regimes.
The first branch is at most $V_*\Delta$ by (P1) and
\eqref{eq:volume-charge}. The second is less than
$-\Delta+w\log2$ since
$(u_{\rm L}/4+0.00001)(\mu+0.01)+1<E_*$.
Finally $F_0+3w\log2+1<0.01\Delta$, using $w\le g+3$ and
$310(G_*+4/s^3)<0.01\tau_{\rm tr}^2c_Bs$ at both lower
endpoints. This contradiction proves $\Phi(U^+)>u+1/m_*$.

We now prove the replacement step in the fixed price, following
\cite[Section~50.9, Step~5, p.~211]{PM}.
Write $\mathsf L$ for the primes in $[H^{50},H^{100}]$,
$P_{\mathsf L}=\prod_{\ell\in\mathsf L}\ell$ and
$b_*'=\lfloor600(w+1)m_*\rfloor+1$. For each such prime replace
the distinguished position by its primitive lift, using the
congruent transport. The resulting tensor $V_\ell$ satisfies
$V_\ell\equiv U^+\pmod\ell$ by the entry formula for $\mathsf S$.
Suppose all these tensors have price at most
$\Phi(U^+)-1/(2m_*)$. Apply (P2) to $(U^+)^{\otimes b_*'}$
with parameter $b_*'h$ and $\epsilon=1$. Indeed
$16+8b_*'\log d_X\le b_*'h$ by the preceding format calculation.
The log entry bound is at most $4b_*'h$.
At infinity use zero with
$f_\infty=\log P_{\mathsf L}-b_*'h$,
which suffices since
$\log P_{\mathsf L}\ge|\mathsf L|/2\ge5b_*'h$.
At $\ell\in\mathsf L$ use $V_\ell^{\otimes b_*'}$ with
$f_\ell=-\log\ell$. At the other finite places use zero and
$f_\ell=0$. The bounds sum to $-b_*'h$. Additivity now gives
\[
 b_*'\Phi(U^+)\le b_*'\Phi(U^+)-b_*'/(2m_*)+300(w+1),
\]
which would imply $b_*'\le600(w+1)m_*$, contrary to the
strict floor choice. Some replacement therefore
retains a gain greater than $1/(2m_*)$ over $\Phi(U)$.

Maximize over replacement prefixes of length \(j\)
in the same layout and call the resulting price \(M_j\). Completion
of a prefix does not change any of its entries. The replacement
pool is finite and nonempty. For each $j<N_*$ take a maximizing
prefix, add the distinguished label, then make the replacement
just proved. This gives $M_{j+1}>M_j+1/(2m_*)$. The two
endpoints satisfy $M_1\ge\pc-d_*\Delta$ and $M_{N_*}\le\pc$
by Proposition~\ref{prop:stack-half} and (P1), respectively. Summing the strict inequalities gives
\[
 d_*\Delta\ge M_{\NN}-M_1>(\NN-1)/(2m_*)>d_*\Delta.
\]
Indeed for \(y=nB\ge10^5\) we have \(\NN-1\ge e^{(\mu+0.01)y}/2\),
\(m_*\le2e^{\mu y}\) and \(e^{0.01y}>120000y\), while \(\Delta\le y\) and \(d_*<15000\). The exponential estimate holds already at \(10^5\) by the fifth Taylor term, and the ratio to \(y\) increases thereafter.

\subsection{Conversion to tower notation}
The contradiction excludes \eqref{eq:rev-contradiction}.
By $H=\log c$ and $1/\log2<2$,
\[
 \log_2\log_2 c=\log_2 H-\log_2\log2
 <240000000nB+1\le240000001nB .
\]
Since $k<2e^{\mathcal A}$ and $\lceil\log k\rceil\le2\mathcal A$,
\[
 \log(240000001nB)<\mathcal A+100+35\log\mathcal A
 <1.005\mathcal A<1.45(\log2)\mathcal A.
\]
Here $B\le s^{34}$, $\mathcal A\ge\max(s,10^6)$ and
$(100+35\log x)/x$ decreases on $[10^6,\infty)$.
Thus $c<T_3(1.45\mathcal A)$, where
$1.45\mathcal A=1.45c_A38^2s^{10}L^2\log s$.
This proves the rowwise claim. Minimization is over the rows
under the common hypotheses. For $\delta\downarrow0$ we have
$\log s=2r/\delta+1.53-\beta+o(1)$ and $K(s)$ is eventually constant.
The logarithm of $L^2\log s$ contributes
$3\log_2(1/\delta)+O(1)$ in base two. The smallest available $r$
determines the leading term.

This proves the symbolic estimate of Theorem~\ref{thm:rev-trans}.
The following calculations finish its numerical assertion.

\section{Numerical consequences and scope}
The following are upper roundings of the fourth argument,
with the inputs for each column as specified above.
The comparison column uses only the rows $\mathrm A,\mathrm B$
at prefactor $2\,952\,768\,000\,000$ in place of $K(s)$.
It is a weaker consequence of the same estimate, since that prefactor
dominates both values of $K(s)$. The Earlier column uses the
minimum over the six rows at the two earlier prefactors specified
below. The last three columns use $K(s)$ with the indicated local inputs.
\[
\begin{array}{c|rr|rrr}
 \delta &\text{Comparison}&\text{Earlier}&\mathrm{A,B}&\mathrm{E,F}
 &\mathrm{G}_{16},\mathrm{H}_{16}\\ \hline
 1/4&219&212&201&201&201\\
 25/186&309&302&291&291&291\\
 1/12&478&471&460&460&460\\
 1/31&1178&1170&1160&1160&1160\\
 1/42&1581&1573&1561&1561&1561\\
 1/100&3707&3699&3687&3687&3687\\
 1/1000&36643&36633&36622&36621&36621
\end{array}
\]
For $\delta=1/42$ the intervals for the earlier and revised
values of $\log_2\mathcal U$ (using the indicated pair) are
\[
\begin{array}{c|cc}
\text{Rows}&\text{Earlier}&\text{Revised}\\ \hline
 \mathrm A,\mathrm B &[1572.97849775,1572.97849776]&[1560.78867320,1560.78867321]\\
 \mathrm E,\mathrm F &[1572.90558229,1572.90558230]&[1560.71575774,1560.71575775]\\
 \mathrm G_{16},\mathrm H_{16} &[1572.89865532,1572.89865533]&[1560.70883077,1560.70883078]
\end{array}
\]
For comparison, take the two prefactors $22\,529\,288\,000$
and $12\,227\,792\,000$ on the respective regimes and retain
the same lengths. The ratio at $\delta=1/42$ between that
comparison argument of $T_3$ and ours is
$12\,227\,792\,000/2\,617\,250$ for each row. The fourth
argument therefore decreases by the logarithm to base two of
this ratio. For the last pair this takes the upper rounding
from $1573$ to $1561$. The ratio of the third arguments is $4672$. This is a comparison of numerical
envelopes with identical order input.

The first two columns of revised results already establish the stated
rounding in Theorem~\ref{thm:rev-trans}. The final column
has leading coefficient $20(1.2678240)/\log2$ by
Proposition~\ref{prop:alt-square}. The new transfer parameters
preserve the coefficient at fixed local row. They do not imply
a universal polynomial length for arbitrary multiplicity laws.

For a primitive nonzero solution of $x^u+y^v=z^w$ with
$u,v,w\ge2$, reorder the signed summands to give a positive sum.
The largest absolute value $M$ among the three powers is its height
parameter $c$. The three bases are pairwise coprime, since a prime
dividing two divides all three. Then
$\operatorname{rad}(xyz)\le|xyz|\le M^{1/u+1/v+1/w}$.
Every positive $\delta=1-1/u-1/v-1/w$ gives the corresponding
bound. For ordered exponents with first exponent two, the largest
reciprocal sum below one occurs at $(2,3,7)$, $(2,4,5)$ or is at
most $1/2+2/5$. With first exponent at least three, the sum below
one is at most $2/3+1/4$. Thus one may always apply the statement
directly with $\delta=1/42$ in the hyperbolic case. The use of a
fixed deficit avoids any monotonicity assumption across the jump
of $K(s)$.

\begin{corollary}[Comparison with larger powers of the length]\label{cor:earlier}
Under the hypotheses of Theorem~\ref{thm:rev-trans}, for
$e=1,2$ and $(c_1,c_2)=(190,12)$, one has
\[
 c<T_3\left(\min_{i=\mathrm A,\mathrm B}
 69\cdot10^{30}c_e^6s_i^{12+6e}L_i^6\log s_i\right).
\]
At deficit $1/42$ the corresponding fourth arguments round up
to $2934$ and $3821$.
\end{corollary}
\begin{proof}
For each of the two rows, division by the corresponding
argument of Theorem~\ref{thm:rev-trans} gives
\[
 \frac{69\cdot10^{30}c_e^6s_i^{2+6e}L_i^4}{K(s_i)}>1 .
\]
Taking minima and using strict monotonicity of $T_3$ proves
the claim. The log enclosures for the respective minima are
$(2933.06868,2933.06870)$ and $(3820.70287,3820.70289)$
by the calculation below.
\end{proof}
These are comparisons at the present hypotheses. The separate
additive certificate of Appendix~\ref{sec:defect} does not by
itself imply this corollary. Nor is a tensor price established
by comparing two numerical envelopes.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.23}
\refstepcounter{table}\label{tab:versions}
\textbf{Table~\thetable.} Quantitative changes at fixed order inputs.\\[3pt]
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{49mm}ll
>{\raggedright\arraybackslash}p{38mm}@{}}
\toprule
Quantity & Previous & Here & Location\\
\midrule
Period & $3$ & $2$ & Section~\ref{sec:periodic-packet}\\
Number of variables & $(3s^2-3s+2)/2$ & $s^2$ & Lemma~\ref{lem:periodic-factor}\\
Uniform channel coefficient & $0.124$ & $0.24999$ & Theorem~\ref{thm:adaptive-polar}\\
Directional loss & $6\Pi$ & $5\Pi/2$ & Corollary~\ref{cor:span-transport}\\
Power loss & $6hs\Pi$ & $5h\Pi/2$ & Corollary~\ref{cor:span-transport}\\
Prefactor at $s\ge10^{40}$ & $12227792000$ & $2617250$ & Theorem~\ref{thm:rev-trans}\\
Fourth argument, $\delta=1/42$ & $1573$ & $1561$ & Table~\ref{tab:fourth}\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}
In the uniform channel row the larger coefficient uses the matrix
of Theorem~\ref{thm:adaptive-polar}, with $q\ge10^6$ and the
specified size condition. The smaller coefficient in
Proposition~\ref{prop:gaussian-polar} imposes a stricter row-norm
bound. For the order comparison, $h$ is a positive exponent prime
to $p$ and $\Pi=p^{s-1}$. Both comparisons use the weight allowances
in the stated results.

\par\medskip
\noindent\textbf{Comparison at a common deficit.}
In the next two tables $\delta$ is defined by $W\le(1-\delta)H$.
For a cutoff $c<T_4(m)$ the leading coefficient is the coefficient
of $1/\delta$ in the fourth argument, before rounding. The first
three rows of Table~\ref{tab:fourth} use
\cite[Table~1, p.~3 and equation (1.3)]{Yao}.
In particular, the OpenAI value there is Yao's extraction from the
Lean development, distinct from the six-level bound in
\cite[Theorem~A]{OA}. The fourth row uses
\cite[Theorem~A and Corollary~55.5]{PM}. The coefficients of the
two longer-length envelopes follow from Corollary~\ref{cor:earlier}
and $\log s_i=2r_i/\delta+O(1)$ as $\delta\downarrow0$. The
remaining rows use the envelopes specified in this section.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.2}
\refstepcounter{table}\label{tab:fourth}
\textbf{Table~\thetable.} Fourth arguments at $\delta=1/42$.\\[3pt]
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{55mm}rr
>{\raggedright\arraybackslash}p{48mm}@{}}
\toprule
Source or envelope & $m$ & Leading coeff. & Logical scope\\
\midrule
OpenAI via Yao & $134400002$ & $3200000$ & Extraction from formal theorem reported in \cite{Yao}\\
Yao, row M & $32855$ & $785.989$ & Formalized estimate reported in \cite[Section~20]{Yao}\\
Yao, row J & $16745$ & $404.589$ & Joint count with a paper argument and interval check\\
Witt auxiliary forms \cite{PM} & $4985$ & $113.412$ & Relative to the inputs in \cite[Theorem~A]{PM}\\
Longer-length envelope, $e=2$ & $3821$ & $87.801$ & Consequence of Corollary~\ref{cor:earlier}\\
Longer-length envelope, $e=1$ & $2934$ & $65.850$ & Consequence of Corollary~\ref{cor:earlier}\\
Historical prefactor, A/B & $1581$ & $36.58357$ & Larger comparison prefactor in this section\\
Three-colour comparison, best pair & $1573$ & $36.58167$ & Earlier numerical envelope with the same order inputs\\
Two-colour transport, best pair & $\mathbf{1561}$ & $\mathbf{36.58167}$ & Theorem~\ref{thm:rev-trans}, with the external span and price theorems\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}

At this deficit the ratio of Yao's row J fourth argument to $1561$
is $16745/1561>10.72$. The ratio of the fourth argument of
\cite[Theorem~A]{PM} to $1561$ is $4985/1561>3.19$.
The improvement by a factor $4672$ proved above concerns the
argument of $T_3$ for the two identical-order envelopes.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.2}
\refstepcounter{table}\label{tab:signatures}
\textbf{Table~\thetable.} Fourth arguments for power-sum applications.\\[3pt]
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{51mm}rrrrr@{}}
\toprule
Applicable radical saving & $\delta$ & OpenAI via Yao & M & J & Here\\
\midrule
Hyperbolic signatures & $1/42$ & $134400002$ & $32855$ & $16745$ & $\mathbf{1561}$\\
Beal, cubic exclusion & $1/12$ & $38400002$ & $9275$ & $4685$ & $\mathbf{460}$\\
Beal, classical exclusions & $34/105$ & $9882402$ & $2345$ & $995$ & $\mathbf{201}$\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}
The first three numerical source columns and the signature reductions
are from \cite[Table~1 and Lemmas~2.2--2.3]{Yao}. For the Beal rows
we use the corresponding reductions and assumptions of those lemmas.
In particular $W/H<71/105$ gives $\delta=34/105$. For this last
deficit all six rows of Theorem~\ref{thm:rev-trans} have
$s_i=10^5$, since $2r_i(105/34)+1.53-\beta_i<\log(10^5)$.
The best logarithmic enclosure then is
$[200.81359568,200.81359569]$, using the rounding rule below.
The three new bounds have the same external inputs as
Theorem~\ref{thm:rev-trans}.

\par\medskip
\noindent\textbf{Comparison with a separate three-level route.}
The rational statement of Alp\"oge, Anonymous and Claude
\cite[definition \texttt{AbcInequality}, line 40]{AAC} gives, for
$R=\operatorname{rad}(abc)$ and each integer $n\ge0$,
\[
 c\le T_3(12n+90)R^{1+1/(n+1)}.
\]
Its external audit \cite{MIT} reports that all checks of the rational
target passed. Under $R\le c^{41/42}$ the choice $n=41$ gives
$c^{1/1764}\le T_3(582)$, whereas $n=40$ alone gives no cutoff
at equality. Since $T_2(583)=T_2(582)^2$ and
$1764<T_2(582)$, the former gives $c<T_3(583)$.
The accompanying numerical archive also contains scalar tests for a
separate, more ambitious route using binary elimination and arithmetic
vanishing. Table~\ref{tab:triple} records these as conditional
comparison targets. Their transfer assumptions are additional to the
two external theorems used here, particularly vanishing on arbitrary
finite factor-coordinate sets. The present article does not deduce
their attainment.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.16}
\refstepcounter{table}\label{tab:triple}
\textbf{Table~\thetable.} Three-level comparison at deficit $1/42$.\\[3pt]
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{64mm}r
>{\raggedright\arraybackslash}p{57mm}@{}}
\toprule
Comparison step & Argument & Status and scope\\
\midrule
Alp\"oge, Anonymous and Claude, $n=41$ & $583$ & Consequence of the public rational statement, audit reported in \cite{MIT}\\
Intermediate exponent & $562.21$ & Scalar recalculation\\
Explicit cost at the original parameters & $557.78$ & Scalar recalculation\\
Reflected form & $528$ & Conditional target with binary elimination and scalar transfer\\
Reduced weight & $526.6$ & Conditional target with binary elimination and scalar transfer\\
Sixteen pairs, full factor list & $525.867$ & Conditional target with the additional arithmetic input\\
With factor-coordinate deletion & $\mathbf{525.495}$ & Conditional target with general arithmetic vanishing\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}
The scalar comparisons use the archived
\path{height/aac_independent.py} and \path{height/certify.py}.
Their exact arithmetic does not verify the separate transfer
assumptions. In particular $T_3(583)<T_4(1561)$, so the two tower
heights must be distinguished when interpreting the improvement
obtained here.

\subsection{Rounding the table}
Write $z=\log s_i$ and $x=2r_i/\delta+1.53-\beta_i$.
If $x\le\log(10^5)$ then $z=\log(10^5)$. Otherwise
$x\le z\le x+e^{-x}$ by $\log(1+y)\le y$.
A rational upper bound $10^{-j}$ for the last error is obtained
with $0\le j\le40$ and $j\log10\le x$. For a prefactor $C$
and exponents $u,v$, evaluate
\[
 \frac{\log C+uz+v\log(z+\beta_i)+\log z}{\log 2}
\]
on the resulting interval, checking the branch of $K$ first.
For each log argument divide by a power of two to get $y\in[1,2]$.
For $\theta=(y-1)/(y+1)$ use
\[
 0\le\log y-2\sum_{i=0}^{43}\frac{\theta^{2i+1}}{2i+1}
 \le\frac{2\theta^{89}}{89(1-\theta^2)}.
\]
Indeed integration of $2/(1-t^2)$ up to $\theta$ and a
finite geometric expansion give both bounds. The same formula
at $y=2$ encloses $\log 2$. Take minima separately on the
lower and upper endpoints before applying the ceiling. The two
ceilings agree in every table entry. This completes the calculation
in Theorem~\ref{thm:rev-trans}.

\subsection{An optimization bound for this choice of inequalities}
The parameters were selected using an elementary relaxation. We
record its exact infimum to distinguish losses due to a choice of
scale from those inherent in this particular set of inequalities.

\begin{theorem}[Infimum in the relaxed model]\label{thm:scalar-floor}
Fix positive constants $\gamma,c_v,\alpha$. Take positive variables
$u,\lambda,\mu,\chi,c_B,c_A$ and $0<\tau<1/\gamma$, $0<\theta<1$.
All letters in this theorem are local. Put
\[
 r=\frac{u}{4(u+1)},\qquad d=\frac{u+\lambda}{4}.
\]
Consider just the inequalities
\begin{equation}\label{eq:relax}
 \mu<(1-\theta)(1-\gamma\tau)\chi,\qquad
 \frac{\gamma\chi c_v}{\lambda\tau^2 c_B}<r\mu-d,\qquad
 c_A>\alpha\chi c_B .
\end{equation}
The infimum of $c_A$ is $256\alpha\gamma^3c_v$.
\end{theorem}
\begin{proof}
The middle inequality requires $r\mu>d$. Combining all three gives
\[
 c_A>
 \frac{\alpha\gamma c_v}
 {\tau^2(1-\gamma\tau)^2(1-\theta)^2}
 \frac{\mu^2}{\lambda(r\mu-d)} .
\]
The identity $(r\mu)^2-4d(r\mu-d)=(r\mu-2d)^2$ gives
$\mu^2/(r\mu-d)\ge4d/r^2$. Also
$\tau(1-\gamma\tau)\le1/(4\gamma)$ by completing the square.
As $4d/(\lambda r^2)=16(1+u/\lambda)(1+1/u)^2$, the claimed
lower bound follows. Conversely take $u=j$, $\lambda=j^2$,
$\theta=1/j$, $\tau=1/(2\gamma)$ and $\mu=2d/r$ for integers
$j\ge2$. Take $\chi$, $c_B$ and $c_A$ successively equal to
$1+1/j$ times their respective strict lower endpoints in
\eqref{eq:relax}. Each inequality is strict. The factor from
these three choices is $(1+1/j)^4$, since $\chi$ enters twice.
The extra factors $(1+u/\lambda)(1+1/u)^2/(1-\theta)^2$ also
tend to one, proving the reverse bound for the infimum.
\end{proof}

In our estimates use $u=u_{\rm L}$, $\lambda=\lambda_{\rm R}$,
$\gamma=\gamma_{\rm tr}$, $\tau=\tau_{\rm tr}$ and $\alpha=1.0275$.
The first inequality drops the positive reserve for paying the
list. The second drops the positive errors in the width and
volume comparisons, retaining only the loss from the two masks.
The third is the grid requirement. Thus the model enlarges the
set of choices for this calculation. In regime II the infimum is
$1180.8065194752$. The value $c_A=1250$ is less than $1.06$ times that
infimum. This gives no lower bound on the quality of a different
rank estimate or a different transfer argument.

\begin{corollary}[Rounding at index 42]\label{cor:fixed-round}
Keep $\delta=1/42$, $\alpha=1.0275$, $\gamma=1.57$, $c_v=1.16$,
the six lengths of Theorem~\ref{thm:rev-trans} and the multiplier
$1.45\cdot38^2$ in $K(s)$. Among choices satisfying
\eqref{eq:relax}, replacing $1250$ by any admissible $c_A$ cannot
give an upper rounding below $1561$ for the fourth argument.
\end{corollary}
\begin{proof}
All six lengths are in regime II, as $84r_i+1.53-\beta_i>105$
and $40\log10<93$. For every one of them the new argument of
$T_3$ is multiplied by the same $c_A/1250$. This ratio is
greater than $0.94$ by Theorem~\ref{thm:scalar-floor}.
Since $(94/100)^{10}>1/2$, the decrease in the base-two
logarithm is less than $0.1$. The least lower endpoint for the
three pairs in the table exceeds $1560.70$, leaving the logarithm
strictly above $1560$. The present choices attain the ceiling
$1561$. This is a lower bound on the rounding furnished by this
calculation alone.
\end{proof}

\section{Scope and open questions}
Theorem~\ref{thm:rev-trans} uses the generic span theorem and the
existence of a common rational price with its two comparison rules.
The local determinant calculation, the integral constructions and
the activation argument have been given explicitly. We have used
the two external results at their stated scope. No formal verification
of this combined proof is claimed. A polynomial length for arbitrary
multiplicity profiles remains open here. In particular the improvement
in the fourth tower argument is a constant at fixed local row.
The estimate bounds heights without classifying the solutions.

\section{Code and reproducibility}
The companion software and the accompanying manuscript sources
are collected in \cite{WittDeposit}, version 3.0.0.
The deposit DOI is \href{https://doi.org/10.5281/zenodo.25311007}{10.5281/zenodo.25311007}.
The archive contains the scripts below. Run  \texttt{python -B reproduce.py}
from its root with assertions enabled. The CPU replay compares
the results with archived numerical transcripts. Use
\texttt{python -B reproduce.py --gpu} to repeat the optional
integer search on a CUDA device with CuPy. The search uses a
relaxed objective and its choices need not be optimal.
\begin{itemize}[leftmargin=*]
\raggedright
\item In \path{transport/}, \path{new_transport.py} checks the
rational budget inequalities and the logarithmic enclosures.
\path{grid_tangent.py} searches a discrete range of geometries.
The variable called \texttt{ell} in the search is half the
final compression $\lambda_{\rm R}$. The proof uses the final
parameters, including a fresh check of the mask loss.
\item \path{adaptive_polar.py} and \path{gaussianpolar.py} check
scalar estimates for the two metrics. \path{span_check.py} tests
the coordinate projection and product windows in small dimensions.
\path{orbits.py} checks the block identity and the leading bracket
factors at finite scales.
\item \path{patterns_cpu.py} tests the two-cut identity through
fourteen factors. \path{check_primitive.py} tests integral
replacements at small scales. \path{single.py} checks the
single-form row $\mathrm A'$.
\item The directed integrations use \path{height/reflection4.py},
\path{height/asymmetric.py}, \path{height/alt.py} and
\path{height/alt16.py}, together with their kernel modules. The
target comparisons are strict, so rational interval arithmetic
suffices for all decisions.
\end{itemize}
These checks cover scalar inequalities and finite examples. They
do not test the existence of a price or prove the general identities.
The bibliography identifies the external source revision. The
new software is independent of earlier deposits for other articles.

\subsection*{Provenance}
The local reflection arguments overlap with the author's work on
sparse coordinates and are included for independent use. ChatGPT
and Codex assisted substantially in the mathematical development,
revision, review and implementation. The modified transfer has
not been formally verified. Independent review remains necessary.

\appendix

\section{Four simultaneous square reflections}
\label{sec:fourpairs}

We use OpenAI's energy filtration \cite[Lemma~2.2 and (2.3), p.~11]{OA},
Yao's exponential weighting \cite[Proposition~3.1, pp.~6--8]{Yao}
and the signed intersection count of Pineda Montoya
\cite[Theorems~49.1 and~53.1, pp.~185, 216--217]{PM}. A lower bound on a rank saves
dimension in the negative tail of this count. We reflect four
disjoint pairs of slots in a single filtration and integrate their
joint contribution. We will then change the orders separately in
the three charts and extend the reflection to sixteen pairs.

\subsection{Coordinates, weights and orders}
In the local calculations let $p$ be an odd prime, $\Bbbk$ an
algebraically closed field of characteristic $p$, $s\ge2$ an integer
and $m=s-1$. Work in the polynomial ring on the slots of two
length-$s$ $p$-typical Witt vectors. For a vector $X$ its slots are
$X_0,\ldots,X_m$, with base $X_0$. We use the ordinary slot weights
$p^j$ throughout and denote the resulting Witt ring by
$\W_s(\Bbbk)$ on $\Bbbk$-valued points. The energy of slot $j$ is $jp^j$. Both gradings
add on monomials. A form of weight $D$ is a homogeneous polynomial
for the weight grading. Its energy is the maximum energy of its
monomials with nonzero coefficient. The zero polynomial satisfies
every upper bound on energy.

We recall the relevant Witt identities from \cite[Sections~2.1 and~2.3, pp.~9--11]{OA}.
Addition and multiplication use the reductions of the universal
integral polynomials for which the ghost components
$\sum_{i=0}^j p^i X_i^{p^{j-i}}$, $0\le j\le m$, respect addition
and multiplication. Over the integers the triangular recursion in
$j$ shows that a sum or negative in slot $j$ is homogeneous of
weight $p^j$, and a product is bihomogeneous of that weight in
each vector. Indeed each earlier slot $i$ enters raised to
$p^{j-i}$, of weight $p^j$ in the indicated variables. In
characteristic $p$, write $[x]=(x,0,\ldots,0)$ and let $V$ insert
a zero at the base and discard the last slot. Then
\[
 X=\sum_{i=0}^m V^i[X_i],\qquad
 V^i[x]V^j[y]=V^{i+j}[x^{p^j}y^{p^i}],
\]
with zero on the right if $i+j\ge s$. The first formula follows by comparing ghosts over the
integers and reducing the resulting identity. For the second, the integral ghosts agree at indices
$h\ge i+j$. Below $i+j$ their difference is divisible by
$p^{i+j}$ and hence by $p^{h+1}$. Induct on $h$. Congruence of
the earlier slots modulo $p$ gives congruence of their
$p^{h-i'}$-th powers modulo $p^{h-i'+1}$ for each $i'<h$, by
repeated binomial expansion. Subtracting those terms leaves the
two slots at $h$ congruent modulo $p$ after division by $p^h$.

Addition and negation preserve energy bounds because every index
in slot $j$ is at most $j$. In the pure product just displayed the
output monomial has energy $p^j ip^i+p^i jp^j=(i+j)p^{i+j}$.
Distributing products over sums and iterating proves that every
Witt polynomial substitution preserves upper bounds on energy.
In particular the $n$th Witt power has slot weights $np^j$ and
slot energies at most $jp^j$. A Witt-linear change of variables
with fixed Witt coefficients preserves weight and never increases
energy. If invertible, its inverse has the same properties.

A chart $\Gamma$ is an invertible two-by-two matrix over
$\W_s(\Bbbk)$ acting from new coordinates to old ones.
Write $F_{\Gamma}(X,Y)=F(\Gamma(X,Y)^{\mathsf t})$, identifying a pair with a
column. We assume that the first rows of the three matrices
$\Gamma^{-1}$ give pairwise distinct lines after reduction to the base
slot. For example the maps $(X,Y)\mapsto (X,Y),(Y,X),(X-Y,Y)$
have inverse first rows reducing to $(1,0),(0,1),(1,1)$,
respectively. For an independent Witt vector $G$ and an integer
$n\ge1$ the two orders in the chart are
\[
 \operatorname{ord}_X F_{\Gamma}=\min\{\text{weight in }X
      \text{ of a monomial of }F_{\Gamma}\},\qquad
 v_{G_0}F_{\Gamma}(G^n,Y)=\operatorname{ord}_{G_0}F_{\Gamma}(G^n,Y).
\]
The minimum uses the support, and the last order is the least
exponent of $G_0$ in the support. Both orders of zero are
$+\infty$. Real thresholds are imposed without rounding, so an
integral order meets a threshold exactly when it meets its ceiling.

By a complement of a first row we mean a second row forming
an invertible matrix with it. This row may be replaced by either
other first row. Indeed two such rows have a determinant with
nonzero base, hence a unit. The zero-base ideal has $s$th power
zero by the pure product identity and the base quotient is a
field. With $X$ fixed a new complement has the form $Y'=uX+vY$ with Witt
coefficients $u,v$ and $v$ invertible. This substitution and its inverse cannot lower
the least $X$-weight since every substituted $Y$-monomial has
nonnegative $X$-weight. After $X=G^n$ the substitution fixes $G$
and is inverted by $Y=v^{-1}(Y'-uG^n)$. It preserves each ideal
$(G_0^h)$ in both directions. This proves invariance of both orders
and permits a different complement in each pairwise intersection.

\subsection{The four-pair estimate}
The letters $a,\beta,t,\rho$ below are local order parameters.
In particular $\rho$ is the loss used in the transfer, while
the transport jet radius plays no role in the local count.
Write $x_+=\max\{x,0\}$. All finite decimals denote rationals.

\begin{proposition}\label{prop:fourpairs}
Take the field and charts above with $s\ge10^{10}$ and an integral
weight $D\ge s^6p^{s-1}$. Choose the constants $\beta,a,\rho,t$
from one of the following rows, with the last column specifying
the factor $g$ when needed.
\[
\begin{array}{c|ccccc}
 &\beta&a&\rho&t&g\\\hline
 \mathrm A&2.70&1.0635&1.26789&1.26789&-\\
 \mathrm B&2.754&1.0732&1.26821&1.26821&-\\
 \mathrm C&1.83&1.984g&2.484g&0&0.40188\\
 \mathrm D&1.8334&1.984g&2.484g&0&0.401879
\end{array}
\]
Put
\[
 L=\log s+\beta,\qquad {\mathcal B}=\frac{D}{2L},\qquad P=\frac D2-a{\mathcal B},
 \qquad Q_n=\frac{(n-1)D}{2}-(n\rho-t){\mathcal B} .
\]
There is a nonzero form $F$ of weight $D$ and energy at most
$1.019sD/L$ satisfying, in each chart $\Gamma$,
\[
 \operatorname{ord}_X F_{\Gamma}\ge P,\qquad
 v_{G_0}F_{\Gamma}(G^n,Y)\ge Q_n\quad(n\ge2).
\]
\end{proposition}

\begin{proof}
\emph{The signed count.}
For a finite-dimensional space $M$ filtered by the subspaces
$M_l$ of energy at most $l$, with $M_{-1}=0$, write
\[
 [M]=\sum_{l\ge0}e^{-l/{\mathcal B}}(\dim M_l-\dim M_{l-1})
     =(1-e^{-1/{\mathcal B}})\sum_{l\ge0}e^{-l/{\mathcal B}}\dim M_l .
\]
The equality follows by shifting the second sum of dimensions.
A subspace receives the intersection filtration and a quotient
receives the image filtration. Dimension additivity at each level
implies additivity of brackets. Bases adapted to a filtration are
obtained by extending a basis at every level. For a subspace,
extend its basis first within each level, then complete in the
ambient space. In a tensor product use pairs of basis elements
whose first levels sum to at most $l$. This gives the sum
filtration, also after intersection with a tensor product of
subspaces. The bracket of a tensor product is the product of the
brackets, since every such pair contributes at its sum of levels.

Let $A_k$ be the space of forms of weight $k$ on one vector, taken
as zero outside $0\le k\le D$. For $k\ge P$ let $K_k$ be its
subspace satisfying all power orders $Q_n$, $n\ge2$, and take
$K_k=0$ for $k<P$. Set
\[
 {\mathcal C}=\prod_{j=1}^m(1-e^{-jp^j/{\mathcal B}})^{-1},\qquad
 f_k=[A_k]/{\mathcal C},\qquad c_k=[A_k/K_k]/{\mathcal C} .
\]
In a single chart the solution space at total weight $D$ is
$\bigoplus_{k+h=D}K_k\otimes A_h$, with nonnegative indices.
Indeed the directional order removes the lower $k$ blocks. In the
other blocks, expanding in $Y$-monomials separates all coefficients
after the substitution $X=G^n$, with $k$ fixed by the complement.
For two charts choose their first rows as the two coordinates.
By complement invariance and the same argument in each variable
the intersection is $\bigoplus_{k+h=D}K_k\otimes K_h$. This also
follows by completing bases of the $K_k$ in the $A_k$. All
identities persist at energy cutoffs by the adapted tensor bases.

Write $\mathcal W$ for the simultaneous solution space. At any
cutoff take the two pair intersections sharing the first chart.
Their sum is contained in that chart's solution space and their
intersection is $\mathcal W$ at that cutoff. The dimension formula,
then the cumulative bracket identity with its positive weights,
give the signed count of \cite[(53.1), p.~217]{PM},
\[
 \frac{[\mathcal W]}{{\mathcal C}^2}\ge
 \sum_{k+h=D}(f_k-c_k)\{2(f_h-c_h)-f_h\}.
\]
In the central blocks both weights are at least $P$. Exchanging
$k,h$ in one term gives the central summand
$f_k f_h-3c_k f_h+2c_kc_h$ after summation. When $k<P$ the
summand vanishes, and for $k>D-P$ it is $-(f_k-c_k)f_h$. Define
\begin{align*}
 J_D&=\frac1{\mathcal B}\left(\sum_{P\le k\le D-P}f_k f_{D-k}
              -\sum_{k>D-P}f_k f_{D-k}\right),&
 \mathcal A_D&=\frac1{\mathcal B}\sum_{k>D-P}c_k f_{D-k}.
\end{align*}
Thus
\[
 \frac{[\mathcal W]}{{\mathcal B}{\mathcal C}^2}
 \ge J_D-\frac1{\mathcal B}\sum_{P\le k\le D-P}
       (3c_k f_{D-k}-2c_k c_{D-k})+\mathcal A_D .
\]

\emph{The distribution of positive-slot weight.}
For real arguments put $F_*(x)=\exp(-e^{-x})$,
$H(w)=F_*(\beta-a+w)$, and $f(v)=F_*(\beta+v)F_*(\beta-v)$.
Put $x=e^{-\beta+t}$ and $q(w)=e^{-(\rho-a+w)}$ for $w\ge0$.
Define
\[
 S(w)=\sum_{j=1}^5\frac{(-1)^{j+1}x^j}{j!}
                  \frac{q(w)^{2j}}{1-q(w)^j}.
\]
This replaces the cubic majorant of \cite[Section~49, p.~187]{PM} by the
degree-five Taylor upper bound for $1-e^{-z}$ at $z\ge0$.
A rate-$j$ exponential has density $je^{-jz}$ for $z\ge0$ and
zero otherwise. For $1\le j\le m$ take independent variables $Z_j$
exponential of rate $j$,
set $u_j=\lfloor {\mathcal B} Z_j/p^j\rfloor$, $x_j=p^ju_j/{\mathcal B}$ and let
$\mathcal D$ be the distribution function of $\sum_jx_j-\log s$.
The law of $(u_j)$ assigns mass ${\mathcal C}^{-1}e^{-\sum_j jp^ju_j/{\mathcal B}}$.
For $0\le k\le D$ and $v=(k-D/2)/{\mathcal B}$ we have $f_k=\mathcal D(\beta+v)$.
Indeed the mass formula follows by differencing exponential
tails and multiplying over the slots. The base exponent is then
$k-\sum_jp^ju_j$, so the only restriction on the positive slots
is $\sum_j x_j\le k/{\mathcal B}=\log s+\beta+v$.

For $m$ independent rate-one exponentials their minimum has
survival function $e^{-mu}$. Conditional on that minimum and
its index, the remaining excesses are independent rate-one
exponentials by memorylessness. Induction gives independent
successive spacings of rates $m,m-1,\ldots,1$. In particular
$\sum_j Z_j$ has the law of the maximum. Also
\[
 0\le\sum_j(Z_j-x_j)<\sum_{j=1}^m p^j/{\mathcal B}
 \le s p^{s-1}/{\mathcal B}\le 2L/s^5<10^{-14}.
\]
 Writing $y=e^{-z}$,
the unrounded distribution is $(1-y/s)_+^{s-1}$. For $0\le y\le1$
it is at least $e^{-y}$ by $\log(1-u)\ge-u/(1-u)$. The rounded
distribution is at most $(1-e^{-2L/s^5}y/s)_+^{s-1}$.
For positive base its logarithm plus $y$ is bounded above by
\[
 y\left(\frac1s+\frac{2L}{s^5}\right)-
 \frac{(s-1)e^{-4L/s^5}}{2s^2}y^2
 \le \frac{(1+2L/s^4)^2 e^{4L/s^5}}{2(s-1)}<\frac{0.51}{s},
\]
using $\log(1-u)\le-u-u^2/2$. Thus
$\mathcal D(z)\ge F_*(z)$ for $z\ge0$ and
$\mathcal D(z)\le(1+1/s)F_*(z)$ for all real $z$.

\emph{The upper cost at the centre.}
At central $k$, put $w=a+v\in[0,2a]$. A violating output coefficient at
power $n$ has positive-slot weight greater than
$nk-Q_n={\mathcal B}(\log s+\beta-t+n(\rho-a+w))$. Each positive-slot monomial
allows at most one base exponent, since the output weight is $nk$.
At energy at most $l$, positive-slot weight is at most $l$ and
the substitution preserves that upper bound on energy. The strict
condition $nk-Q_n<l$ leaves finitely many candidate powers since
$\rho-a>0$. Taking all their offending coefficients defines a
linear map with kernel $K_k$ at that level. Its rank is at most
the number of candidate rows. Allowing a negative reconstructed
base exponent only enlarges this number. Weighting the inequalities
at the cumulative cutoffs therefore gives
\[
 c_k\le\sum_{n\ge2}\{1-\mathcal D(\beta-t+n(\rho-a+w))\}
 \le\sum_{n\ge2}(1-e^{-xq(w)^n})\le S(w).
\]
All arguments of $\mathcal D$ here are positive as $\beta>t$ and
$\rho>a$. For $z\ge0$ put
$P_5(z)=\sum_{j=1}^5(-1)^{j+1}z^j/j!$.
Taylor's formula gives $1-e^{-z}\le P_5(z)$ by the sign of the
sixth derivative. For $0\le z\le0.25$ the alternating terms of
$P_5$, $P_5'$ and $P_5'+zP_5''$ decrease in absolute value.
For the last polynomial the ratio is $(j+1)z/j^2\le2z$.
Hence $0\le P_5(z)\le z$ and both derivative expressions lie
in $[0,1]$. Here $x<0.24$ and $q(0)<0.83$. Summing
$P_5(xq(w)^n)$ for $n\ge2$ termwise gives exactly $S(w)$ and
shows that it decreases.

Write
\begin{align*}
 J&=2\int_0^a f(v)\,dv-\int_a^\infty f(v)\,dv,\qquad
 W=\int_0^{2a}S(w)H(2a-w)\,dw,\\
 C_*&=2\int_0^a S(2a-w)\min\{2S(w),3H(w)/2\}\,dw .
\end{align*}
We have $S(0)<1$, $S(a)<0.20$, $H(0)>0.65$ as checked below.
For $0\le w\le a$ put $h=D-k$. The average cost
$3(c_k f_h+c_h f_k)/2-2c_kc_h$ is separately affine, hence
maximized over the rectangle of upper bounds at a corner.
The four differences from $3(S(w) f_h+S(2a-w) f_k)/2$ are this
quantity itself, $3S(2a-w)f_k/2$, $3S(w)f_h/2$, and
$2S(w)S(2a-w)$. Since $S(2a-w)\le0.20<3f_h/4$, each is at
least $S(2a-w)\min\{2S(w),3H(w)/2\}$, because $f_k\ge H(w)$.
The argument includes a self-paired block by allowing both
coordinates of the rectangle to vary independently. Extend the
last lower bound to $[a,2a]$ by reflection. Its integral is $C_*$.

For precision we record a lattice estimate used throughout.
For a function $g$ of bounded variation on an interval, its
integral and the sum on a shifted lattice of spacing $1/{\mathcal B}$,
multiplied by $1/{\mathcal B}$, differ by at most
$(2\sup|g|+\operatorname{Var}g)/{\mathcal B}$. Here $\operatorname{Var}g$
is the supremum of sums of absolute successive differences.
Each full cell costs at most its oscillation times its length,
and the two end cells cost at most $2\sup|g|/{\mathcal B}$. This applies
also to unbounded intervals by passage to a limit for integrable
tails. Variation of a product $gh$ is bounded by
$\sup|g|\operatorname{Var}h+\sup|h|\operatorname{Var}g$,
by telescoping each difference. For a minimum the variation
is at most the sum of those of its two entries.

On the central interval $f_k f_{D-k}\ge f(v)$ by $\beta>a$.
In the tail it is at most $(1+3/s)f(v)$. The function $f$ is even
and decreases for $v\ge0$. For $v\ge7$ bound it by
$e^{-e^{v-\beta}}$ and substitute $y=e^{v-\beta}$ to get
$\int_7^\infty f(v)\,dv\le e^{-50}/50<10^{-20}$. Thus
$\int_a^\infty f<8$, and the directional cost relative to $J$
is at most $24/s+8/{\mathcal B}$ by the lattice estimate. Extending the
negative tail to infinity only decreases the lower bound.
The integrand in $W$ decreases from at most one, and
$f_h\le(1+1/s)H(2a-w)$. The upper cost relative to $3W$
is therefore at most $3\cdot2.16/s+10/{\mathcal B}$, since $2a<2.16$.
In the overlap bound on $[0,a]$ the first factor is at most
$0.20$ with variation at most $0.20$. The minimum is at most
$1.5$ with variation at most $2+1.5$. Their product has variation
at most one, hence at most two on the reflected interval.
Its lattice cost is at most $3/{\mathcal B}$. In total
$(24+3\cdot2.16)/s+21/{\mathcal B}<10^{-8}$. We obtain
\begin{equation}\label{eq:fourmargin}
 \frac{[\mathcal W]}{{\mathcal B}{\mathcal C}^2}\ge J-3W+C_*+\mathcal A_D-10^{-8}.
\end{equation}
\emph{Four pairs in a single degeneration.}
The reflected-weight argument of \cite[Lemma~31.2, pp.~117--119]{PM} uses
a short interval of slots. To treat the nonconsecutive set
$I=\{1,3,4,5\}$, order by energy first, then by the additive
secondary weight $p^jw_j$ on slot $j$, where
\[
 w_j=\begin{cases}
  0&j=1,2,\\
  10j-1-j^2/1000&3\le j\le5,\\
  10j-2-j^2/2000&6\le j\le10,\\
  10j+j^2&j>10.
 \end{cases}
\]
For $h,l\ge1$, $j=h+l$, we have $w_j\ge w_h+w_l$, with
equality exactly for $h=l\in I$. At $j=2$ equality holds.
For $3\le j\le10$, a summand of index at most two loses at
least ten relative to $10j$. If both indices are between three
and five the difference is $(h-l)^2/2000$. A summand of index
at least six paired with one of index at least three loses at
least three, exceeding $2+10^2/2000$. Finally $j^2>h^2+l^2$
for $j>10$.

Normalize the slots by $U_j=X_j/X_0^{p^j}$ and
$Z'_j=G_j/G_0^{p^j}$ for $j\ge1$. A weight-$k$ input has the
form $X_0^k\varphi(U)$ with positive-slot weight bounded by $k$.
The output under squaring is $G_0^{2k}\varphi(\psi(Z'))$, where
$\psi$ collects the positive slots of $(1,Z'_1,\ldots,Z'_m)^2$.
This follows by homogeneity in each factor. Restoring the base
powers sends distinct normalized monomials to distinct monomials.
Consequently the square order is equivalent to the upper bound
$2k-Q_2$ on positive-slot weight in $\varphi(\psi)$.

By the pure product identity the part of $\psi_j$ of energy
$jp^j$ is
\[
 2 Z'_j+\sum_{\substack{h+l=j\\h,l>0}}
       (Z'_h)^{p^l}(Z'_l)^{p^h}.
\]
Indeed the sum in slot $j$ is linear in its slot-$j$ inputs
with coefficient one by the ghost recursion. A carry from lower
slots has multiplicities $t_l$ satisfying
$\sum_{l<j}t_l p^l=p^j$ by homogeneity of Witt addition. Its energy
is at most $\sum_{l<j}t_l l p^l\le(j-1)p^j$. For each product
in the display the secondary weight is $p^j(w_h+w_l)$. The
inequalities just proved give, with $2I=\{2i:i\in I\}$, the leading substitution
\[
 U_{2i}\longmapsto 2Z'_{2i}+(Z'_i)^{2p^i}\quad(i\in I),
 \qquad U_j\longmapsto2Z'_j\quad(j\notin 2I).
\]
Here $I\cap 2I=\varnothing$ and $2$ is invertible. Recover the
$Z'_j$ for $j\notin 2I$ first, then subtract the known power and
divide by $2$ for each remaining slot. Thus the leading map is an
automorphism. In particular the image of any nonzero leading
part is nonzero, and lower terms cannot cancel it. At a fixed
energy cutoff take a basis of square solutions adapted to the
ordered pair of weights. Its leading parts are independent in
the graded pieces, still satisfy the input support bound, and
their leading images satisfy the output support bound. This gives
an upper bound on the solution dimension by the dimension for
the leading map.

Fix all unpaired exponents and, for each $i\in I$, the integer
$\mathfrak r_i=p^iu_i+2p^{2i}u_{2i}$, where $u_j$ denotes a positive-slot
exponent. These data are preserved by the leading map. They
specify disjoint monomial blocks in both rings. Energy is constant
in each block, since a pair contributes $i\mathfrak r_i$. Set
\[
 T_i=U_{2i}/U_i^{2p^i},\qquad
 M_i=\left\lfloor \mathfrak r_i/(2p^{2i})\right\rfloor .
\]
Factor out the unpaired monomial and $\prod_i U_i^{\mathfrak r_i/p^i}$.
The remaining polynomials have degree at most $M_i$ in $T_i$
for each $i$. Restoring the prefactor clears the denominators.
The substitution sends
$T_i$ to $1/4+Z'_{2i}/(2(Z'_i)^{2p^i})$, since
$2^{2p^i}=4$ in the field. Let $\mathfrak r$ be the fixed unpaired weight
plus $\sum_i \mathfrak r_i$. The input weight for $T^h=\prod_i T_i^{h_i}$
after restoration is $\mathfrak r-\sum_i p^{2i}h_i$.

Use the basis
\[
 \prod_{i\in I} T_i^{h_i}(T_i-1/4)^{M_i-h_i},
 \qquad 0\le h_i\le M_i.
\]
Each expansion at zero starts with exponent $h$ and a nonzero
coefficient. All its other exponents have strictly greater
$\sum_i p^{2i}h_i$. This proves independence, and the count of
elements proves spanning. In any linear combination the least
such weighted exponent among the active indices survives, since
the corresponding initial monomials are distinct. The expansion
at $1/4$ has the same property with exponents $M-h$. It follows
that both support bounds are coordinate conditions in this basis,
even in the presence of ties. Identifying $h_i=u_{2i}$, one has
$M_i-h_i=\lfloor u_i/(2p^i)\rfloor$. The reflected weight is the
original positive-slot weight plus
\[
 \sum_{i\in I}p^{2i}\bigl(u_{2i}-\lfloor u_i/(2p^i)\rfloor\bigr).
\]
At every energy cutoff, the number of input indices satisfying
the input bound and violating the reflected output bound is
therefore a lower bound for the square rank. Including the
other powers can only increase that rank. Applying the cumulative
bracket identity gives the same lower bound with normalized
monomial masses. The argument depends on disjointness and the
specified equalities of secondary weights, so it also applies
to the larger set used below.

\emph{Integrating the joint event.}
Retain $a<v\le\beta+2$ in the tail. Write $b=\beta+v$,
$d=2\rho-t+v$, $d_*=2\rho-t+a$, $e_0=10^{-14}$. Then
$(2k-Q_2)/{\mathcal B}=\log s+b+d$. Replacing each subtracted floor by
its argument weakens the rank bound, and leaves coefficients
$1/2,2$ on the paired slots and $1$ on the remaining ones. The
rounding cost in the resulting sum is at most $4L/s^5<e_0$.
The unrounded input bound guarantees the rounded input bound
because every coordinate rounds down. Consequently
\[
 c_k\ge\Pr\left(\sum_j Z_j\le\log s+b,\quad
    \sum_j Z_j+\sum_{i\in I}(Z_{2i}-Z_i/2)>\log s+b+d+e_0\right).
\]
Set $V_i=Z_i/2$, $U_i'=Z_{2i}$ for $i\in I$. Both are
exponential of rate $2i$, and all eight are independent. Put
$I'=\{3,4,5\}$ and
\[
 R_0=\sum_{j=11}^{m}Z_j-\log s,\qquad
 R_1=R_0+Z_7+Z_9+\sum_{i\in I'}(2V_i+U_i'),\qquad
 \Delta=d+e_0-\sum_{i\in I'}(U_i'-V_i).
\]
Restrict to $\sum_{i\in I'}U_i'\le d_*$ so that $\Delta\ge0$.
Conditional on the variables outside the first pair, the two
inequalities become $2V_1+U_1'\le b-R_1$ and
$V_1+2U_1'>b+\Delta-R_1$. With $z=b-\Delta-R_1$ the event is
empty for $z\le0$. For $z>0$ it has
$0\le V_1<z/3$ and $(z-V_1)/2<U_1'-\Delta\le z-2V_1$.
Integrating the rate-two densities gives $e^{-2\Delta}\mathcal G(z)$, where
\[
 \mathcal G(z)=\int_0^{z/3}2e^{-2u}
       (e^{-z+u}-e^{-2z+4u})\,du
     =2e^{-z}-3e^{-4z/3}+e^{-2z}\quad(z>0),
\]
and $\mathcal G(z)=0$ for $z\le0$.

The crucial cancellation is
\[
 z=\beta-2\rho+t-e_0-R_0-Z_7-Z_9-3\sum_{i\in I'} V_i .
\]
In particular $z$ does not involve the $U_i'$.
The factor $e^{-2\Delta}$ contributes $e^{-2(d+e_0)}$ and changes
the rates of $(U_i',V_i)$ to $(2i-2,2i+2)$, with multiplier
$\prod_{i=3}^5i^2/(i^2-1)=5/4$. Indeed, for each pair with $i\in I'$,
\[
 (2i)^2 e^{-2i(w+v)}e^{2(w-v)}
 =\frac{i^2}{i^2-1}(2i-2)e^{-(2i-2)w}(2i+2)e^{-(2i+2)v}.
\]
Thus the variables remain independent. Under the changed law the
excluded event $\sum_{i\in I'}U_i'>d_*$ has probability at most
\[
 e^{-4d_*}\mathbb E e^{4(U_4'+U_5')}
       = e^{-4d_*}\frac6{6-4}\frac8{8-4}=6e^{-4d_*},
\]
by conditioning on $U_4',U_5'$. In fact the rate-four tail of
$U_3'$ is bounded by $e^{-4x}$ even at $x<0$, and a rate-$h$
exponential has exponential moment $h/(h-4)$ at $4$ when $h>4$,
by integration. This exclusion is independent
of $z$ under the changed law.

For a density $q$ supported on $[0,\infty)$ write convolution as
$(g*q)(z)=\int_0^\infty g(z-y)q(y)\,dy$. Convolve
$\mathcal G$ with the five exponential densities of rates $8/3$, $10/3$, $4$, $7$ and $9$ and call the result $\mathcal K_4(z)$. These are the rates of
$3V_3,3V_4,3V_5,Z_7,Z_9$ in the changed law. The remaining
variable $T=e^{-R_0}$ is $s$ times the eleventh smallest of
$s-1$ independent uniform variables, by exponential spacings.
Its density on $0<T<s$ is
\[
 \prod_{j=1}^{11}(1-j/s)\,\frac{T^{10}}{10!}
       (1-T/s)^{s-12}.
\]
Indeed $\sum_{j=11}^m Z_j$ has the law of the eleventh largest
rate-one exponential by the spacings argument above. Exponentiating
its negative reverses order and gives uniform observations.
With $m$ choices for the selected observation and
$\binom{m-1}{10}$ choices for the ones below it, the density at
$T$ is $m\binom{m-1}{10}(T/s)^{10}(1-T/s)^{m-11}/s$. Writing
$w(T)=\beta-2\rho+t-e_0+\log T$, the preceding conditioning gives
\[
 c_k\ge\tfrac54(1-6e^{-4d_*})e^{-2(d+e_0)}
                \mathbb E\,\mathcal K_4(w(T)).
\]
The exclusion factor is positive since $d_*>2$. Restrict the
expectation to $0\le w(T)\le5$ and put $z=w(T)$ and
$y=e^{z-\beta+2\rho-t}$, so $T=e^{e_0}y$ and $dT=T\,dz$.
Define the two integrals
\[
 \mathcal R=\int_0^5 \mathcal K_4(z)\frac{y^{11}e^{-y}}{10!}\,dz,\qquad
 \mathcal L=\int_a^{\beta+2}
            e^{-2(2\rho-t+v)-e^{v-\beta}}\,dv.
\]
Here $y\le180$, $T\le181$, $T-y\le400e_0$ and
$(1-T/s)^{s-12}\ge e^{-T-T^2/s}$ by the logarithmic series.
Also $f_{D-k}\ge (1-y'/s)^{s-1}\ge e^{-y'-(y')^2/s}$ with
$y'=e^{v-\beta}\le e^2<8$. Hence, retaining the factor
$e^{-2e_0}$ from the first pair, the finite-size factors are
bounded below by
\[
 (1-66/s)(1-181^2/s-400e_0)(1-64/s)(1-2e_0)>0.99999.
\]
We have $0\le\mathcal R\le1$ since $0\le \mathcal G\le1$ by its
probability interpretation and $y^{10}e^{-y}/10!$ is a density.
The integrand of $\mathcal L$ decreases and is at most one,
so summing on a lattice of step $1/{\mathcal B}$ loses at most $2/{\mathcal B}$
before applying the multiplier. Indeed on each full interval
a decreasing function lies between its two endpoint values, whose
differences telescope, and the initial uncovered interval costs
at most one more lattice spacing. As $L>\beta+2$ the whole
retained interval is within the available range. This proves
\[
 \mathcal A_D\ge\frac54\,0.99999(1-6e^{-4d_*})
                         \mathcal R\mathcal L-10^{-12}.
\]

\emph{Rational certificate.}
The following values are in units of $10^{-9}$, rounded down
except for $W$, which is rounded up. The last column combines
the interval endpoints before rounding, with the allowance of
$10^{-8}$ in \eqref{eq:fourmargin}.
\[
\begin{array}{c|rrrrrrr}
 &J&W&C_*&\mathcal R&\mathcal L&\mathcal A_D&\text{margin}\\\hline
 \mathrm A&579356221&194520602&3961749&58476441&3351255&244828&986\\
 \mathrm B&573273007&192374336&3629250&57046978&3330503&237369&16612\\
 \mathrm C&365291965&123450321&4976844&66447602&1029751&85522&3360\\
 \mathrm D&364220524&123082445&4944174&66556561&1031677&85823&3178
\end{array}
\]
The file \texttt{reflection4.py} uses $N=50000$ equal cells
for each integral, a grid of step $10^{-30}$ and forty directed
squarings for the exponential, as in the companion calculation
of \cite[Theorem~53.1, pp.~218--219]{PM}. In particular, with $M=2^{40}$,
the initial bounds for an argument $u$ with $|u|\le200$ are
$1+u/M\le e^{u/M}\le(1-u/M)^{-1}$. Each rounding preserves
the indicated direction. The program checks the argument range
and the endpoint bounds on $S,H,x,q$ used in this proof. More
explicitly, store an interval as integers in units $10^{-30}$.
Round lower endpoints toward $-\infty$ and upper endpoints toward
$+\infty$. For the positive magnitudes of terms in $S$ use the
upper numerator and lower positive denominator for an upper
bound, reversing both for a lower bound. Negative signs reverse
the selected bound. Nested exponentials use monotonicity at
each step. All quadrature nodes are exactly on the grid, since
the interval endpoints used here have denominators dividing
$10^{20}$ and $2N=10^5$.
The kernel $\mathcal K_4$ is evaluated as a sum of exponentials by applying
the following rule for each new density of rate $\lambda$ to
each old monomial with rate $h$ on $z\ge0$,
\[
 e^{-hz}\longmapsto
 \int_0^z e^{-h(z-u)}\lambda e^{-\lambda u}\,du
 =\frac{\lambda}{\lambda-h}(e^{-hz}-e^{-\lambda z}).
\]
The eight rates are distinct. The signs of these rational
coefficients set the rounding directions.

For $C_*$ take the smaller endpoint of each factor and each
entry of the minimum, and for $\mathcal L$ take right endpoints.
For the other three integrals use the midpoint rule, whose
absolute error for length $l$ and second derivative bounded
by $M_2$ is at most $M_2l^3/(24N^2)$. The linear term integrates
to zero on a centred cell of length $l/N$ and the integral of
the quadratic remainder is at most $M_2(l/N)^3/24$. We spell
out the derivative bounds.
\begin{enumerate}
\item For $J$, $|f''|\le2$ follows from
$(u+u^2)e^{-u}\le2$ with $u=e^{-\beta-v}+e^{-\beta+v}$.
The error on $[0,a]$ and $[a,7]$ is at most
$4\cdot7^3/(24N^2)<3\cdot10^{-8}$. The omitted tail costs
another $10^{-20}$.
\item For $W$ we have $|H'|\le1$, $|H''|\le2$. In $S$ the
degree-five majorant $P_5(z)=\sum_{j=1}^5(-1)^{j+1}z^j/j!$
has $0\le P_5'(z)\le1$ and
$0\le P_5'(z)+zP_5''(z)\le1$ for $0\le z\le0.24$,
by the decreasing alternating terms in both polynomials.
Thus the first and second derivatives in $w$ of $P_5(xq(w)^n)$
are bounded in absolute value by $nz$ and $n^2z$ with
$z=xq(w)^n\le0.24\cdot0.83^n$.
For $q=0.83$, the sums $0.24 q/(1-q)^2<7$ and
$0.24 q(1+q)/(1-q)^3<75$ dominate the respective series, by
differentiating the geometric series. Uniform convergence thus
gives $|S'|\le7$, $|S''|\le75$. The product has second derivative at most
$75+14+2=91$ in absolute value. The error is bounded by
$91\cdot2.16^3/(24N^2)<2\cdot10^{-8}$.
\item For $\mathcal R$, $\mathcal G(0)=\mathcal G'(0)=0$, and the explicit
formula gives $|\mathcal G'|\le8$ and $|\mathcal G''|\le12$ off zero. Hence
convolution gives $|\mathcal K_4|\le1$, $|\mathcal K_4'|\le8$, $|\mathcal K_4''|\le12$,
with no boundary term. Write $D_j=y^je^{-y}/10!$. The maxima
$(j/e)^j/10!$ for $j=11,12,13$ are bounded by $1.5,17,206$,
respectively, using $e>2.7$. With derivatives in $z$,
$D'_{11}=11D_{11}-D_{12}$ and
$D''_{11}=121D_{11}-23D_{12}+D_{13}$. Thus
\[
 |(\mathcal K_4D_{11})''|\le12\cdot1.5+16(11\cdot1.5+17)
                  +121\cdot1.5+23\cdot17+206<1400.
\]
The midpoint error is at most $1400\cdot5^3/(24N^2)<3\cdot10^{-6}$.
\end{enumerate}

The signed count is greater than $10^{-7}$ in every row, even
if the rounded columns are combined directly. Indeed the printed
lower bounds in row order for $10^9(J-3W+C_*+\mathcal A_D)-10$
are $982,16608,3358,3176$. For the energy
bound use the cutoff argument of \cite[Lemma~55.1, pp.~224--226]{PM}.
At $E=1.019sD/L$, reweight the bracket by $e^{0.015l/{\mathcal B}}$
and drop the two base restrictions. Indeed each increment of
the solution space injects into the corresponding increment
of the ambient space by the induced filtration. For $l>E$,
$e^{-l/{\mathcal B}}\le e^{-0.015E/{\mathcal B}}e^{-0.985l/{\mathcal B}}$. At each of the $D+1$
first weights, the base exponents are forced once the positive
slots are fixed. Dropping their nonnegativity permits independent
geometric sums in both vectors, giving the normalized tail bound
\[
 \frac{D+1}{{\mathcal B}}e^{-0.015E/{\mathcal B}}(1-0.015)^{-2(s-1)}
 \le(2L+1)e^{-0.00034s}<10^{-10}.
\]
The intermediate geometric product divided by ${\mathcal C}^2$ is
$\prod_{j=1}^m ((1-e^{-jp^j/{\mathcal B}})/(1-e^{-0.985jp^j/{\mathcal B}}))^2$.
Its estimate follows from
$1-e^{-0.985u}\ge0.985(1-e^{-u})$ for $u\ge0$ by concavity.
For $\tau=0.015$ the logarithmic series gives
\[
 2.038\tau+2\log(1-\tau)
 \ge 0.038\tau-\tau^2/(1-\tau)>0.00034.
\]
Here $E/{\mathcal B}=2.038s$ and $(D+1)/{\mathcal B}\le2L+1$. The normalized dimension
through energy $E$ is therefore positive, as claimed.
\end{proof}

\subsection{Prescribed evaluation for affine Witt substitutions}
\label{sec:span}
We isolate the external input in the passage to a prescribed
point. We then give a variant of the argument of
\cite[Theorem~36.3, pp.~135--137, and Lemma~55.1, pp.~224--226]{PM}.
We take a fixed power before forming the span and use a projection
onto a single residue class of exponents in the descent. The loss
in each order is governed by the determinant of its own substitution.

In this subsection let $K$ be any perfect field of characteristic
$p$ and let $R=K[\mathbf Z]$ be the coordinate ring of two Witt
vectors, with $\mathbf Z=(Z_{ij})_{0\le i\le1,\,0\le j<s}$.
Write $x=Z_{00}$, $y=Z_{10}$, $B=K[x,y]$, $\Pi=p^{s-1}$.
For a multi-index $I$ of nonnegative integers write
$|I|_p=\sum_{i,j}p^j I_{ij}$ and put
\[
 \partial^{[I]}P=[\mathbf U^I]P(\mathbf Z+\mathbf U),
\]
where the increment consists of two independent Witt vectors and
the addition is Witt addition.

\emph{External theorem used.}
We use the following consequence of OpenAI's generic span theorem
\cite[Lemma~36.1, p.~134]{PM}. For fixed $s\ge2$ and positive
integer $U$, for all sufficiently large primes $p$ depending only
on $s,U$, and for $0\ne P\in R$ of weight at most $U\Pi$, the
$B$-span of nonempty products of the polynomials
\begin{equation}\label{eq:span-gens}
 y^{|I|_p} Z_{ij}^{p^{s-1-j}}\partial^{[I]}P
 \qquad (|I|_p\le\Pi,\ 0\le i\le1,\ 0\le j<s)
\end{equation}
contains a nonzero element of $B$. Repetitions are allowed.
Here and below a span consists of finite sums.

\begingroup\raggedright
For precision, in \cite{Code} the paths for this statement
are relative to \texttt{Effective/Line/} in the ABC sources at
revision \texttt{0a7d702ba75d}. In \texttt{GenericSpan.lean},
lines~25--34, take $\sigma=\mathrm{Fin}\,2$, the distinguished
index $1$, the weight parameter $U$, the set in
\eqref{eq:span-gens} and the window parameter $S=1$ in
\texttt{Span.Identity}. The base subalgebra is $B$ and the
minimum permitted length is a power of $p$, hence positive.
The proof used in \texttt{Nonvanishing.lean}, lines~24--26,
combines \texttt{Root.comparison}
(\texttt{FrobeniusComparison.lean}, line~54),
\texttt{Valued.estimate} (\texttt{ValuedZeroEstimate.lean}, line~139),
\texttt{derivativeBound} (\texttt{DerivativeEstimate.lean}, line~58)
and \texttt{Span.identity} (\texttt{SpanIdentity.lean}, line~118).
The auxiliary count on line~23 is a separate input to the
nonvanishing result there. We use only the indicated span theorem.\par\endgroup

\emph{Substitutions and orders.}
A test consists of a polynomial ring $C=K[\mathbf t]$ in finitely
many parameters, an irreducible polynomial $\tau\in C$, a two-by-two
matrix $M$ and a column $b$ over $\W_s(C)$. Denote by $M_0,b_0$
their base reductions and put
\[
 d_M=\det M_0\ne0,\qquad e_M=v_\tau(d_M),\qquad
 \psi(P)=P(M\mathbf V+b),\qquad
 \mu(P)=v_\tau(\psi(P)),
\]
where $\mathbf V$ consists of two independent Witt vectors.
Here $v_\tau$ on $C[\mathbf V]$ is divisibility by $\tau$,
with value $+\infty$ on zero. It is additive on products because
$C[\mathbf V]/(\tau)$ is a domain. The substitution is injective.
Indeed $M$ is invertible over $\W_s(\operatorname{Frac}C)$,
since the ideal of zero-base vectors has $s$th power zero by the
slot product formula at the start of this appendix, and $\det M$
has invertible base there. Thus a nonzero $P$ has finite order.

For a pair $\zeta$ with slots $\zeta_{ij}\in K$ and
$\zeta_{10}\ne0$ write
\[
 a_\zeta=\zeta_{00}/\zeta_{10},\qquad L_\zeta=x-a_\zeta y .
\]
We call it admissible for a test if $\mu(L_\zeta)=0$.
This condition is imposed separately for each test.

\begin{theorem}[Simultaneous prescribed evaluation]\label{thm:span-affine}
Fix integers $s\ge2$, $U_0\ge1$ and a real $\varepsilon>0$.
For all sufficiently large $p$ depending only on these data,
let $0\ne F\in R$ be homogeneous of weight $D_0\le U_0\Pi$
and energy at most $E_0$. Take any finite family of tests, and
a nonempty finite set of pairs admissible for every test. Over
a finite field require that the number of pairs be at most $|K|$.
For each integer $D\ge D_0+\varepsilon\Pi$ there is a single
polynomial $f\in R$ nonzero at every prescribed pair, of weight
at most $D$ and energy at most $E_0+\varepsilon\Pi$, satisfying
\begin{equation}\label{eq:span-output}
 \mu(f)\ \ge\ \mu(F)-(1+\varepsilon)e_M\Pi
 \qquad\text{for each test}.
\end{equation}
\end{theorem}

\begin{proof}
\emph{Step 1. Translation before amplification.}
For every test and every $P\ne0$ we have
\begin{equation}\label{eq:span-translation}
 \mu(\partial^{[I]}P)\ge \mu(P)-s e_M |I|_p .
\end{equation}
Indeed, let $\Delta=\det M$ in the Witt ring and
$N=\Delta-[d_M]$. Then $N^s=0$. In the binomial expansion of
$[d_M]^s=(\Delta-N)^s$ each surviving term contains $\Delta$,
so $[d_M]^s=\Delta B_1$ for some $B_1\in\W_s(C)$.
Putting $M'=B_1\operatorname{adj}(M)$ gives
$MM'=[d_M]^s\mathrm{Id}$. Consequently
\[
 P(M\mathbf V+b+[d_M]^s\mathbf U)
       =P\big(M(\mathbf V+M'\mathbf U)+b\big).
\]
The right side is divisible by $\tau^{\mu(P)}$, by polynomial
substitution in the free vectors $\mathbf V$. On the left,
multiplication by $[d_M]^s$ multiplies slot $j$ by $d_M^{sp^j}$.
The coefficient of $\mathbf U^I$ is thus
$d_M^{s|I|_p}\psi(\partial^{[I]}P)$. Taking orders proves
\eqref{eq:span-translation}.

\emph{Step 2. Placing the products at a common weight.}
Choose an integer $A>4s/\varepsilon$ and take $p$ sufficiently
large for the external theorem with $U=AU_0$, and with
$1/(p-1)<\varepsilon/4$. Apply it to $P=F^A$.
Each nonzero generator in \eqref{eq:span-gens} has weight
$w=AD_0+\Pi$, by joint homogeneity of Witt addition. Its
energy is at most $E'=AE_0+(s-1)\Pi$. Indeed taking a coefficient
after translation cannot increase energy, the base factor costs
zero and the slot factor costs $j\Pi$. For every test its order
is at least
\[
 c_M=\max\{0,A\mu(F)-s e_M\Pi\}
\]
by \eqref{eq:span-translation}. The notation $c_M$ includes
the chosen divisor and the translation of that test.

Divide the nonzero base polynomial supplied by the span theorem
out of its representation. In the localization of $R$ at the
nonzero elements of $B$ we obtain $1=\sum_\ell b_\ell P_\ell$,
where $b_\ell\in\operatorname{Frac} B$ and $P_\ell$ are nonempty
products of generators. Discard zero terms and let $q$ be the
largest product length occurring. For any integer $m\ge1$ we
can arrange that every length lies between $m$ and $m+q-1$.
Start with the empty product and multiply any term of length
below $m$ by this identity. Along each branch the length increases
by at least one, so the process terminates in at most $m$ rounds.
The final multiplication adds at most $q$ to a length at most
$m-1$. Clearing a common denominator leaves a nonzero base
polynomial in the $B$-span for this new range of lengths.

Now set $N_{\nu}=p^\nu$, $m=\lceil N_{\nu}/A\rceil$ and take $\nu$
large enough that
\[
 (N_{\nu}/A+q)w\le N_{\nu}D,\qquad
 (N_{\nu}/A+q)E'\le N_{\nu}(E_0+\varepsilon\Pi).
\]
Such a choice exists because $w/A=D_0+\Pi/A<D$ and
$E'/A=E_0+(s-1)\Pi/A<E_0+\varepsilon\Pi$. This choice may
depend on the span representation. Every resulting product has
order at least $N_{\nu}c_M/A$ in each test.

Let $\mathcal V$ be the space of homogeneous polynomials of weight
$N_{\nu}D$ with the last order bounds and energy at most
$N_{\nu}(E_0+\varepsilon\Pi)$. A product of weight $w'$ in the new
representation belongs to $\mathcal V$ after multiplication by
$y^{N_{\nu}D-w'}$. Multiplying the whole representation by $y^{N_{\nu}D}$
puts the remaining multiplier $y^{w'}$ into its base coefficient.
Hence
\[
                       B\cap B\mathcal V\ne\{0\}.
\]

\emph{Step 3. Division at one prescribed pair.}
Fix $\zeta$ and put $L=L_\zeta$. If $Lh\in\mathcal V$, then
$yh\in\mathcal V$. The two multipliers have weight one. The
top energy of a nonzero polynomial is unchanged on multiplication
by a nonzero base polynomial, since its top energy component is
multiplied by the same factor in a domain. Finally $\mu(L)=0$
and $\mu(y)\ge0$ for each test. These facts prove the implication
without assuming that the test spaces are graded.

Suppose all elements of $\mathcal V$ vanish at $\zeta$.
The intersection $B\cap B\mathcal V$ is graded by weight, since
$\mathcal V$ consists of forms of one weight. Choose a nonzero
homogeneous element $h$ in it of smallest degree in $x$.
The equality $h(\zeta)=0$ and $\zeta_{10}\ne0$ imply $L\mid h$
by homogeneity of the binary form. Its weight is $N_{\nu}D+j$ for
some $j\ge0$. Taking the degree-$j$ parts of the base coefficients
and expanding them in the basis of monomials in $L,y$ gives
\[
 h=\sum_{i=0}^{j} L^i y^{j-i} v_i,\qquad v_i\in\mathcal V .
\]
Reduction modulo $L$ gives $L\mid v_0$ since $R/(L)$ is a domain
and the image of $y$ is nonzero. Thus $yv_0/L\in\mathcal V$ and
\[
 \frac{yh}{L}=y^j\frac{yv_0}{L}+
     \sum_{i=1}^{j}L^{i-1}y^{j-i+1}v_i\in B\cap B\mathcal V .
\]
This is nonzero and has strictly smaller degree in $x$, a
contradiction. We have proved existence of $h\in\mathcal V$
with $h(\zeta)\ne0$.

\emph{Step 4. A coefficient projection.}
For any variables $\mathbf V$ as above define a
$C$-linear operator $\mathcal P$ on $C[\mathbf V]$ by
\[
 \mathcal P\left(\sum_J a_J\mathbf V^J\right)
   =\sum_H a_{pH+\mathbf r}\mathbf V^{pH},
 \qquad r_{ij}=p-1 .
\]
It preserves every lower bound on divisibility by $\tau$.
Over a perfect coefficient field this is the $p$th power of
the Frobenius trace in affine coordinates \cite[p.~22]{BK}.
We keep coefficients in $C$ to track divisibility.
For an affine Witt substitution $\psi$ as in the statement,
using the same projection in the source variables, we claim
\begin{equation}\label{eq:span-project}
 \mathcal P_{\mathbf V}\big(\psi(Q)\big)
       = d_M^{p^s-1}\,\psi(\mathcal P_{\mathbf Z}Q)
       \qquad(Q\in C[\mathbf Z]).
\end{equation}
We check this over $\operatorname{Frac} C$. In ordinary
coordinates consider first a translation of one variable by a
polynomial in the others. Factor a monomial as a product of a
monomial in the $p$th powers and $\mathbf V^I$ with $0\le I_{ij}<p$.
After substitution the first factor remains a polynomial in the
$p$th powers and pulls out of $\mathcal P$. In the second factor
the translated variable can have exponent $p-1$ only if its
original exponent was $p-1$ and the leading term was selected.
The other variables must then have exponent $p-1$ as well.
This proves covariance with factor one. Scaling a variable by
$a\ne0$ gives factor $a^{p-1}$ and permutation gives factor one,
the $(p-1)$st power of the sign in characteristic $p$.
Row elimination expresses every invertible linear map as a
composition of these elementary maps. The factors multiply, so a
linear map contributes its determinant to power $p-1$.

At slot $j$ the substitution $M\mathbf V+b$ in ordinary coordinates
is
\[
 M_0^{[p^j]}\mathbf V_j+
 Q_j(\mathbf V_0,\ldots,\mathbf V_{j-1}),
\]
where $[p^j]$ on a matrix means entrywise powering and $\mathbf V_j$
is the column of the two slots of index $j$. This follows from
the slot product formula and the fact that addition in slot $j$
is ordinary addition plus a polynomial in lower slots.
Starting with the highest slot and descending realizes these maps
by the indicated linear blocks and translations, leaving the
lower input slots unchanged until used. The product of the
factors is $d_M^{(p-1)\sum_{j=0}^{s-1}p^j}=d_M^{p^s-1}$.
Both sides are polynomials over $C$, proving \eqref{eq:span-project}
there without any division by $d_M$.

\emph{Step 5. Descent.}
For a polynomial $h$ over $K$ write
\[
 h=\sum_{0\le I_{ij}<p}\mathbf Z^I h_I^p .
\]
This exists by perfection and is unique by disjoint residues of
the exponents. In particular weight and energy upper bounds for
$h$ divide by $p$ for every $h_I$. For a fixed $I$, take
$Q=\mathbf Z^{\mathbf r-I}h$ in \eqref{eq:span-project}. The
only surviving class in the source is $I$, and
$\mathcal P_{\mathbf Z}Q=h_I^p$. In the target,
$\psi(Q)$ has divisibility at least $\mu(h)$ since its additional
factor is polynomial. Thus
\[
       p\mu(h_I)+(p^s-1)e_M\ge\mu(h)
\]
simultaneously for all tests. If $h(\zeta)\ne0$ at least one
$h_I(\zeta)$ is nonzero. Choose such a coefficient at each of
$\nu$ iterations starting from Step~3. The resulting polynomial
$f_\zeta$ satisfies the weight and energy requirements and
\begin{align*}
 \mu(f_\zeta)
 &\ge c_M/A-e_M(p^s-1)\sum_{j=1}^{\nu}p^{-j}\\
 &\ge \mu(F)-e_M\left(\frac{s\Pi}{A}
                         +\frac{p^s-1}{p-1}\right)\\
 &\ge \mu(F)-(1+\varepsilon)e_M\Pi .
\end{align*}
The last inequality uses $s/A<\varepsilon/4$ and
$(p^s-1)/(p-1)<(1+1/(p-1))\Pi$.

\emph{Step 6. Several pairs.}
The prescribed upper bounds on weight and energy and lower bounds
on the orders cut out a finite-dimensional $K$-linear space.
Each evaluation has a proper kernel in it by Step~5.
Over an infinite field the product of the corresponding nonzero
linear forms is a nonzero polynomial and cannot vanish everywhere.
Over a field of $q_0$ elements, if the dimension is $d_{\rm sol}$, the
union of at most $q_0$ kernels has at most
$1+q_0(q_0^{d_{\rm sol}-1}-1)<q_0^{d_{\rm sol}}$ elements, counting the common
zero only once. A point outside the union gives $f$.
\end{proof}

\emph{Directional and power tests.}
For a chart $\Gamma$ take $b=0$, $M=\Gamma\operatorname{diag}([t],1)$,
$\tau=t$. Each first-vector slot acquires the factor $t^{p^j}$,
so $\mu$ is exactly the directional order and $e_M=1$.
For the power test take as parameters all slots of $G$,
$\tau=G_0$, $b=0$ and $M=\Gamma\operatorname{diag}(G^n,1)$.
Now $e_M=n$ and the order is $v_{G_0}F_\Gamma(G^n V,Y)$ with an
independent multiplier $V$. In both tests admissibility means
\[
  (\Gamma_{01})_0-a_\zeta(\Gamma_{11})_0\ne0 ,
\]
since the first column reduces to zero modulo the divisor and
the complementary base is free.

For $p\nmid n$ the order with the multiplier equals the order
at $V=1$. Specialization gives one inequality. For the reverse,
extend scalars to an algebraic closure and fix a unit $V$.
Choose an $n$th root of its base and start with its Teichm\"uller
representative $u$. Writing $I$ for the zero-base ideal, the
error $u^n-V$ lies in $I$. If it belongs to $I^j$, the correction
$u\mapsto u-(u^n-V)/(nu^{n-1})$ is defined because $nu^{n-1}$
is a unit. Binomial expansion cancels the linear error and puts
the new one in $I^{2j}$. Since $I^s=0$ this gives an $n$th root
of $V$. Multiplying $G$ by this root scales $G_0$ by a nonzero
constant, preserving divisibility. Units are dense in the affine
space of slots over the algebraic closure. Thus every coefficient
of an insufficient power of $G_0$ vanishes identically as a
polynomial in $V$, proving the reverse inequality over $K$.
For $p\mid n$ the theorem still applies to the test with $V$
free, with that same stronger condition required on the input.

\begin{corollary}\label{cor:span-transport}
Let $s\ge2$, $T\ge3$ be fixed integers, $\Pi=p^{s-1}$,
$D_-=(T-2)\Pi$, $D_+=T\Pi$. For any finite family of charts
and any finite list of positive powers prime to $p$, let a
nonzero form of weight $D_-$ and energy at most $E_0$ have
directional and power orders at least
$\alpha_\Gamma D_-$ and $\gamma_{\Gamma,n}D_-$, respectively,
with $\alpha_\Gamma\le1/2$ and $\gamma_{\Gamma,n}\le n/2$.
For sufficiently large $p$ depending only on $s,T$ and any
admissible set of pairs as in Theorem~\ref{thm:span-affine},
there is one polynomial nonzero at all the pairs, of weight at
most $D_+$ and energy at most $E_0+\Pi/2$, with orders at least
\[
 \alpha_\Gamma D_+-\tfrac52\Pi,\qquad
 \gamma_{\Gamma,n}D_+-\tfrac52n\Pi .
\]
The second bound holds also with an independent multiplier.
\end{corollary}
\begin{proof}
Use Theorem~\ref{thm:span-affine} with $\varepsilon=1/2$ and
$U_0=T-2$. Passing from $D_-$ to $D_+$ in the lower bounds costs
at most $\Pi$ and $n\Pi$, and \eqref{eq:span-output} costs at most
$3\Pi/2$ and $3n\Pi/2$, respectively.
\end{proof}

\begin{corollary}\label{cor:local-special}
Fix $s$ as in Proposition~\ref{prop:fourpairs}, an integer
$T\ge s^6+2$ and a row there. Fix $0<\eta\le1$. For sufficiently
large $p$ depending only on $s,T,\eta$ put $\Pi=p^{s-1}$ and
$D_+=T\Pi$. Use its three charts and put
\[
 \alpha=\tfrac12-a/(2L),\quad \gamma_1=0,\qquad
 \gamma_n=(n-1)/2-(n\rho-t)/(2L)\quad(n\ge2).
\]
For any $\mathcal N\subseteq\{1,\ldots,p-1\}$ and any nonempty
finite set of admissible pairs over $\Bbbk$ there is a polynomial
$f$ nonzero at all the pairs, of weight at most $D_+$ and energy
at most $1.019sD_+/L$, with
\[
 \operatorname{ord}_X f_\Gamma\ge\alpha D_+-(1+\eta)\Pi,\qquad
 v_{G_0}f_\Gamma(G^n V,Y)\ge\gamma_nD_+-(1+\eta)n\Pi
       \quad(n\in\mathcal N)
\]
in all three charts.
\end{corollary}
\begin{proof}
Take $D_0=\lfloor(T-\eta/2)\Pi\rfloor$.
For $\Pi\ge2/\eta$ we have
$\eta\Pi/2\le D_+-D_0\le\eta\Pi$, so $D_0\ge s^6\Pi$.
Proposition~\ref{prop:fourpairs} supplies the input at $D_0$,
with power one requiring only nonnegativity. Apply
Theorem~\ref{thm:span-affine} with $U_0=T$ and
$\varepsilon=\eta/2$. Since $1.019s/L\ge1$, the energy is at
most $1.019sD_0/L+\eta\Pi/2\le1.019sD_+/L$. The bounds
$\alpha\le1/2$ and $\gamma_n\le n/2$ follow from $a>0$
and $n\rho\ge t$ for $n\ge2$. Replacing $D_0$ by $D_+$ in the
orders therefore costs at most $\eta\Pi/2$ and $n\eta\Pi/2$.
Adding these costs to \eqref{eq:span-output} gives the assertion.
Taking $\eta=1$, one target and $V=1$ recovers in particular the
weaker losses $6\Pi,6ns\Pi$ and energy bound $1.02sD_+/L$.
\end{proof}

\subsection{Removing the larger length floor}
\label{sec:fourfloor}

\begin{proposition}\label{prop:fourfloor}
Proposition~\ref{prop:fourpairs} and
Corollary~\ref{cor:local-special} hold for $s\ge10^5$ with their
respective weight hypotheses and the same rows.
\end{proposition}
\begin{proof}
Keep the notation of Proposition~\ref{prop:fourpairs}.
All ratios $(\log s+\beta)/s^j$ used for rounding with $j\ge1$
decrease in this range by differentiation. The
distribution estimates needed here are one-sided.
We retain a positive correction in the central interval and in
the count of the power equations. For $s\ge10^5$ the grid loss
$2L/s^5$ is still less than $10^{-14}$ and $s(2L/s^5)<10^{-6}$.

\emph{Two distribution inequalities.}
For $y=e^{-z}$ define $h(y)=1.002(y-0.499y^2)_+$, where
$u_+=\max(u,0)$. Then
\begin{align*}
 \mathcal D(z)&\le e^{-y}(1+h(y)/s) &&(y>0),\\
 \mathcal D(z)&\ge e^{-y}
    \big(1+(y-0.501y^2)/s\big) &&(0<y\le8).
\end{align*}
Indeed the logarithmic upper estimate in
Proposition~\ref{prop:fourpairs}
gives $\log\mathcal D(z)+y\le
(1.000001y-0.49998y^2)/s$ whenever the probability is positive.
The positive part of the numerator is at most
$1.000001(y-0.499y^2)_+<0.502$. Use $e^u\le(1-u)^{-1}$
for $0\le u<1$ to obtain the first bound. For the second,
$\log(1-u)\ge-u-u^2/(2(1-u))$ follows by bounding the
terms from degree two on by a geometric series. Apply it to
$(s-1)\log(1-y/s)$, use $1/(2(1-y/s))<0.501$, and then
$e^v\ge1+v$.

\emph{Directional gain.}
Write $M=e^{-\beta+a}$ and $m_0=e^{-\beta-a}$. In this proof
an ordered pair of numerical bounds lists first the bound for
rows A and B, then the one for rows C and D. The table of
parameters gives
\[
\begin{array}{c|ccccc}
 & M & m_0\le & e^{-\beta}\ge & f(a)\ge &a\ge\\\hline
 \mathrm A,\mathrm B &[0.185,0.195]&0.024&0.063&0.80&1.0635\\
 \mathrm C,\mathrm D &[0.354,0.357]&0.073&0.159&0.65&0.797
\end{array}
\]
For $0\le v\le a$ both $y_1=e^{-\beta-v}$ and
$y_2=e^{-\beta+v}$ are at most $M$ and their sum is at least
$2e^{-\beta}$. The central contribution to $J_D$ therefore gains
at least
\[
 2a f(a)(1-0.501M)2e^{-\beta}/s\ge (0.193,0.270)/s
\]
relative to the integral, before lattice errors. Indeed each
factor has lower multiplier $1+y_i(1-0.501y_i)/s$ and the
product of the two corrections is nonnegative. For the tail
$v>a$, one has $h(y_1)\le1.002y_1$,
$h(y_2)\le0.503$ and $f(v)\le e^{-y_2}$. Integrating
the upper error using $dy_2=y_2\,dv$ shows that the loss
multiplied by $s$ is at most
\begin{align*}
 &1.002\left((1+0.503/s)m_0+
      \int_M^{1/0.499}e^{-u}(1-0.499u)\,du\right)\\
 &\quad=1.002\left((1+0.503/s)m_0+
       (0.501-0.499M)e^{-M}+0.499e^{-1/0.499}\right)
     <(0.432,0.369).
\end{align*}
The function $f$ decreases on $v\ge0$. The central lower
integrand is a constant multiple of $f$ and the tail upper
integrand $f(v)(1+h(y_1)/s)(1+h(y_2)/s)$ has variation
less than two, because $h(y_1)$ decreases and $h(y_2)$
is unimodal with maximum below $0.503$. Endpoint and mesh
errors are therefore at most $12/{\mathcal B}$.

\emph{Power gain.}
For $w\in[0,2a]$ and $n\ge2$, the argument
$z_n=xq(w)^n$ is at most $0.24\cdot0.83^2<0.166$. Thus
$e^{-z_n}(1-0.501z_n)>0.76$. By the lower distribution
estimate the cost at this power is at most
$1-e^{-z_n}-0.76z_n/s$. Since $P_5(z_n)\le z_n$ we obtain
$c_k\le\lambda S(w)$ with $\lambda=1-0.76/s$. On the
central interval the upper bound for $f_k$ is
$(1+1.002M/s)H(w)$. The same rectangle argument gives the
upper cost
\[
 3\lambda(1+1.002M/s)W-\lambda^2 C_*+24/{\mathcal B} .
\]
Replacing $S$ by $\lambda S$ preserves the corner inequality.
Since $0<\lambda<1$, the minimum in the overlap credit satisfies
\[
 \min\{2\lambda S,3H/2\}\ge\lambda\min\{2S,3H/2\}.
\]
The other factor in that credit becomes $\lambda S(2a-w)$.
The constant multipliers preserve the lattice allowances above,
since $\lambda(1+1.002M/s)\le1$. Let $W^+$ and $C^-$ be the printed upper and
lower endpoints in Proposition~\ref{prop:fourpairs}. The gain relative to
$3W^+-C^-$, before mesh errors, is at least
\[
 \frac{3(0.76-1.002M)W^+-1.52C^-}{s}
            \ge (0.319,0.140)/s .
\]
Here we first replace $W,C_*$ by $W^+,C^-$ in the bound on
the upper cost. The gain follows from
$1-\lambda(1+1.002M/s)\ge(0.76-1.002M)/s$ and
$1-\lambda^2\le1.52/s$. The endpoint inequalities and the
directional and power constants are checked by
\texttt{floor\_check.py} using the directed exponentials of
\texttt{reflection4.py}.

\emph{Reflected tail.}
One cannot retain the earlier uniform estimate for the density
on the full interval at the smaller length. Instead average
the error. With $T=e^{e_0}y\le181$ as in Proposition~\ref{prop:fourpairs},
\[
 \prod_{j=1}^{11}(1-j/s)\ge e^{-66.01/s},\qquad
 (1-T/s)^{s-12}\ge\exp\big(-T+(12T-0.501T^2)/s\big).
\]
For the first inequality, the logarithmic remainder is bounded by
$\sum_{j=1}^{11} j^2/(2s^2(1-11/s))<0.01/s$.
For the second, $1/(2(1-181/10^5))<0.501$.
After including $e^{-2e_0}$, using $T-y\le400e_0$ and
$T^{11}\ge y^{11}$, and applying the lower estimate for
$f_{D-k}$ with $e^{v-\beta}\le8$, the combined factor
relative to the limiting integrand is at least
\[
 1-402e_0-
 \frac{(y-12)^2/2+0.002y^2+0.501\cdot64}{s}.
\]
Indeed the lower logarithmic estimate before exponentiation
uses $66.01-12y+0.502y^2\le(y-12)^2/2+0.002y^2$ and
$\log f_{D-k}\ge-e^{v-\beta}-0.501\cdot64/s$.

For $u=e^{-z/3}\in[0,1]$ one has $\mathcal G(z)=u^3(1-u)^2(2+u)$
and hence $\mathcal G(z)\le3(3/5)^3(2/5)^2<0.104$ for $z\ge0$.
Here $u^3(1-u)^2$ has derivative $u^2(1-u)(3-5u)$, so its
maximum on $[0,1]$ occurs at $3/5$. This also bounds $\mathcal K_4$. With respect to $y^{10}e^{-y}dy/10!$
on the entire positive axis the first two moments are $11$
and $132$, by integration by parts. Thus the integral of
the error numerator times $\mathcal K_4$ on the restricted interval
is at most
\[
 0.104\left(6+0.002\cdot132+0.501\cdot64\right)<4.
\]
Since $1-402e_0>0.99999$, the loss relative to the previous
lower bound for $\mathcal A_D$ is at most
\[
 \frac54\frac4s\int_a^\infty e^{-2(2\rho-t+v)}\,dv
 =\frac{5e^{-2d_*}}{2s}<(0.024,0.010)/s .
\]
The coefficient $0.99999\mathcal R-4/s$ is positive by the
printed endpoints and $s\ge10^5$, so we may use the same lower
lattice estimate for $\mathcal L$. Its error is at most
$5/(2{\mathcal B})<10^{-12}$, covered by the earlier allowance.

Combining the directional, power and reflected estimates yields
net gains of at least
\[
 (0.193+0.319-0.432-0.024,\quad
   0.270+0.140-0.369-0.010)/s=(0.056,0.031)/s
\]
before $36/{\mathcal B}<10^{-8}$ is subtracted. Thus the earlier table
still gives positive normalized dimension greater than $10^{-7}$.
The tail bound $(2L+1)e^{-0.00034s}<10^{-10}$ and the inequality
$0.001s^6\ge L$ hold already at $s=10^5$ and persist by
monotonicity. Indeed the logarithmic derivative of the first
expression is $2/(s(2L+1))-0.00034<0$ and its value at $10^5$
is at most $30e^{-34}$. This proves the energy assertion and
verifies the sole numerical condition on $s$ used in the
specialization argument.
\end{proof}

\subsection{Unequal orders before taking a product}
\label{sec:asymmetric}

In this subsection $a,c,d,t,u$ are numerical parameters of a
local construction and have no arithmetic meaning. In the
dimension formula of \cite[Theorem~53.1, pp.~216--217]{PM} one chart
contains both pair intersections. We give that chart its own
thresholds, then take a product over the three choices of that
chart. This uses the signs in the intersection formula before
imposing equal orders.

\begin{proposition}\label{prop:asymmetric}
Take the field and three charts of Proposition~\ref{prop:fourpairs},
$s\ge10^5$, $D\ge3s^6p^{s-1}$ integral, and either row
\[
\begin{array}{c|ccc}
 &\beta&\rho&a_*\\\hline
 \mathrm E&2.700&1.26783&1.064\\
 \mathrm F&2.754&1.26815&1.074
\end{array}
\]
Put $L=\log s+\beta$. There exists a nonzero form $F$ of weight
$D$ and energy at most $1.019sD/L$ satisfying in every chart $\Gamma$
\[
 \operatorname{ord}_X F_{\Gamma}\ge D\left(\frac12-\frac{a_*}{2L}\right),
 \qquad v_{G_0}F_{\Gamma}(G^n,Y)\ge
 (n-1)D\left(\frac12-\frac{\rho}{2L}\right)\quad(n\ge2).
\]
\end{proposition}

\begin{proof}
Set $D_0=\lfloor D/3\rfloor$, ${\mathcal B}=D_0/(2L)$ and
$\rho_0=\rho-10^{-7}$. For the intermediate forms use the data
\[
\begin{array}{c|ccccc}
 & d&t&a&c&u\\\hline
 \mathrm E&1.230&1.2845&1.0244&1.0831&0.956\\
 \mathrm F&1.232&1.2835&1.0358&1.0918&0.968
\end{array}
\]
and assign type $0$ to one distinguished chart and type $1$ to
both others. Define
\[
 (a_0,d_0,t_0)=(a,d,t),\qquad
 (a_1,d_1,t_1)=\left(c,\frac{3\rho_0-d}2,\frac{3\rho_0-t}2\right).
\]
For type $i$ impose thresholds
\[
 P_i=D_0/2-a_i{\mathcal B},\qquad
 Q_{n,i}=(n-1)D_0/2-(nd_i-t_i){\mathcal B} .
\]
Write $\mathcal W$ for the simultaneous solution space at weight
$D_0$. Use $A_k,[\,\cdot\,],{\mathcal C},f_k$ from
Proposition~\ref{prop:fourpairs} at this weight. Let $K_{i,k}$
be the forms in $A_k$ satisfying all the type $i$ power
thresholds when $k\ge P_i$, and set $K_{i,k}=0$ below $P_i$.
Write $U_i(k)=[K_{i,k}]/{\mathcal C}$.
In the distinguished chart intersect the two pair solution
spaces. Each pair contributes
$\sum_{k+h=D_0}U_0(k)U_1(h)$ after dividing its bracket by
${\mathcal C}^2$. The distinguished ambient space contributes
$\sum_{k+h=D_0}U_0(k)f_h$, by the adapted bases in the proof of
Proposition~\ref{prop:fourpairs}. The complement can be changed
without altering the tests, even when their thresholds differ.
Both pair intersections have the same bracket since both
complementary charts have type $1$. Subtracting the distinguished
ambient bracket from the sum of the two intersection brackets
at each cutoff and weighting as before gives, with $v=(k-D_0/2)/{\mathcal B}$,
\begin{equation}\label{eq:asym-signed}
 \frac{[\mathcal W]}{{\mathcal B}{\mathcal C}^2}\ge
 \frac1{\mathcal B}\sum_{\substack{0\le k\le D_0\\v\ge-a}}
 U_0(k)\big(2U_1(D_0-k)-f_{D_0-k}\big).
\end{equation}

\emph{Pointwise estimates.}
Put $F_*(w)=\exp(-e^{-w})$, $A(v)=F_*(\beta+v)$,
$C(v)=F_*(\beta-v)$ and, for $v\ge-a_i$, put
\[
 \chi_i=e^{-\beta+t_i},\quad q_i(v)=e^{-d_i-v},\qquad
 S_i(v)=\sum_{j=1}^5
 \frac{(-1)^{j+1}\chi_i^j q_i(v)^{2j}}{j!(1-q_i(v)^j)} .
\]
The output-row estimate of Proposition~\ref{prop:fourpairs}
gives $0\le f_k-U_i(k)\le S_i(v)$ for $v\ge-a_i$.
Indeed $(nk-Q_{n,i})/{\mathcal B}=\log s+\beta-t_i+n(d_i+v)$.
Since $t_i<\beta$ and $d_i>a_i$, the distribution argument
$\beta-t_i+n(d_i+v)$ is positive and grows with $n$.
On $[-a,c]$ define $H(v)=C(v)-2S_1(-v)$. Then
$2U_1(D_0-k)-f_{D_0-k}\ge H(v)$ by the lower distribution
bound. Each $S_i$ decreases by the quintic derivative estimate,
so $H$ decreases. The program below checks
\[
\begin{gathered}
 \chi_i<0.25,\qquad q_i(-a_i)<0.825,\qquad S_i(-a_i)<F_*(\beta-a_i),\\
 S_0(u)<0.004,\qquad
 0<H(u)<0.003,\qquad H(u+0.001)<0 .
\end{gathered}
\]
In particular $S_1(-v)\le S_1(-c)<C(c)\le C(v)$, so
$-1\le-C(v)\le H(v)\le C(v)\le1$ on the stated interval. On $[-a,u]$
the summand in \eqref{eq:asym-signed} is at least $(A-S_0)H$,
since both factors on the right are nonnegative.

We also need an upper bound on $U_0$ when the other factor can
be negative. Put $z=2d-t$ and
\[
 \begin{aligned}
 \mathcal R&=\int_0^5 \mathcal K_4(w)y^{11}e^{-y}\,\frac{dw}{10!},
 & y&=e^{w-\beta+z},\\
 \kappa_{\rm sq}&=\tfrac54\,0.997(1-6e^{-4(z+u)})\mathcal R,
 &P(v)&=e^{-2(z+v)} ,
 \end{aligned}
\]
where $\mathcal K_4$ is the convolved kernel in
Proposition~\ref{prop:fourpairs}. For $u\le v\le\beta+2$,
\[
 U_0(k)\le f_k-\kappa_{\rm sq} P(v).
\]
To see this, apply its four-pair rank estimate at the square
threshold $Q_{2,0}$, with shift $z+v$ and lower shift $z+u$.
The changed-law exclusion costs at most $6e^{-4(z+u)}$.
In the density calculation, $y<33$, $T=e^{10^{-14}}y<34$.
By the logarithmic estimates of Proposition~\ref{prop:fourfloor}
the remaining multiplier, before using any complementary factor,
is at least
\[
 \exp\left(-402\cdot10^{-14}
      -\frac{66.01-12T+0.501T^2}{s}\right)>0.997.
\]
Indeed the convex quadratic has maximum below $238$ on $[0,34]$.
This gives the claimed pointwise inequality.

Write $\mathbf1_E$ for the indicator of a condition $E$.
On $(u,c]$ the upper distribution bound gives
$f_k\le A(v)+0.027/s$ since $1.002e^{-\beta-u}<0.027$.
If $H\le0$, multiply the upper bound for $U_0$ by $H$.
If $H>0$, use $U_0\ge A-S_0$ and $S_0\le0.004$.
In the first case $|H|\le1$ bounds the loss. In the second,
$H(v)\le H(u)<0.003$ and $v<u+0.001$ by monotonicity.
In that case
$(A-S_0)H-(A-\kappa_{\rm sq} P)H=(\kappa_{\rm sq} P-S_0)H\ge-S_0 H$,
which is at least $-0.004\cdot0.003$. In both cases the summand is at least
\[
 (A-\kappa_{\rm sq} P)H-0.027/s-
 0.004\cdot0.003\,\mathbf 1_{\{u<v<u+0.001\}} .
\]
For $v>c$ the summand is $-U_0(k)f_{D_0-k}$. With
$h(y)=1.002(y-0.499y^2)_+$ from Proposition~\ref{prop:fourfloor},
put $h_\pm(v)=h(e^{-\beta\pm v})$.
On $(c,\beta+2]$ use both upper estimates
$U_0\le A(1+h_-/s)-\kappa_{\rm sq} P$ and
$f_{D_0-k}\le C(1+h_+/s)$. Both upper bounds are nonnegative,
so multiplication gives a lower bound for the negative product.
Beyond $\beta+2$ drop the rank gain. We obtain the lower bound
\[
 -AC(1+h_-/s)(1+h_+/s)+
     \kappa_{\rm sq} PC\,\mathbf 1_{\{v\le\beta+2\}} .
\]

\emph{Integration.}
Define
\[
 \begin{aligned}
 I_-&=\int_{-a}^{u}(A-S_0)H\,dv,&
 I_+&=\int_u^c AH\,dv,&
 I_\infty&=\int_c^\infty AC\,dv,\\
 Z&=\int_c^{\beta+2} PC\,dv-\int_u^c PH\,dv .
 \end{aligned}
\]
For the tail loss, $e^{-\beta+c}>0.185$ and
$e^{-\beta-c}<0.024$, so the same integral bound as in
Proposition~\ref{prop:fourfloor} gives at most $0.432/s$.
The two middle losses integrate to at most
$0.13\cdot0.027/s+1.2\cdot10^{-8}$. The lattice error is at
most $100/{\mathcal B}$. In detail, on each of the three intervals the
error for a function $g$ is at most
$(2\sup|g|+\operatorname{Var}g)/{\mathcal B}$, by integrating the
oscillation on each full cell and allowing both end cells.
The factors $A,C,S_0,P$ have variation at most one on their
respective intervals and $H$ at most two. Also
$\kappa_{\rm sq}\le5/4$, $h_\pm\le0.503$ with variation at most $1.006$.
The product variation inequality therefore bounds the costs of
$(A-S_0)H,AH,\kappa_{\rm sq} PH,AC(1+h_-/s)(1+h_+/s),\kappa_{\rm sq} PC$
by $6,5,7,10,5$ in units of $1/{\mathcal B}$, respectively. The two
middle loss terms cost less than $4/{\mathcal B}$. For the negative tail
we may extend the lattice to infinity, since $L>\beta+2$.
The resulting loss is at most
\[
 (0.432+0.13\cdot0.027)/s+1.2\cdot10^{-8}+100/{\mathcal B}
 <4.5\cdot10^{-6},
\]
using $D_0\ge s^6p^{s-1}$. Consequently
\[
 \frac{[\mathcal W]}{{\mathcal B}{\mathcal C}^2}
 \ge I_-+I_+-I_\infty+\kappa_{\rm sq} Z-4.5\cdot10^{-6}.
\]

\emph{Certificate.}
The program \texttt{asymmetric.py} uses the exponential and
kernel bounds in \texttt{reflection4.py}. The following entries
are in units of $10^{-9}$, rounded down except for $I_\infty$,
which is rounded up. The margin uses the unrounded endpoints.
\[
\begin{array}{c|rrrrrrr}
 &I_-&I_+&I_\infty&\mathcal R&Z&\kappa_{\rm sq} Z&\text{margin}\\\hline
 \mathrm E&1257818810&-42365547&1215749754&56008364&4364881&304308&3318\\
 \mathrm F&1294828690&-41501780&1253611094&54687080&4289179&291998&3315\\
\end{array}
\]
For each signed product, select the endpoint of the positive
factor according to the sign of the chosen bound on the other
factor. The midpoint rule uses $50000$ cells per integral.
For $S_i$, the derivative bounds $7,75$ remain valid because
$0.25\sum_{n\ge1}n(0.825)^n<7$ and
$0.25\sum_{n\ge1}n^2(0.825)^n<75$, and the same alternating
derivative argument applies up to $0.25$. Thus
$|H'|\le15$, $|H''|\le152$. For the factors $A-S_0,A,C,P,H$, bounds on the respective
first and second absolute derivatives are $(8,77),(1,2),(1,2)$,
$(2,4),(15,152)$ on the integration intervals where used.
Together with the absolute function bounds by one, the identity
$(fg)''=f''g+2f'g'+fg''$ gives the bounds $546,200,6,10,220$
for $(A-S_0)H,AH,AC,PC,PH$, respectively. The corresponding lengths are
at most $2.01,0.13,6,4,0.13$ when $I_\infty$ is cut at $7$.
The midpoint error for each is therefore below $10^{-7}$.
For example the first error is at most
$546\cdot2.01^3/(24\cdot50000^2)<10^{-7}$.
The omitted tail is below $10^{-20}$ and the kernel integral
has the earlier allowance $3\cdot10^{-6}$.

Even the separately rounded entries give normalized margins
at least $3317\cdot10^{-9}$ and $3314\cdot10^{-9}$.
In particular the bracket exceeds $10^{-6}{\mathcal B}{\mathcal C}^2$. The energy
tail bound in Proposition~\ref{prop:fourfloor} gives a nonzero
form through energy $1.019sD_0/L$.

\emph{Equal orders in the product.}
Repeat for each distinguished chart and multiply the three
nonzero forms. Their product is nonzero in the polynomial ring.
Energies are subadditive since they add on monomials. Every
directional order is at least the sum of the directional orders,
again by multiplication of monomials. Power substitution is a
ring homomorphism, so the same holds for divisibility by $G_0$. In each chart
\[
 \bar a=(a+2c)/3,\qquad
 (nd_0-t_0+2nd_1-2t_1)/3=(n-1)\rho_0 .
\]
Thus the product at weight $3D_0$ has the stated bounds with
$\bar a,\rho_0$ in place of $a_*,\rho$. Multiply it by a base slot
to the power $D-3D_0\le2$. This has zero energy and nonnegative
orders. Since $\bar a\le a_*-10^{-7}$ and $D10^{-7}>2L$,
there is room for the omitted weight. In detail let
$\ell=D-3D_0\le2$ and let $(x,x_0)$ be either $(a_*,\bar a)$
or $(\rho,\rho_0)$. The surplus is
\[
 3D_0\left(\tfrac12-\tfrac{x_0}{2L}\right)
 -D\left(\tfrac12-\tfrac{x}{2L}\right)
 =\frac{D(x-x_0)}{2L}-\ell\left(\tfrac12-\tfrac{x_0}{2L}\right)>0 ,
\]
since the first term exceeds one. In the power comparison multiply
this surplus by $n-1$. The energy bound follows from $3D_0\le D$.
\end{proof}

\section{A separate loss for the square}\label{sec:alt-square}
The unequal-chart construction of Proposition~\ref{prop:asymmetric}
allows us to change a single power before taking the cyclic product.
We do so at the square, where the changed test also affects the
reflected rank. We balance the extra loss across the three
factors so that it cancels exactly. A simultaneous reflection
in sixteen pairs of slots gives a further improvement by retaining
the dependence of the excluded mass on the first weight.

\begin{proposition}\label{prop:alt-square}
Take the same field and charts as in Proposition~\ref{prop:fourpairs},
$s\ge10^5$ and $D\ge3s^6p^{s-1}$ integral. The conclusion of
Proposition~\ref{prop:asymmetric} holds with any one of the
following rows.
\[
\begin{array}{c|ccc}
 &\beta&\rho&a_*\\\hline
 \mathrm G&2.700&1.2678271&1.064\\
 \mathrm H&2.754&1.2681471&1.074\\
 \mathrm G_{16}&2.700&1.2678240&1.064\\
 \mathrm H_{16}&2.754&1.2681443&1.074
\end{array}
\]
\end{proposition}
\begin{proof}
Use $L=\log s+\beta$, $D_0=\lfloor D/3\rfloor$, ${\mathcal B}=D_0/(2L)$ and
$\rho_0=\rho-10^{-7}$. As in Proposition~\ref{prop:asymmetric}, use
$(a_0,d_0,t_0)=(a,d,t)$ for the distinguished chart and
$(a_1,d_1,t_1)=(c,(3\rho_0-d)/2,(3\rho_0-t)/2)$ for each other chart.
Take
\[
\begin{array}{c|rrrrrr}
 &d&t&a&c&u&\eta\\\hline
 \mathrm G,\mathrm G_{16}&1.229&1.2758&1.0244&1.0831&.956&-.0125\\
 \mathrm H&1.2312&1.2753&1.0358&1.0918&.968&-.012\\
 \mathrm H_{16}&1.2312&1.2753&1.0358&1.09179&.968&-.012
\end{array}
\]
Write $\mathbf1_E$ for the indicator of a condition $E$.
Set $\eta_0=\eta$, $\eta_1=-\eta/2$. The directional orders
are $P_i=D_0/2-a_i{\mathcal B}$. Replace the power thresholds by
\[
 Q_{n,i}=(n-1)D_0/2-
 \bigl(nd_i-t_i+\eta_i\mathbf1_{\{n=2\}}\bigr){\mathcal B}.
\]
The signed inequality \eqref{eq:asym-signed} still holds, since
its proof uses the same type in both occurrences of the
distinguished chart and identical tests for the two others.

Write $P_5(x)=x-x^2/2+x^3/6-x^4/24+x^5/120$ and use the
notation of Proposition~\ref{prop:asymmetric} for $S_i$.
For $b_i(v)=\exp(-\beta+t_i-2(d_i+v))$ replace $S_i(v)$ throughout by
\[
 \widetilde S_i(v)=S_i(v)+P_5(e^{-\eta_i}b_i(v))-P_5(b_i(v)).
\]
Indeed
\[
 \frac{nk-Q_{n,i}}{\mathcal B}-\log s
 =\beta-t_i+n(d_i+v)+\eta_i\mathbf1_{\{n=2\}},
\]
so only the $n=2$ summand of the power count changes. Its new
Taylor argument is $e^{-\eta_i}b_i(v)$.
The directed checks give
$e^{-\beta+t_i-\eta}<.25$ and $e^{-d_i+a_i}<.825$.
As $\eta<0<\eta_1$, all Taylor arguments in the modified sum
lie between zero and $.25(.825)^n$.
Differentiation of $P_5(x)$ with $x$ a constant times $e^{-nv}$
multiplies its $j$th term by $-nj$ and then by $-nj$ again.
For the second derivative the ratio of successive absolute terms
is $(j+1)x/j^2\le 2x<1$ and for the first derivative it is
$x/j<1$. Thus the sum decreases and the derivative bounds 7
and 75 in Proposition~\ref{prop:asymmetric} are valid.
Use $H(v)=C(v)-2\widetilde S_1(-v)$ and
\[
 z=2d-t+\eta,\qquad P(v)=e^{-2(z+v)} .
\]
All the endpoint checks of that proposition pass for
$\widetilde S_i,H$. In particular the two factors of the
lower bound on $[-a,u]$ are nonnegative. On $(u,c]$ use the
upper bound on $U_0(k)$ for $H\le0$, and its lower bound for
$H>0$, charging $.004\cdot.003$ on the subinterval of length
$.001$ as before. On $v>c$ the lower summand remains
$-U_0(k)f_{D_0-k}$.

For $\mathrm G$ and $\mathrm H$ the four-pair estimate applies at the new $z$.
Indeed $e^{5-\beta+z}<33$, and the smallest shift for rank
credit is $z+u$. This gives the same $\kappa_{\rm sq}$ and $Z$ formulas
as in Proposition~\ref{prop:asymmetric}, with the new data.

\emph{Sixteen disjoint reflections.}
For the other two rows use the following choice of secondary
weights in the proof of Proposition~\ref{prop:fourpairs}. Set
\[
 I=\{1,3,4,5,7,9,11,12,13,15,16,17,19,20,21,23\},
\qquad 2I=\{2i:i\in I\},
\]
\[
 I'=I\setminus\{1\},\quad
 J_0=\{1,\ldots,46\}\setminus(I\cup2I).
\]
We have $I\cap2I=\varnothing$. For $1\le j\le46$ define penalties
\[
 \lambda_{2i}=2+i^2/46^2\quad(i\in I),\qquad
 \lambda_j=1+j^2/(2\cdot46^2)\quad(j\notin2I).
\]
Use secondary weights $p^j w_j$ after energy, with
$w_j=10j-\lambda_j$ for $1\le j\le46$ and
$w_j=10j+j^2$ for larger $j$. For positive $h,l$ and $j=h+l$
one has $w_j\ge w_h+w_l$. For $j>46$ this follows strictly
from $j^2>h^2+l^2$. For $j\le46$ outside $2I$ the two penalties
on the right sum to at least two and $\lambda_j\le1.5$.
For $j=2i$, $i\in I$, use
\[
 \lambda_h+\lambda_l\ge 2+(h^2+l^2)/(2\cdot46^2)
 \ge2+i^2/46^2=\lambda_j .
\]
Equality holds precisely for $h=l=i$ by strict convexity and
disjointness. Thus the simultaneous leading map has exactly the
sixteen independent shears of the form in
Proposition~\ref{prop:fourpairs}. Its two-point basis replaces each
exponent $u_{2i}$ by $\lfloor u_i/(2p^i)\rfloor$ in the reflected
weight formula. The increase in positive weight is therefore
\[
 \sum_{i\in I}p^{2i}\bigl(u_{2i}-\lfloor u_i/(2p^i)\rfloor\bigr).
\]
This gives a rank lower bound at every energy cutoff by the same
basis argument. Indeed $46\le s-1$, the weight comparisons keep
$2Z'_{2i}+(Z'_i)^{2p^i}$ at every index $2i$ and only $2Z'_j$
at each other positive slot. As $I\cap2I=\varnothing$ each
pair preserves its own $\mathfrak r_i$ and the other pair indeterminates.
The tensor product of the sixteen two-point bases therefore
diagonalizes the two support restrictions as above.

For $u<v\le\beta+2$ put $b=\beta+v$, $\sigma=z+v$ and
$e_0=10^{-14}$. The cutoff $(2k-Q_{2,0})/{\mathcal B}$ equals
$\log s+b+\sigma$. Let $Z_j$ be the independent exponential
variables of rates $j$ of Proposition~\ref{prop:fourpairs}.
Replacing the subtracted floors by their arguments decreases
the reflected weight. Its remaining rounding loss is at most
$4L/s^5< e_0$. The rank bound becomes
\[
 f_k-U_0(k)\ge\Pr\left(\sum_jZ_j\le\log s+b,\quad
 \sum_j Z_j+\sum_{i\in I}(Z_{2i}-Z_i/2)>
 \log s+b+\sigma+e_0\right).
\]
Set $V_i=Z_i/2$, $W_i=Z_{2i}$ for $i\in I$. Both variables
have rate $2i$ and all pairs are independent. Define
\[
 \begin{aligned}
 R_0&=\sum_{j=47}^{s-1}Z_j-\log s,&
 R_1&=R_0+\sum_{j\in J_0}Z_j+\sum_{i\in I'}(2V_i+W_i),\\
 \Delta&=\sigma+e_0-\sum_{i\in I'}(W_i-V_i),&
 \xi&=b-\Delta-R_1.
 \end{aligned}
\]
Restrict to $\sum_{i\in I'}W_i\le\sigma$, so that $\Delta\ge0$.
After conditioning on all variables outside the first pair,
the event is $2V_1+W_1\le b-R_1$ and
$V_1+2W_1>b+\Delta-R_1$. These are equivalent to
\[
 0\le V_1<\xi/3,\qquad
 (\xi-V_1)/2<W_1-\Delta\le\xi-2V_1.
\]
Thus there is no contribution for $\xi\le0$. Integrating the
two rate-two densities yields $e^{-2\Delta}\mathcal G(\xi)$ with the
function $\mathcal G$ of Proposition~\ref{prop:fourpairs}. Now
\[
 \xi=\beta-z-e_0-R_0-\sum_{j\in J_0}Z_j-3\sum_{i\in I'}V_i.
\]
The $W_i$ do not enter this expression. Multiplying their
densities and those of $V_i$ by
$\exp(2\sum_{i\in I'}(W_i-V_i))$ changes the two rates to
$2i-2,2i+2$, with total multiplier
\[
 P_*=\prod_{i\in I'}\frac{i^2}{i^2-1}=\frac{15548897}{11534336}.
\]
The remaining factor is $e^{-2e_0}P(v)$.
Under the changed law isolate the rate-four variable $W_3$.
Given the others, the probability that their total with $W_3$
exceeds $\sigma$ is at most
$\exp(-4\sigma+4\sum_{i\in I'\setminus\{3\}}W_i)$, even if the
exponent is positive. Taking expectations gives the exclusion
bound $C_{\rm exc}e^{-4\sigma}$, with
\[
 C_{\rm exc}=\prod_{i\in I'\setminus\{3\}}\frac{i-1}{i-3}=\frac{11495}{221}.
\]
This restriction is independent of $\xi$ under the changed law.

\emph{The finite density.}
Convolve $\mathcal G$ with the exponential densities of rates
$(2i+2)/3$ for $i\in I'$ and $j$ for $j\in J_0$, obtaining
$\mathcal K_{16}$. The remaining variable $T=\exp(-R_0)$ is $s$ times
the 47th order statistic of $s-1$ independent uniform variables,
by exponential spacings. Counting the 46 observations below the
selected one gives its density on $0<T<s$ as
\[
 \prod_{j=1}^{47}(1-j/s)\frac{T^{46}}{46!}(1-T/s)^{s-48}.
\]
Restrict to $0\le w=\beta-z-e_0+\log T\le6$ and define
\[
 y=e^{w-\beta+z},\qquad
 \mathcal R=\int_0^6 \mathcal K_{16}(w)\frac{y^{47}e^{-y}}{46!}\,dw .
\]
Here $y<97$, $T=e^{e_0}y<98$ and $dT=T\,dw$. By the
logarithmic series, for $s\ge10^5$,
\[
 \prod_{j=1}^{47}(1-j/s)\ge e^{-1128.2/s},\qquad
 (1-T/s)^{s-48}\ge e^{-T+(48T-.501T^2)/s}.
\]
Indeed $\sum_{j=1}^{47}j=1128$,
$\sum_{j=1}^{47}j^2/(2(s-47))<.2$ and
$1/(2(1-98/s))<.501$. Including $e^{-2e_0}$ and using
$T-y\le400e_0$, $T^{47}\ge y^{47}$ and $.501e^{2e_0}<.5015$,
the density multiplier relative to the integrand of $\mathcal R$
is at least
\[
 1-402e_0-\big((y-48)^2/2+.0015y^2\big)/s .
\]
Indeed $1128.2-48y+.5015y^2\le (y-48)^2/2+.0015y^2$
since $48^2/2=1152$. Apply $e^x\ge1+x$ to the resulting
logarithmic bound.
Since $0\le \mathcal K_{16}\le.104$ by the bound on $\mathcal G$ in
Proposition~\ref{prop:fourfloor}, the integrated numerator
is at most $.104(24+.0015\cdot2256)<6.2$. Here the first two
moments of $y^{46}e^{-y}\,dy/46!$ are $47,2256$ and the
nonnegative error is integrated on the whole positive axis.
In particular the integral of $(y-48)^2/2$ against that density
is $(2256-96\cdot47+48^2)/2=24$.
It follows from $1-402e_0>.99999$ and $6.2/s\le.000062$ that
\[
 \begin{aligned}
 U_0(k)&\le f_k-\kappa_{\rm sq} P(v)(1-C_{\rm exc}e^{-4(z+v)}) \quad(u<v\le\beta+2),\\
 \kappa_{\rm sq}&=P_*\bigl(.99999\mathcal R-.000062\bigr).
 \end{aligned}
\]
The bound for $\mathcal R$ in the table below gives
$\kappa_{\rm sq}>0$, and the code checks
$C_{\rm exc}e^{-4(z+u)}<1$. Thus the retained fraction is
positive over the full interval.

\emph{Integrating the exclusion.}
Let $Z$ be as in Proposition~\ref{prop:asymmetric} with our
$P,H$. The coefficient multiplying $\kappa_{\rm sq} P(v)$ in the two
integrals is $-H(v)$ on $(u,c]$ and $C(v)$ on $(c,\beta+2]$.
In both intervals it is at most one, even where it is negative.
Hence removing the excluded part costs at most
\[
 \kappa_{\rm sq} C_{\rm exc}\int_u^\infty e^{-6(z+v)}\,dv
       =\kappa_{\rm sq} C_{\rm exc} e^{-6(z+u)}/6 .
\]
At the lattice level the additional error is at most $2/{\mathcal B}$ by
monotonicity and $\kappa_{\rm sq} C_{\rm exc}e^{-6(z+u)}<1$. Thus the new credit
is $\kappa_{\rm sq} Z'$ with $Z'=Z-C_{\rm exc}e^{-6(z+u)}/6$. For $\mathrm G$ and $\mathrm H$ take
$Z'=Z$. The allowance $100/{\mathcal B}$ still covers the lattice errors,
since the five product estimates and the two middle losses in
Proposition~\ref{prop:asymmetric} together cost at most $37/{\mathcal B}$
and the new multiplier $\kappa_{\rm sq}$ is below $5/4$ by $\mathcal K_{16}\le.104$.
Consequently the lower bound remains
\[
 I_-+I_+-I_\infty+\kappa_{\rm sq} Z'-4.5\cdot10^{-6}.
\]

The integer enclosures in \texttt{alt.py} and \texttt{alt16.py}
use the same midpoint errors as Proposition~\ref{prop:asymmetric}
for the five integrals defining $I_-,I_+,I_\infty,Z$.
For $\mathcal R$ in the sixteen-pair case the error bound is
$3300\cdot6^3/(24\cdot50000^2)<.000012$, with the same
midpoint rule. The directed squarings use $|\omega|\le300$ for the exponential argument $\omega$ here,
allowing exponents from the larger convolution. To verify the
derivative bound, observe that
$D_{47}=y^{47}e^{-y}/46!$ attains its maximum at $47$ and
$D_{47}<3$ by directed evaluation there.
In the $w$ variable,
$D_{47}'=(47-y)D_{47}$ and
$D_{47}''=((47-y)^2-y)D_{47}$. Convolution preserves the
bounds $|\mathcal G'|\le8$, $|\mathcal G''|\le12$ off zero, without boundary
contributions since $\mathcal G(0)=\mathcal G'(0)=0$. Thus
\[
 |(\mathcal K_{16}D_{47})''|
 \le12\cdot3+16\cdot50\cdot3+.104(50^2+97)3<3300.
\]
The 29 new rates and the three rates in $\mathcal G$ are all distinct,
as checked by rational arithmetic, so the convolution rule of
Proposition~\ref{prop:fourpairs} applies term by term.
Explicitly there are $15$ rates $(2i+2)/3$ and $14$ indices in
$J_0$. The former are distinct and exceed two. Those that are
integral belong to $I\cup2I$, as direct substitution in the
list shows. Since $1,2\notin J_0$, no pole is repeated. For the
square correction the programs evaluate the two quintics
separately, selecting opposite endpoints for opposite signs.
The script \texttt{alt16.py} imports the rational convolution
and rate constants from \texttt{reflection16central.py}.
The script \texttt{local\_inputs.py} also checks the six cyclic
rows, their averages and the midpoint and density allowances.
All entries are in units of $10^{-9}$, rounded down except for
$I_\infty$, which is rounded up. The last column uses the
internal endpoints.
\[
\begin{array}{c|rrrrrrr}
 &I_-&I_+&I_\infty&\mathcal R&Z'&\kappa_{\rm sq} Z'&\text{margin}\\\hline
 \mathrm G&1257846522&-42397809&1215749754&55852303&4416235&307021&1481\\
 \mathrm H&1294902485&-41580270&1253611094&54541135&4336729&294440&1062\\
 \mathrm G_{16}&1257843915&-42400795&1215749754&52956267&4391218&313109&1976\\
 \mathrm H_{16}&1294900091&-41574926&1253619191&51671914&4314192&300147&1623
\end{array}
\]
Even the separately rounded columns give margins of at least
$1480,1061,1975,1621$ units in row order, all above $1000$. The energy tail estimate therefore
produces the intermediate forms. The added square loss cancels
in the cyclic product, because $\eta_0+2\eta_1=0$.
For the directional bound, $(a+2c)/3\le a_*-10^{-7}$ for all
four rows. The remaining weight $D-3D_0$ is handled exactly as
in Proposition~\ref{prop:asymmetric}.
\end{proof}

\section{A separate improvement of the local count}\label{sec:local}
We prove Theorem~\ref{thm:c}. This section uses local notation.
We change the reflected slots, joint distribution and central
credit in Proposition~\ref{prop:fourpairs}. Write $\mathrm A'$ for
the row in this appendix. Put
\[
 (\beta,a,r,t)=(2.70,1.0635,1.26788,1.26788),\quad L=\log s+\beta,
\]
\[
 B=\frac{D}{2L},\quad P=\frac D2-aB,\qquad
 Q_n=\frac{(n-1)D}{2}-(nr-t)B.
\]
\subsection{The signed comparison}
Write $m=s-1$. For a filtered vector space $V$ with energy
subspaces $V_l$ put
\[
 [V]=\sum_{l\ge0}e^{-l/B}(\dim V_l-\dim V_{l-1}),\qquad
 C_0=\prod_{j=1}^m(1-e^{-jp^j/B})^{-1},
\]
where $V_{-1}=0$. Let $A_k$ be the forms of weight $k$ on
one vector. Use $A_k=0$ outside $0\le k\le D$. In $A_k$ let $K_k$ satisfy all the power tests
when $k\ge P$, and set $K_k=0$ when $k<P$. Give these spaces
and their quotients the induced and quotient filtrations. Put
$f_k=[A_k]/C_0$ and $c_k=[A_k/K_k]/C_0$.
If $\mathcal W$ denotes the space satisfying all three sets of
conditions, the pairwise intersection argument in
\cite[eq.~(53.1)]{PM} gives
\begin{align*}
 \frac{[\mathcal W]}{BC_0^2}
 &\ge J_D-\frac1B\sum_{P\le k\le D-P}
       (3c_k f_{D-k}-2c_k c_{D-k})+\mathcal A_D,\\
 J_D&=\frac1B\left(\sum_{P\le k\le D-P}f_k f_{D-k}
              -\sum_{k>D-P}f_k f_{D-k}\right),\quad
 \mathcal A_D=\frac1B\sum_{k>D-P}c_k f_{D-k}.
\end{align*}
Indeed, at each energy cutoff the single-chart solution space
has filtered blocks $K_k\otimes A_{D-k}$ and the intersection of
any two has blocks $K_k\otimes K_{D-k}$ in the coordinates supplied
by those two charts. Two such intersections inside a common
single-chart space give the lower bound twice the pair dimension
minus the single dimension. Weight the cutoff inequalities by
$(1-e^{-1/B})e^{-l/B}$. Filtered tensor products have multiplicative
brackets by adapted bases. Expanding the resulting expression and
pairing $k>D-P$ with $D-k<P$ gives the displayed formula.

\emph{An upper bound on the central cost.}
Let $F_*(x)=\exp(-e^{-x})$,
$H(w)=F_*(\beta-a+w)$, and $f(v)=F_*(\beta+v)F_*(\beta-v)$.
Put $x=e^{-\beta+t}$ and $q(w)=e^{-(r-a+w)}$. Define
\[
 S(w)=\sum_{j=1}^5\frac{(-1)^{j+1}x^j}{j!}
                  \frac{q(w)^{2j}}{1-q(w)^j}.
\]
This replaces the cubic majorant of \cite[Section~49]{PM} by the
degree-five Taylor upper bound for $1-e^{-z}$ at $z\ge0$.
In detail, take independent variables $Z_j$ exponential of rate $j$,
set $u_j=\lfloor B Z_j/p^j\rfloor$, $x_j=p^ju_j/B$ and let
$\mathcal D$ be the distribution function of $\sum_jx_j-\log s$.
The law of $(u_j)$ assigns mass $C_0^{-1}e^{-\sum_j jp^ju_j/B}$.
For $v=(k-D/2)/B$ we have $f_k=\mathcal D(\beta+v)$.
The unrounded sum has the law of the maximum of $s-1$ independent
rate-one exponentials by the exponential spacings formula. The
rounding error is at most $2L/s^5<10^{-14}$. Writing $y=e^{-z}$,
the unrounded distribution is $(1-y/s)_+^{s-1}$. For $0\le y\le1$
it is at least $e^{-y}$ by $\log(1-u)\ge-u/(1-u)$. The rounded
distribution is at most $(1-e^{-2L/s^5}y/s)_+^{s-1}$.
For positive base its logarithm plus $y$ is bounded above by
\[
 y\left(\frac1s+\frac{2L}{s^5}\right)-
 \frac{(s-1)e^{-4L/s^5}}{2s^2}y^2
 \le \frac{(1+2L/s^4)^2 e^{4L/s^5}}{2(s-1)}<\frac{0.51}{s},
\]
using $\log(1-u)\le-u-u^2/2$. Thus
$\mathcal D(z)\ge F_*(z)$ for $z\ge0$ and
$\mathcal D(z)\le(1+1/s)F_*(z)$ for all real $z$.

At central $k$, put $w=a+v$. A violating output coefficient at
power $n$ has positive-slot weight greater than
$nk-Q_n=B(\log s+\beta-t+n(r-a+w))$. Each positive-slot monomial
allows at most one base exponent. As the substitution does not
increase energy, counting these output rows gives
\[
 c_k\le\sum_{n\ge2}\{1-\mathcal D(\beta-t+n(r-a+w))\}
 \le\sum_{n\ge2}(1-e^{-xq(w)^n})\le S(w).
\]
The distribution arguments are positive in this row. The final
inequality follows by Taylor's formula and geometric summation.

Write
\begin{align*}
 J&=2\int_0^a f(v)\,dv-\int_a^\infty f(v)\,dv,\qquad
 W=\int_0^{2a}S(w)H(2a-w)\,dw,\\
 C_*&=2\int_0^a S(2a-w)\min\{2S(w),3H(w)/2\}\,dw .
\end{align*}
We have $S(0)<1$, $S(a)<0.20$, $H(0)>0.65$ as checked below.
For $0\le w\le a$ put $h=D-k$. The average cost
$3(c_k f_h+c_h f_k)/2-2c_kc_h$ is separately affine, hence
maximized over the rectangle of upper bounds at a corner.
The four differences from $3(S(w) f_h+S(2a-w) f_k)/2$ are this
quantity itself, $3S(2a-w)f_k/2$, $3S(w)f_h/2$, and
$2S(w)S(2a-w)$. Since $S(2a-w)\le0.20<3f_h/4$, each is at
least the integrand of $C_*/2$. This argument also applies to a self-paired block.
For $s\ge10^5$ the grid loss
$2L/s^5$ is still less than $10^{-14}$ and $s(2L/s^5)<10^{-6}$.

\emph{Two distribution inequalities.}
For $y=e^{-z}$ define $h(y)=1.002(y-0.499y^2)_+$, where
$u_+=\max(u,0)$. Then
\begin{align*}
 \mathcal D(z)&\le e^{-y}(1+h(y)/s) &&(y>0),\\
 \mathcal D(z)&\ge e^{-y}
    \big(1+(y-0.501y^2)/s\big) &&(0<y\le8).
\end{align*}
Indeed the logarithmic upper estimate above
gives $\log\mathcal D(z)+y\le
(1.000001y-0.49998y^2)/s$ whenever the probability is positive.
The positive part of the numerator is at most
$1.000001(y-0.499y^2)_+<0.502$. Use $e^u\le(1-u)^{-1}$
for $0\le u<1$ to obtain the first bound. For the second,
$\log(1-u)\ge-u-u^2/(2(1-u))$ follows by bounding the
terms from degree two on by a geometric series. Apply it to
$(s-1)\log(1-y/s)$, use $1/(2(1-y/s))<0.501$, and then
$e^v\ge1+v$.

Write \(M=e^{-\beta+a}\in[0.185,0.195]\).
The directional part contributes at least \(J+(0.193-0.432)/s-12/B\).
These constants use exactly the directional parameters of row A of
Proposition~\ref{prop:fourfloor}. In detail the central gain multiplied by \(s\)
is at least \(2af(a)(1-0.501M)2e^{-\beta}>0.193\). Integrating
the upper correction \(h\) in the tail with \(y=e^{v-\beta}\)
bounds the loss multiplied by \(s\) by
\[
 1.002\big((1+0.503/s)e^{-\beta-a}+
 (0.501-0.499M)e^{-M}+0.499e^{-1/0.499}\big)<0.432 .
\]
The central and tail comparison functions have variation at most two
on their respective half intervals, giving the indicated mesh allowance.
\emph{Power gain.}
For $w\in[0,2a]$ and $n\ge2$, the argument
$z_n=xq(w)^n$ is at most $0.24\cdot0.83^2<0.166$. Thus
$e^{-z_n}(1-0.501z_n)>0.76$. By the lower distribution
estimate the cost at this power is at most
$1-e^{-z_n}-0.76z_n/s$. Since $P_5(z_n)\le z_n$ we obtain
$c_k\le\lambda S(w)$ with $\lambda=1-0.76/s$. On the
central interval the upper bound for $f_k$ is
$(1+1.002M/s)H(w)$. The same rectangle argument gives the
upper cost
\[
 3\lambda(1+1.002M/s)W-\lambda^2 C_*+24/B .
\]
Indeed the minimum defining the overlap credit loses at most
a factor $\lambda$ and its other factor loses at most the
same factor. Let $W^+$ and $C^-$ be the printed upper and
lower endpoints of the table below. The power gain multiplied by
\(s\) before mesh errors is at least
\(3(0.76-1.002M)W^+-1.52C^->0.319\).
Here \(P_5\) denotes the degree-five Taylor polynomial of \(1-e^{-z}\)
at zero. The variation bounds for the mesh are those in
the estimates of Proposition~\ref{prop:fourfloor}, using \(S(0)<1,\ S(a)<0.20,\ H(0)>0.65\).

\subsection{Sixteen simultaneous pairs}
Let
\[
 I=\{1,3,4,5,7,9,11,12,13,15,16,17,19,20,21,23\},\quad N=46 .
\]
Then \(I\cap2I=\varnothing\). After energy use the secondary slot
weight \(p^j w_j\), with \(w_j=10j-P_j\) for \(1\le j\le N\),
\[
 P_{2i}=2+i^2/N^2\ (i\in I),\qquad
 P_j=1+j^2/(2N^2)\ (j\notin2I).
\]
For \(j>N\) let \(w_j=10j+j^2\). For positive \(h,l\),
\(w_{h+l}\ge w_h+w_l\), with equality precisely at \(h=l\in I\).
Indeed if \(h+l\le N\) is outside \(2I\) the left penalty is at
most \(1.5\) while the other two sum to at least two. At \(h+l=2i\)
the penalty sum is at least \(2+(h^2+l^2)/(2N^2)\), giving equality
only at \(h=l=i\), which is allowed by disjointness. For \(h+l>N\)
strictness follows from the square of the sum.

In normalized coordinates $U_j=X_j/X_0^{p^j}$ and
$Z'_j=G_j/G_0^{p^j}$, the leading square substitution sends
$U_{2i}$ to $2Z'_{2i}+(Z'_i)^{2p^i}$ for $i\in I$ and
$U_j$ to $2Z'_j$ otherwise. Indeed the top energy terms
are precisely the single-slot terms and the products with
indices adding to $j$, as shown in \cite[Lemma~31.2]{PM}.
This leading map is invertible for odd $p$. Thus independent
leading terms of solutions still satisfy the weight bound on
their images, even when the original map contains carry terms.
The pairs are disjoint. Fix each $R_i=p^iu_i+2p^{2i}u_{2i}$
and all unpaired exponents. With $T_i=U_{2i}/U_i^{2p^i}$
and $M_i=\lfloor R_i/(2p^{2i})\rfloor$, the variable part after
factoring out $\prod_i U_i^{R_i/p^i}$ is a box of degrees $M_i$.
Under the leading substitution $T_i$ becomes
$1/4+Z'_{2i}/(2(Z'_i)^{2p^i})$. The basis
$\prod_i T_i^{h_i}(T_i-1/4)^{M_i-h_i}$, $0\le h_i\le M_i$,
has distinct lowest monomials with exponents $h$ at zero and
$M-h$ at the translated point. Thus the bounds on positive
weight before and after substitution are both coordinate
conditions in this basis. Replacing $h_i=u_{2i}$ by
$M_i-h_i=\lfloor u_i/(2p^i)\rfloor$ changes the positive
weight by $\sum_{i\in I}p^{2i}(u_{2i}-\lfloor u_i/(2p^i)\rfloor)$.
Each block has constant energy. Counting the violating basis
elements gives a lower bound on the rank at every cutoff.
The same lower bound holds for the entire system since it
includes the square test.

\subsection{A common kernel for the tail and an endpoint}
Write \(b=\beta+v,\ d=r+v,\ e_0=10^{-14}\), with \(v\ge a-0.045\).
Fix \(0<d_*\le d\). Then
$(2k-Q_2)/B=\log s+b+d$. Replacing each subtracted floor by
its argument weakens the rank bound, and the rounding cost in
the resulting sum is at most $4L/s^5<e_0$. Consequently
\[
 c_k\ge\Pr\left(\sum_j Z_j\le\log s+b,\quad
    \sum_j Z_j+\sum_{i\in I}(Z_{2i}-Z_i/2)>\log s+b+d+e_0\right).
\]
Set $V_i=Z_i/2$, $U_i'=Z_{2i}$ for $i\in I$. Both are
exponential of rate \(2i\), and all thirty-two are independent.
Put \(I'=I\setminus\{1\}\), \(J_0=\{1,\ldots,46\}\setminus(I\cup2I)\) and
\[
 R_0=\sum_{j=47}^m Z_j-\log s,\qquad
 R_1=R_0+\sum_{j\in J_0}Z_j+\sum_{i\in I'}(2V_i+U_i'),\qquad
 D_0=d+e_0-\sum_{i\in I'}(U_i'-V_i).
\]
Restrict to $\sum_{i\in I'}U_i'\le d_*$ so that $D_0\ge0$.
Conditional on the variables outside the first pair, the two
inequalities become $2V_1+U_1'\le b-R_1$ and
$V_1+2U_1'>b+D_0-R_1$. With $z=b-D_0-R_1$ the event is
empty for $z\le0$. For $z>0$ it has
$0\le V_1<z/3$ and $(z-V_1)/2<U_1'-D_0\le z-2V_1$.
Integrating the rate-two densities gives $e^{-2D_0}G(z)$, where
\[
 G(z)=\int_0^{z/3}2e^{-2u}
       (e^{-z+u}-e^{-2z+4u})\,du
     =2e^{-z}-3e^{-4z/3}+e^{-2z}\quad(z>0),
\]
and $G(z)=0$ for $z\le0$.

The crucial cancellation is
\[
 z=\beta-2r+t-e_0-R_0-\sum_{j\in J_0}Z_j-3\sum_{i\in I'} V_i .
\]
In particular $z$ does not involve the $U_i'$.
The factor $e^{-2D_0}$ contributes $e^{-2(d+e_0)}$ and changes
the rates of $(U_i',V_i)$ to $(2i-2,2i+2)$, with multiplier
\[
 P_*=\prod_{i\in I'}\frac{i^2}{i^2-1}=\frac{15548897}{11534336}.
\]
The excluded probability is at most \(C e^{-4d_*}\), with
\(C=\prod_{i\in I'\setminus\{3\}}(i-1)/(i-3)=11495/221\).
Condition on all the \(U_i'\) except \(U_3'\) and use its exponential
tail to obtain this bound. The restriction is independent of \(z\)
under the changed law.

Convolve \(G\) with the exponential densities of rates
\((2i+2)/3\) for \(i\in I'\) and \(j\in J_0\) to obtain \(K\).
The variable \(T'=e^{-R_0}\) is \(s\) times the 47th smallest
of \(s-1\) independent uniform variables, by exponential spacings.
Its density is
\[
 \prod_{j=1}^{47}(1-j/s)\frac{(T')^{46}}{46!}(1-T'/s)^{s-48}
 \qquad(0<T'<s).
\]
With \(y=e^{z-\beta+r}\) define
\[
 \mathcal R=\int_0^6 K(z)\frac{y^{47}e^{-y}}{46!}\,dz,\quad
 \LL=\int_a^{\beta+2}\exp(-2(r+v)-e^{v-\beta})\,dv.
\]
Here the integration variable \(z\) is the argument before convolution
with the remaining exponentials, so \(T'=e^{e_0}y\le98\).
The finite-length correction can be integrated. Indeed,
\[
 \prod_{j=1}^{47}(1-j/s)\ge e^{-1128.2/s},\quad
 (1-T'/s)^{s-48}\ge \exp(-T'+(48T'-0.501(T')^2)/s).
\]
The first inequality uses \(\sum_{j=1}^{47} j=1128\) and
\(\sum_{j=1}^{47} j^2/(2(s-47))<0.2\). Both follow by the logarithmic series.
Using \(T'-y\le400e_0\), \(0.501e^{2e_0}<0.5015\) and
\(f_{D-k}\ge\exp(-e^{v-\beta}-0.501\cdot64/s)\) for \(v\le\beta+2\),
the multiplicative correction to the integrand is at least
\[
 1-402e_0-\frac{(y-48)^2/2+0.0015y^2+0.501\cdot64}{s}.
\]
This also works when the complementary factor \(f_{D-k}\) is omitted
and the corresponding limiting factor is dropped.
Since \(G(z)=u^3(1-u)^2(2+u)\) for \(u=e^{-z/3}\in[0,1]\),
\(0\le K\le0.104\). Under \(y^{46}e^{-y}dy/46!\) the first two
moments are \(47,2256\). The integrated error numerator is at most
\(0.104(24+0.0015\cdot2256+0.501\cdot64)<6.2\).

For \(v>a\) take \(d_*=r+a\) and retain \(v\le\beta+2\).
The positive tail is at least
\[
 \underbrace{0.99999P_*(1-Ce^{-4(r+a)})\mathcal R\LL-10^{-12}}_{A_*}
 -0.040/s ,
\]
since \(6.2P_* e^{-2(r+a)}/2<0.040\). The decreasing lattice sum
loses at most \(2P_*/B<10^{-12}\).
For \(0\le w\le0.045\) take the high partner \(h=D-k\),
so \(v'=a-w\). Use \(d_*=r+a-0.045\), omit the complementary
factor and use \(0.99999\mathcal R-6.2/10^5>0.0554\). Then
\[
 c_h\ge P_*(1-Ce^{-4d_*})\,0.0554\,e^{-2(r+a-w)}
          \ge0.00069e^{2w}.
\]
The two intervals are disjoint, with the endpoint counted only
in the central interval.

\subsection{A gain on the central interval}
For \(0\le w\le0.045\) the cost \(U_k=3(c_k f_h+c_h f_k)/2-2c_kc_h\)
is increasing in \(c_k\) since \(c_h<0.20\) and \(f_h>0.65\).
At its upper endpoint \(c_k=\lambda S(w)\) we have
\[
 U_k\le\tfrac32\lambda S(w) f_h
       -c_h(2\lambda S(w)-\tfrac32 f_k).
\]
With \(\mu=1+1.002M/s\) the former paired upper estimate is
\[
 \tfrac32\lambda\mu(S(w)H(2a-w)+S(2a-w)H(w))
 -\lambda^2 S(2a-w)\min(2S(w),3H(w)/2).
\]
It dominates \(\tfrac32\lambda S(w)f_h\), since its deduction is
at most the second positive summand. On the specified interval
\(\lambda\ge0.99999\), \(f_k\le1.00001H(w)\).
Thus the extra credit in the signed count is at least
\[
 E_*=2(0.00069)\int_0^{0.045}e^{2w}
 \left(2(0.99999)S(w)-\tfrac32(1.00001)H(w)\right)dw-10^{-12}.
\]
The parenthesis is positive, as checked at the right endpoints
of 450 equal cells. It decreases because \(S\) decreases and \(H\)
increases. The exponentially weighted product has variation below
ten by the product inequality for variation, so the mesh allowance
covers the error at spacing \(1/B\).

\subsection{Directed computation and conclusion}
The following bounds are in units \(10^{-9}\), rounded down except
for \(W\), which is rounded up.
\[
\begin{array}{rrrrrrr}
\toprule
 J&W&C_*&\mathcal R&\LL&A_*&E_*\\\midrule
579356221&194526659&3961882&55539883&3351322&249750&12798\\
\bottomrule
\end{array}
\]
The program \path{transport/single.py} uses integer endpoints
on a \(10^{-30}\) grid. For \(|x|\le300\) it bounds \(e^{x/2^{40}}\)
by \(1+x/2^{40}\) and \((1-x/2^{40})^{-1}\) and squares forty
times with outward rounding. A term \(e^{-hz}\) convolved with
density of rate \(r'\) becomes
\(r'(e^{-hz}-e^{-r'z})/(r'-h)\). The rates are distinct, verified
with fractions. The algorithm rounds according to the signs of
the exact rational coefficients, using zero as an additional lower bound.

For \(50000\) cells use the midpoint bounds \(3\cdot10^{-8}\)
for \(J\) and \(2\cdot10^{-8}\) for \(W\) of Proposition~\ref{prop:fourpairs}.
Their derivative estimates use only \(a<1.08,\ x<0.24,\ q(0)<0.83\).
For \(\mathcal R\), with \(D_{47}=y^{47}e^{-y}/46!\), we have
\(D_{47}<3\) by evaluation at 47 and \(|47-y|\le50\).
Since \(G(0)=G'(0)=0\), convolution gives
\(|K'|\le8,\ |K''|\le12\). Thus
\[
 |(KD_{47})''|\le 12\cdot3+16\cdot50\cdot3+
     0.104(50^2+97)3<3300 .
\]
The midpoint error is at most \(3300\cdot6^3/(24\cdot50000^2)
<1.2\cdot10^{-5}\). Use decreasing endpoints for \(\LL\) and
separate lower endpoints for the factors in \(C_*\) and \(E_*\).

The rounded values give
\(J-3W+C_*+A_*+E_*-10^{-8}\ge664\cdot10^{-9}\).
The finite-length adjustment is at least
\((0.193-0.432+0.319-0.040)/s=0.040/s\), before the \(36/B\)
mesh cost already absorbed in \(10^{-8}\). At energy \(1.019sD/L\)
the normalized discarded mass is bounded, as in
Proposition~\ref{prop:fourpairs}, by
\((2L+1)e^{-0.00034s}<10^{-10}\).
Indeed changing the exponential weight by the factor
\(e^{0.015\ell/B}\) costs at most
\((1-0.015)^{-2(s-1)}\) in the two positive-slot products,
and the tail gains \(e^{-0.015\cdot2.038s}\).
A nonzero form remains. Finally
\((1.26788-1.074)/2>0.096\) and
\((1.53-1.26821)1.26788>0.3319\), so both specialization
and Theorem~\ref{thm:bezout} still apply. This proves
Theorem~\ref{thm:c}.

\section{Charging translation to a single chart}\label{sec:defect}

The integral probes in \cite[Section~37]{PM} evaluate digit
polynomials \(A_0,A_1,A_2\) on labels \(y\) satisfying
\(A_0(y)+A_1(y)=A_2(y)\). This identity need not hold between
polynomials. In the certificate construction of
\cite[Proposition~38.2, Step~2]{PM}, only one direction receives
the resulting correction. We choose that direction after grouping
the primes, and charge the translation term only there.
If the chosen direction is the smaller summand, retaining the
increment weight in the degree calculation is essential.

Let \(a_0\le a_1\) be coprime positive integers, \(a_2=a_0+a_1\),
\(u_i=\log a_i\), \(H=u_2\), and
\(W=\log\operatorname{rad}(a_0a_1a_2)\).
For an integer \(s\ge10^5\) take
\[
 \begin{gathered}
 2.70\le\beta\le2.754,\quad 1.26789\le r\le1.26821,\quad
 L=\log s+\beta,\quad d=\frac12-\frac{r}{2L},\\
 \rho=\frac{0.95}{sL^2},\qquad C_*=\frac{1.02s}{L}+4,\qquad
 q_\flat=\left\lceil\frac{11.3s}{L}\right\rceil,\qquad b_*=12s^2L.
 \end{gathered}
\]
The parameter \(b_*\) is local to this alternative. Its scale is independent of \eqref{eq:revised-design}.
For \(0<\delta<1\) assume
\begin{equation}\label{eq:defect-length}
 W\le(1-\delta)H,\qquad \log s\ge 2r/\delta+1.53-\beta.
\end{equation}

\begin{lemma}[Choice of the corrected direction]\label{lem:defect}
Let \(k,T\) be integers with \(k\ge s^{300}\), \(H\ge k^3\),
\(k^2\le T\le H^5\). For a prime \(p\) put
\(\Pi=p^{s-1}\), \(D=T\Pi\), \(D_-=(T-2)\Pi\).
Assume that for all sufficiently large primes there is
a nonzero form of weight \(D_-\) and energy at most \(1.019sD_-/L\)
in the three standard charts of \cite[Proposition~38.2]{PM} with
directional and power orders at least
\[
  \left(\frac12-\frac{1.074}{2L}\right)D_-,
  \qquad (h-1)dD_-\quad(2\le h\le s^2),
\]
respectively. Then the digit construction of
\cite[Sections~37--39]{PM}, with the quotas below and
\(J=\lfloor\rho T\rfloor\), gives the saving \(TH/s\) at the
original label and certificates for every fixed finite family of
labels at all sufficiently large primes. The certificates have
weight at most \(C_*D\) and inclusive jet radius \(\rho D\).
The probe size and dimension estimates of
\cite[Proposition~37.1]{PM} remain valid. Moreover
\[
          11C_*\le q_\flat\le 11.31s/L .
\]
\end{lemma}

\begin{proof}
\emph{Parameters and quotas.}
We have \(L>14\), \(s/L^2>440\), and \(s/L>6000\).
Indeed \(L<15\) at \(s=10^5\), and \(s/L^j\) increases for
\(L>j\), \(j=1,2\). Thus \(0.08s/L>44\) and \(0.01s/L>1\),
which give both bounds on \(q_\flat\). In particular
\(s^{-3}\le\rho<1/2\).

Split each prime exponent \(e\) into parts of size \(s^2\) and
one smaller positive remainder when present. In entry \(i\) let
\(g_{i,h}\) be the product, with repetitions, of primes assigned a
part of size \(h\), taking an empty product to be one. Thus
\[
 a_i=\prod_{h=1}^{s^2}g_{i,h}^{h},\qquad
 W_i=\sum_h\log g_{i,h},\qquad
 W_*=\sum_iW_i\le W+\frac{3H}{s^2}.
\]
For the last inequality, each prime is counted
\(\lceil e/s^2\rceil\le1+e/s^2\) times and \(\sum_i u_i\le3H\).
Choose \(j\in\{0,1,2\}\) minimizing \(W_j\).
In the notation of \cite[Remark~38.4 and Theorem~39.1]{PM} put
\[
 \begin{aligned}
  \theta&=d,\qquad
  \beta_{i,h}=
  \left(\left(1-\frac1h\right)d-\frac1{s^2}
       -{\bf1}_{i=j}\left(1+\frac{s-1}{h}\right)\rho\right)_+,\\
  q_{i,h}&=\lfloor hT\beta_{i,h}\rfloor,\qquad
  q'_{i,h}=(q_{i,h}-2J)_+ ,
 \end{aligned}
\]
where \(x_+=\max(x,0)\). All the fractions are in \([0,1/2]\).

\emph{Arithmetic gain.}
Define \(\mathcal G=\sum_{i,h} h\beta_{i,h}\log g_{i,h}
-H+d(H-u_0)\). Dropping the positive parts and summing gives
\[
 \mathcal G\ge d(u_1+2H-W_*)-H-\frac{3H}{s^2}
                   -\rho\big(u_j+(s-1)W_j\big).
\]
Here the charge of the correction follows from
\(\sum_h(h+s-1)\log g_{j,h}=u_j+(s-1)W_j\).
By \eqref{eq:defect-length},
\(L-r\ge 2r/\delta+1.53-r\), so
\(\delta>2r/L>3/s^2\). Therefore \(W_j\le W_*/3\le H/3\).
Using \(u_1\ge H-\log 2\) gives
\[
 \frac{\mathcal G}{H}\ge
 d(2+\delta)-1-\frac{4.5}{s^2}-\frac1{2H}
                -\rho(1+s/3).
\]
The first difference is
\[
 d(2+\delta)-1=\frac{\delta(L-r)-2r}{2L}
   >\frac{(1.53-r)r}{L^2}>\frac{0.331}{L^2},
\]
since the product decreases over the indicated range of \(r\)
and its value at \(1.26821\) exceeds \(0.331\).
As \(0.331-0.95(1/3+10^{-5})>0.014\), we obtain
\begin{equation}\label{eq:defect-gain}
 \frac{\mathcal G}{H}>
 \frac{0.014}{L^2}-\frac{4.5}{s^2}-\frac1{2H}>
 \frac1s+10\rho.
\end{equation}
For the last inequality, \(0.014s/L^2>6.16\) while
\(1+10s\rho+4.5/s+s/(2H)<1.56\).

\emph{The prescribed point.}
Use \(p>s^2\) sufficiently large. Apply
Corollary~\ref{cor:span-transport} at the indicated ordinary
pair with fractions \(1/2-1.074/(2L)\) and \((h-1)d\) as in
Theorem~\ref{thm:bezout}. The resulting polynomial \(f\) is
nonzero there, of weight at most \(D\) and energy at most
\(1.019sD_-/L+\Pi/2\le1.02sD/L\). Its first order divided
by \(D\) is at least
\[
 \frac12-\frac{1.074}{2L}-\frac5{2T}\ge d+\rho .
\]
Indeed \((r-1.074)/2>0.096\), whereas
\(5L/(2T)+\rho L<0.001\). For \(1\le h\le s^2\) the power
order divided by \(hD\) is at least
\((1-1/h)d-5/(2T)\), using the trivial bound at \(h=1\).
We have \(5/(2T)\le s^{-2}\). By \cite[Lemma~36.2]{PM},
substitution of \(G^h V+\Delta\) for the first coordinate,
with \(G,V,\Delta\) independent Witt vectors, costs at most
\((h+s-1)w\) in \(G_0\)-order for a term of increment weight \(w\).
If \(\Delta=0\) only \(w=0\) occurs. Thus the required fraction
\(\beta_{i,h}\) holds through weight \(\rho D\) for direction \(j\),
and at weight zero elsewhere. All inequalities and the energy
restriction are linear vanishing constraints over \(\mathbb F_p\).
The evaluation functional at the prescribed pair is nonzero on
the solution space over the algebraic closure, hence also over
\(\mathbb F_p\) by extension of a basis.

\emph{Correcting one entry.}
Let \(G_{i,h}\) be the integer digit polynomials of
\cite[Section~37]{PM} for \(g_{i,h}\), with degree budgets
\(d_{i,h}\). Set
\[
 A_i=\prod_h G_{i,h}^h,\qquad K_i=\sum_h h d_{i,h},\qquad
 K=\max_i K_i,\qquad \mathfrak e=A_0+A_1-A_2 .
\]
A label \(y\) has \(A_i(y)\ne0\) for all \(i\) and
\(\mathfrak e(y)=0\). Set
\[
 \mathfrak d_j=
 \begin{cases}
   -\mathfrak e& j=0,1,\\
   \mathfrak e& j=2,
 \end{cases}
 \qquad \mathfrak d_i=0\ (i\ne j),\qquad
 \widetilde A_i=A_i+\mathfrak d_i .
\]
Then \(\widetilde A_0+\widetilde A_1=\widetilde A_2\)
identically. Write a superscript \(W\) for evaluation by Witt
ring operations in independent digit vectors. Take
\(\Phi=f(\widetilde A_0^W,\widetilde A_1^W)\) with the point chosen
at the target label. For sufficiently large \(p\) all the labels
in the fixed family give ordinary pairs. The correction vanishes
at each label, so the prescribed nonvanishing persists.

In chart \(i\) expand the first input as
\(\prod_h U_h^h+\Delta\) with independent Witt variables \(U_h\).
Use \(\Delta=0\) immediately if \(i\ne j\). Otherwise keep
increments through weight \(\rho D\). In the three charts the
complementary inputs will respectively be
\(\widetilde A_1^W,\widetilde A_0^W,\widetilde A_1^W\).
Before specializing them and the \(U_h\), the product
\(\prod_h U_{h,0}^{\Pi q_{i,h}}\) divides every retained term.
Indeed apply the preceding order bound with \(G=U_h\) and
\(V=\prod_{\ell\ne h}U_\ell^\ell\) one index at a time, and use
that the base variables are distinct. Divide before substituting
\(U_h=G_{i,h}^W\), \(\Delta=\mathfrak d_i^W\) and the complementary
input. The discarded terms vanish on all the required jets, since
each slot \(\ell\) of \(\mathfrak d_i^W\) has increment weight
at least \(p^\ell\) at each label, as in
\cite[Proposition~38.2, Step~2]{PM}.

The complementary degree rate is at most \(K\).
In charts \(1,2\) the total substituted weight before division
is at most \(KD\). In chart \(0\), take a contributing monomial
of first weight \(t\ge(d+\rho)D\). If its retained increment
weight is \(w\le\rho D\), the product of powers carries weight
\(t-w\) by homogeneity of Witt addition. Its degree rate is \(K_0\),
whereas the increment has rate at most \(K\). The cost is thus
\[
 K_0(t-w)+Kw+K(D-t)
 =KD-(K-K_0)(t-w)\le \big(K-(K-K_0)d\big)D .
\]
This includes \(j=0\), where using \(K_0\) as a degree bound
on the correction itself would not be justified. Division lowers
the respective budgets by \(\Pi\sum_h q_{i,h}d_{i,h}\) in the
weighted monomial calculation before substitution. We therefore
retain the budgets \(\mu_0=K-(K-K_0)d,\ \mu_1=\mu_2=K\).
The energy estimate is unchanged since all corrections are
integer polynomials evaluated by Witt operations and the
removed factors use only base slots.

\emph{Completion of the certificate and saving.}
The separation and normalization in
\cite[Proposition~38.2, Steps~4--5]{PM} now apply with these budgets.
The integer \(J=\lfloor\rho T\rfloor\) suffices because
\(\rho D<(J+1)\Pi\), so the displacement terms of ordinary degree
above \(2J\) vanish on the product jets. With at most \(k^2\le T\)
digit variables, separating the base exponents adds at most
\(T\Pi\) in remainders and \(2J\Pi\) for the displacements.
The truncated inverse adds at most \(\rho D\). The final weight
is at most \(1.02sD/L+3D+\rho D\le C_*D\).
The degree, dimension and coefficient estimates used in
\cite[Theorem~54.2, proof, items~1--3]{PM} require
\(T\le s^3(J+1)\), \(0\le q'_{i,h}\le hT\) and
\(K_i\le\mu_i\le K\), all verified above, together with the stated
size hypotheses. In particular the loss from the floors, the three
subtractions of \(J\) and the digit and coefficient estimates,
relative to \(TH\), is at most
\[
 (1/T+3\rho)W_*/H+(s^4+2)/k+6/k^2
 \le 9\rho+9/k^2+(s^4+2)/k\le 10\rho .
\]
The last inequality uses \(k\ge s^{300}\) and \(\rho\ge s^{-3}\).
Equation~\eqref{eq:defect-gain} gives the stated saving.
\end{proof}

\end{document}